\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,graphicx,tikz,xcolor,fancyhdr,enumitem}
\usepackage[unicode,hypertexnames=false,bookmarksopen=true,bookmarksopenlevel=0,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\definecolor{blueink}{HTML}{123D5D}
\definecolor{teal}{HTML}{007571}
\hypersetup{colorlinks=true,linkcolor=blueink,citecolor=teal,urlcolor=teal,
  pdfauthor={Václav Rozhoň},
  pdfsubject={Stationary cover times of finite reversible Markov chains},
  pdfkeywords={cover time, reversible Markov chain, random walk, complete graph, Lean},
  pdftitle={The minimum stationary cover time of a reversible Markov chain}}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.6em}{3.1em}}
\newcommand{\nextcontents}[2]{%
 \clearpage\markboth{Contents}{Contents}\par
 \noindent{\Large\bfseries #1\par}\vspace{5pt}
 \noindent{\normalsize #2\par}\vspace{4pt}}
\makeatother
\setlist[itemize]{leftmargin=1.5em,itemsep=3pt}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\trans}{^{\mathsf T}}
\newtheorem{theorem}{Theorem}

\newsavebox{\eqbox}
\newcommand{\eqline}[1]{\sbox{\eqbox}{$\textstyle #1$}%
  \ifdim\wd\eqbox>0.975\linewidth\resizebox{0.975\linewidth}{!}{\usebox{\eqbox}}\else\usebox{\eqbox}\fi}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{22}{25}\selectfont\bfseries The minimum stationary cover time\\ of a reversible Markov chain\par}
\vspace{10pt}
{\large Václav Rozhoň\par}
\vspace{4pt}
{\small 26 December 2026\par}
\end{center}
\begin{abstract}
How quickly can a reversible Markov chain visit all its states when started in stationarity?
We prove the conjecture of Aldous and Fill that simple random walk on the complete graph minimizes the expected cover time.
More precisely, for an irreducible reversible chain on $n\ge 2$ states, let $W$ be the probability that a stationary step changes the state. The expected cover time is at least $(n-1)H_{n-1}/W$, where $H_k$ is the sum of the first $k$ reciprocals. Equality holds precisely when every off-diagonal transition probability equals $W/(n-1)$.

The proof uses two independent walks on a minimizing graph. Keep a vertex if no other vertex is discovered later by both walks. The two walks discover the retained vertices in opposite orders. Joining the ends of either list gives a cycle whose expected Laplacian is proportional to the square of the graph Laplacian. We combine this identity with vertex elimination and estimates on excursions. The proof is computer-assisted. We have formalized the lower bound and its attainment in Lean. The proof of uniqueness is given in the paper.
\end{abstract}

\section{Introduction}\label{sec:intro}
Suppose that we want to visit all $n$ vertices of a graph as quickly as possible.
We get to choose the graph and put a positive weight on each of its edges.
We then walk from vertex to vertex, choosing a neighbor with probability proportional to the edge weight.
Which graph should we choose?

A natural guess is the complete graph with equal weights. Indeed, if $k$ vertices are still missing, the probability of discovering a new one in the next step is $k/(n-1)$, regardless of our current position. It takes $(n-1)/k$ steps in expectation to make the next discovery. Adding these waiting times gives the familiar coupon collector sum.

Can we do better? On three vertices the complete graph takes three steps in expectation. Now take a path whose edges have weights one and three, in this order. Start at the light end. After the first step, each failed attempt to reach the other end costs two extra steps. Thus the expected time is $2+2(1/4)/(3/4)=2+2/3$ steps. The same walk started at the heavy end takes eight steps in expectation.

\paragraph{The problem.}
Aldous and Fill~\cite[Open Problem 6.30]{AF} ask what happens if the starting point is sampled from stationarity. On our path, the probabilities of the three starting points are $1/8,1/2,3/8$, respectively. The fast starting point is also the least likely one. In general the choice of edge weights affects both the course of the walk and where it starts.

Let $V$ be a set of $n\ge2$ states. Let $P$ be a matrix of nonnegative transition probabilities with row sums one. We allow holding steps.
Assume irreducibility, meaning that a positive-probability path exists between any two states.
Write $\pi$ for the stationary probability column, so $\pi\trans P=\pi\trans$.
We assume reversibility, that is, $\pi_iP_{ij}=\pi_jP_{ji}$ for all $i,j$.
Start the walk $(X_t)_{t\ge0}$ with law $\pi$. Write
\[
 C=\min\{t\ge0:\{X_0,\ldots,X_t\}=V\},\qquad
 W=\sum_{i\in V}\pi_i(1-P_{ii}).
\]
The cover time $C$ counts transitions, so the initial vertex is free. The quantity $W$ is the probability that a stationary step changes the state. In particular $0<W\le1$.
Throughout the main text put $d=n-1$, $H_j=\sum_{k=1}^j1/k$ and $H=H_d$.

\begin{theorem}\label{thm:main}
For every such chain,
\begin{equation}\tag{I}\label{eq:stationary}
 \E_\pi C\ \ge\ \frac{dH}{W}\ \ge\ dH .
\end{equation}
Equality in the first inequality holds precisely when $P_{ij}=W/d$ for every $i\ne j$. Equality in the bound $\E_\pi C\ge dH$ holds precisely for simple random walk on the complete graph.
\end{theorem}

\paragraph{Previous work.}
Aldous~\cite{Aldous} studied general lower bounds for reversible chains. For unweighted graphs, Feige~\cite{Feige} proved the sharp leading term $n\log n$, even when the starting point can be chosen.
For a stationary start and arbitrary weights, Goel~\cite[Theorem 1.1]{Goel} obtained the sharp leading term including the factor $1/W$.
His Theorems 1.4--1.6 give exact bounds in several families, including weighted trees, cycles and cliques whose edge weights have the form $c_{ij}=x_ix_j$ for positive $x_i$.
Shmalo proved the conjecture for three and four states~\cite{Shmalo} and for simple random walk on connected simple graphs with $n\le10$ or $n$ sufficiently large, allowing holding probabilities~\cite{ShmaloGraph}.
We use the occupation matrix viewpoint of these works. Its basic object records how often the walk visits each vertex before coverage, for each possible starting point.

Goel proposed an induction that removes one vertex at a time. Long~\cite{Long} found a four-vertex counterexample to the proposed degree-weighted inequality for the change under deletion. He also proved that, for each fixed order, the uniform clique is a strict local minimum up to rescaling the edge weights.

Aquila~\cite[Theorem~1]{Aquila} proved the conjecture with uniqueness for $n\le36$ and for $\log n\ge2000$. The proofs share a variational argument. In particular, the cycle formed from two walks in Section~\ref{sec:graph} and its connection with the square of the Laplacian also appear in~\cite[Proposition~2]{Aquila}.

We derived our proof independently of Aquila's proof. Our notes of 14 December 2026 already contain the cycle identity~\eqref{eq:cycle}. On 21 December, Aquila's abstract suggested looking for a quadratic form for each number of states. This led to the small-order argument in Appendix~\ref{app:I}. We first consulted the full paper while preparing this manuscript for submission, after completing the proof. We use no result or numerical certificate from~\cite{Aquila}.

\paragraph{Our approach.}
What extra information do we have if we perform the deletion at a graph that minimizes the cover time?
We can also change the weight of a single edge. Comparing the resulting derivatives turns out to give information about the order in which the walk discovers the vertices.
In Section~\ref{sec:graph} we derive two restrictions on a minimum. The first, \eqref{eq:delete}, comes from deleting a vertex. The second, \eqref{eq:variation}, comes from comparing the discovery orders of two independent walks. It implies, in particular, that a minimizing graph has every edge. The remaining difficulty is to show that all its edges have the same weight.

Section~\ref{sec:join} explains how we use these restrictions. We compare the cost of the walk with the coupon collector sum in two ways. For small graphs we express the cost in a basis determined by the order of discoveries. For larger graphs we bound the error in the comparison by counting discoveries made before the walk returns to one or two specified vertices.

\paragraph{Reading the proof.}
Sections~\ref{sec:inputs} and~\ref{sec:checks} give common estimates and describe the finite calculations. Section~\ref{sec:equality} finishes the equality argument. The appendices give the derivations, with equation numbers local to each appendix. Appendix~\ref{app:N} records the numerical inputs. Appendix~\ref{app:O} gives a second, finite-sum presentation of the argument underlying the Lean proof. Its last subsection distinguishes the local formalization from the results verified publicly on Prove2Me.

\section{What does a minimizing graph look like?}\label{sec:graph}
\paragraph{Starting and charging with the same distribution.}
For distinct vertices put $c_{ij}=d\pi_iP_{ij}/W$, and put $c_{ii}=0$.
These are symmetric edge weights, also called conductances.
Write $a_i=\sum_j c_{ij}$ for the weighted degree and $L$ for the graph Laplacian, the matrix with diagonal $a_i$ and off-diagonal entries $-c_{ij}$.
Then $\tr L=d$. We consider all connected weighted graphs with this normalization.

Choose an arbitrary probability column $p$. Start at a vertex sampled from $p$ and move from $i$ to $j$ with probability $c_{ij}/a_i$.
Whenever we are at $i$ before covering the graph, pay $p_i/a_i$. Denote the expected total payment by $\Gamma(L,p)$.
For $p=\pi$ the payment at $i$ is $W/[d(1-P_{ii})]$. Up to the factor $W/d$ this is exactly the expected time until the original chain leaves $i$.
Thus $\Gamma(L,\pi)=W\E_\pi C/d$ by Appendix~\ref{app:A}.3. We will prove the stronger statement
\begin{equation}\tag{II}\label{eq:payment}
              \Gamma(L,p)\ge H\qquad\text{for every }L,p.
\end{equation}
Why allow the starting law to vary independently of the graph? After deleting a vertex, the new weights determine where the walk moves. In order to know where it starts and how much it pays, we need to keep track of one more vector.

\paragraph{A first exceptional order.}
Write $\one$ for the all-ones column, $I$ for the identity and $\Pi=I-\one\one\trans/n$ for the orthogonal projection onto the columns with sum zero, which we call contrasts.
The uniform clique has Laplacian $\Pi$ and minimum payment $H$ by Appendix~\ref{app:B}.1.
At two vertices the only edge weighs $1/2$, and the payment is $2(p_1^2+p_2^2)\ge1$.
Suppose there is a least $n\ge3$ for which a graph $L\ne\Pi$ attains the global minimum. We include the possibility that it ties the uniform clique. This is the reason for using a weak inequality in the assumption $\gamma\le H$ below.

At this minimum, let $R_{ij}$ be the probability that $j$ is discovered last starting at $i$.
Choose a probability column $\mu$ stationary for $R$. Starting with $\mu$ makes the first and last vertices identically distributed.
Appendix~\ref{app:B}.1 shows that this choice of $\mu$ also minimizes the payment on the graph. In fact, with charges $\mu_i/a_i$, the expected payment is the same from every start. Denote it by $\gamma=\Gamma(L,\mu)\le H$.

\paragraph{Eliminating a vertex.}
Fix a vertex $i$ and observe the walk only on the remaining vertices, skipping repetitions.
Whenever a step from $j$ to $k$ goes through $i$ it now looks like a direct step. The new conductances and the new starting law are
\[
 c'_{jk}=c_{jk}+\frac{c_{ji}c_{ik}}{a_i}\quad(j\ne k),\qquad
 \mu'_j=\mu_j+\mu_i\frac{c_{ij}}{a_i}\quad(j,k\ne i).
\]
The term added to $\mu_j$ accounts for starting at $i$ and moving to $j$.
By symmetry of the conductances the same term accounts for the charge incurred on a detour from $j$ through $i$. Thus the new walk again uses the same law for starting and charging. Appendix~\ref{app:B}.3 gives the accounting, including detours from $j$ back to $j$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 vertex/.style={circle,draw=blueink,fill=white,inner sep=0pt,minimum size=17pt,text=blueink},
 edge/.style={line width=.85pt,blueink},
 via/.style={line width=1.1pt,teal}]
\coordinate (a) at (-1.75,0);
\coordinate (b) at (1.75,0);
\coordinate (c) at (0,2.50);
\coordinate (i) at (0,.86);
\draw[edge] (a)--(b)--(c)--cycle;
\draw[via] (a)--(i)--(b) (i)--(c);
\foreach \x/\l in {a/j,b/k,c/\ell} \node[vertex] at (\x) {$\l$};
\node[vertex,fill=teal,draw=teal,text=white] at (i) {$i$};
\draw[->,semithick,blueink] (2.15,1.05)--(4.5,1.05) node[midway,above=3pt] {delete $i$};
\begin{scope}[xshift=6.7cm]
\draw[edge] (-1.75,0)--(1.75,0)--(0,2.5)--cycle;
\draw[via] (-1.75,0) to[bend left=22] node[above] {$1/12$} (1.75,0);
\draw[via] (1.75,0) to[bend left=22] (0,2.5) to[bend left=22] (-1.75,0);
\node[vertex] at (-1.75,0) {$j$};
\node[vertex] at (1.75,0) {$k$};
\node[vertex] at (0,2.5) {$\ell$};
\end{scope}
\node[below] at (0,-.35) {each edge has weight $1/4$};
\node[below] at (6.7,-.35) {each pair has weight $1/4+1/12$};
\end{tikzpicture}
\caption{Deleting a vertex of the normalized four-vertex clique. The three curved edges account for detours through $i$. Each adds $(1/4)^2/(3/4)=1/12$ to a surviving edge. The starting mass at each remaining vertex also increases from $1/4$ to $1/3$.}\label{fig:deletion}
\end{figure}

Let $M$ be the inverse of $L$ on contrasts, extended by zero on constants.
Write $e_i$ for the $i$th coordinate column and put
\[
 K_{ij}=(e_i-\mu)\trans M(e_j-\mu),\qquad
 b_i=\frac{(L^2)_{ii}}{a_i},\qquad
 t_i=\min_{j\ne i}(K_{ii}-K_{ij}).
\]
Deleting $i$ decreases the trace by $a_i+\sum_{j\ne i}c_{ij}^2/a_i=b_i$.
The quantity $K_{ii}-K_{ij}$ is the expected charge to reach $i$ starting at $j$, so $t_i$ is the smallest such charge.
The reduced graph has trace $d-b_i$. Scaling every weight by the same factor divides the payment by this factor. Hence by minimality of $n$ the payment to cover the remaining vertices is at least $(d-1)(H-1/d)/(d-b_i)$.

There are two more contributions. If we start at $i$, we pay $\mu_i/a_i$ before entering the reduced graph. If $i$ is last, we still have to reach it after covering the remaining vertices. Each event has probability $\mu_i$. Consequently
\begin{equation}\label{eq:tracebound}
 \gamma\ \ge\ \frac{d-1}{d-b_i}\left(H-\frac1d\right)
                    +\frac{\mu_i^2}{a_i}+\mu_i t_i .
\end{equation}
For example, on the uniform clique with the uniform law, deletion gives the smaller uniform clique (Figure~\ref{fig:deletion}). We have $b_i=t_i=1$. The last two terms add up to $1/(nd)+1/n=1/d$, precisely the difference between $H_d$ and $H_{d-1}$.

Now return to our exceptional minimizer. Its $d$ positive Laplacian eigenvalues sum to $d$ and are not all equal. Thus $\sum_i a_i b_i=\tr L^2>d=\sum_i a_i$, so $b_i>1$ for some $i$. Using this vertex in~\eqref{eq:tracebound} gives $\gamma>H-1/d$.
Put $h=\gamma/d$ and $z_i=\mu_i/h$. Dropping the nonnegative starting contribution and rearranging~\eqref{eq:tracebound} for each vertex gives
\begin{equation}\tag{III}\label{eq:delete}
 H-1/d<\gamma\le H,\qquad
 b_i+(1-b_i/d)z_i t_i\le 1+\frac{d-1}{dH}\quad(i\in V).
\end{equation}
Thus a large loss of trace at $i$ leaves little room for the cost of reaching $i$ last.

\paragraph{Two discovery orders.}
There is a second restriction, this time from varying the graph at the present order.
Take two independent walks started from $\mu$ and list the vertices in order of first appearance in each walk.
Retain a vertex if no other vertex occurs later in both lists.
The retained vertices appear in opposite orders. Figure~\ref{fig:lists} gives an example.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.76cm,y=0.45cm,font=\small]
\draw[->,blueink] (0,0)--(8,0) node[right]{first rank};
\draw[->,blueink] (0,0)--(0,8) node[above]{second rank};
\foreach \x/\y/\v in {1/1/A,3/3/C,6/2/F}
 {\fill[gray] (\x,\y) circle(2pt) node[above left,text=black]{\v};}
\draw[thick,teal] (2,7)--(4,6)--(5,5)--(7,4);
\foreach \x/\y/\v in {2/7/B,4/6/D,5/5/E,7/4/G}
 {\fill[teal] (\x,\y) circle(2.5pt) node[above right,text=teal]{\bfseries\v};}
\begin{scope}[shift={(12.1,4.2)},x=0.68cm,y=0.51cm]
\draw[teal,thick] (0,2)--(2,0)--(0,-2)--(-2,0);
\draw[dashed,blueink,thick] (-2,0)--(0,2);
\foreach \x/\y/\v in {0/2/B,2/0/D,0/-2/E,-2/0/G}
 {\node[draw=teal,fill=white,circle,inner sep=2pt] at (\x,\y) {\v};}
\end{scope}
\end{tikzpicture}
\caption{The walks discover the vertices in the orders $ABCDEFG$ and $AFCGEDB$. We retain exactly the points with no point strictly above and to the right. The first walk sees them in the order $B,D,E,G$, the second in the reverse order. The dashed edge joins the two last discoveries.}\label{fig:lists}
\end{figure}

Why should these lists arise from optimization?
For a nonempty target set $F$, let $u_F$ be the distribution of the first vertex of $F$ seen by one walk. Inclusion--exclusion expresses the cost of coverage as an alternating sum of hitting costs.
Differentiating that sum with respect to the edge weights and multiplying on both sides by $L$ leads to the matrix
\[
 J=\sum_{\varnothing\ne F\subseteq V}(-1)^{|F|+1}u_Fu_F\trans
\]
and its centered version $J-\mu\mu\trans$ (Appendix~\ref{app:B}.2).

The product $u_F(i)u_F(j)$ is the probability that the first walk enters $F$ at $i$ and the second enters it at $j$. For $i\ne j$ let us compute the contribution to $J_{ij}$ for two fixed orders. We need $i,j\in F$, with $i$ before $j$ in the first order and $j$ before $i$ in the second. Every vertex later than $i$ in the first order and later than $j$ in the second can be freely included or omitted. Adding such a vertex changes only the sign, so a single one cancels the entire contribution. In Figure~\ref{fig:lists}, $D$ cancels the contribution of $(B,E)$.
The surviving pairs are precisely the forward consecutive pairs on the retained list, each contributing $-1$.

Close this list into a cycle, counting two edges on two vertices and no edge on a singleton. Give each edge weight one and write $L_{\rm cyc}$ for the Laplacian on $V$, with the omitted vertices isolated. The two orientations of an open edge are equally likely by symmetry. The endpoints of the list are the two last discoveries, hence independent with law $\mu$. Thus for $i\ne j$ the expected number of edges between $i$ and $j$ is $-2J_{ij}+2\mu_i\mu_j$. The diagonal entries follow from the zero row sums. We obtain
\begin{equation}\label{eq:cycle}
 \tfrac12\E L_{\rm cyc}=J-\mu\mu\trans=hL^2 .
\end{equation}
The second equality is also equation~(2.5) of Aquila~\cite{Aquila}. We derive it in Appendix~\ref{app:B}.2. Its proof also handles missing edges. The useful point is that on a missing edge $ij$ we have $(L^2)_{ij}=\sum_k c_{ik}c_{jk}\ge0$, whereas the left side has nonpositive off-diagonal entries. The one-sided optimality conditions and a sum of squares give the identity also on these pairs.

It follows that nonadjacent vertices cannot have a common neighbor. Since the graph is connected, it is complete. In particular every vertex can be discovered last from every other start, so $\mu$ has full support. Put $D=L^2+\mu\mu\trans/h=J/h$ and $z=\mu/h$. Then
\begin{equation}\tag{IV}\label{eq:variation}
 D\one=z,\qquad D_{ij}\le0\ (i\ne j),\qquad
 2\mu_i(1-\mu_i)\le h(L^2)_{ii}.
\end{equation}
Indeed, if exactly one endpoint is $i$, the cycle has degree two at $i$. The last inequality counts just this event. Also $-hD_{ij}$ is the probability that $j$ immediately follows $i$ in the open list.

\section{Excluding the first exceptional order}\label{sec:join}
What is left to prove once we know that the graph is complete? Its $\binom{n}{2}$ edge weights can still be arbitrary positive real numbers. We describe two ways of comparing its payment with that of the uniform clique. Both exploit the fact that $M$ and $L$ are inverses on contrasts.

\paragraph{Small graphs.}
List the vertices in reverse discovery order. For $2\le j\le n$, form a unit column $v_j$ by subtracting the average of the first $j-1$ coordinate columns from the $j$th and normalizing. This compares the vertex just discovered with those still missing. The $v_j$ form an orthonormal basis of contrasts. Appendix~\ref{app:I}.3, equation (5), gives
\[
 \gamma=\E\sum_{j=2}^n \alpha_j v_j\trans Mv_j,\qquad
 \alpha_j=\frac12\left(\frac1j+\frac1{j-1}\right)\ (j<n),
 \qquad \alpha_n=\frac n{2d}.
\]
The coefficients sum to $H$. For the uniform clique $M=\Pi$, so every term $v_j\trans Mv_j$ is one.

In general $\tr M\ge d$ by the arithmetic--harmonic mean inequality on the positive eigenvalues of $L$. This would settle the question if all the $\alpha_j$ were equal. The difficulty is that the large coefficients might be assigned to directions in which $M$ is small. We use additional identities satisfied by the discovery order to control this dependence. The two checks in Appendix~\ref{app:I} serve different purposes. A quadratic inequality holds for every order. A scalar inequality uses the eigenvalues of the graph. The squared inner products of the two orthonormal bases have row and column sums one, which lets us combine the checks.

\paragraph{Larger graphs.}
Let $t=\tr M-d$ and $u=\mu\trans M\mu$. Both quantities are nonnegative, and $t=0$ forces $L=\Pi$. In Appendix~\ref{app:J}.3 we expand the excess payment $\gamma-H$ as a positive contribution $(H/d)t+u$ and a correction. To see where the correction comes from, consider the cost of hitting a set $F$. Its potential is zero on $F$ and has Laplacian $\mu$ off $F$. If $p_F$ is uniform on $F$, the explicit column $M(\mu-p_F)$ has the right Laplacian off $F$, but its entries on $F$ can differ. The correction accounts for these boundary values. To bound how much we can lose, start a walk in a set of one or two vertices and stop on its first return or when all other vertices have been seen. Assign a reward to each discovery, depending on how many vertices are still missing. The expected rewards, weighted by the coefficients in equation (4) of Appendix~\ref{app:J}, bound the loss.

For each number of missing vertices we choose a price, an upper bound on the rewards still to come. The point of the calculation in Appendix~\ref{app:K} is to make the price decrease by enough to pay for the next discovery. For the finite groups where this comparison applies, Appendix~\ref{app:J}.5 gives
\[
 \gamma-H\ \ge\ (1-q)\big((H/d)t+u\big),\qquad q<1 .
\]
This contradicts $\gamma\le H$ unless $L=\Pi$. We give the prices and the scope of this argument in Appendices~\ref{app:K}--\ref{app:M}.

\paragraph{A common ingredient.}
Both arguments need control of the cost of hitting a given vertex. For this purpose we split walks into independent paths terminated at random times. Concatenation preserves the discovery order (Appendix~\ref{app:B}.4). If the paths arrive at the points of a Poisson process, we can estimate the chance that a particular vertex is last by comparing arrival times. For this construction in the more general setting of coupons containing random subsets, see Falgas-Ravry, Larsson and Markstr\"om~\cite[Section~3]{coupon}.

%
% From ranges.tex
\paragraph{Guide to the estimates.}
Appendix~B obtains the minimum equations, the random termination rule, and its spectral consequences. Appendix~C studies the two initial segments ending just before a specified vertex is first reached. Appendix~D proves a logarithmic inequality used for comparing pairs of rates. Appendix~E derives bounds on the masses $z_i$ and the degrees. Appendix~F estimates completion times by integrating a piecewise linear lower bound. Appendix~G uses this estimate twice, once for the probability of finishing at a given label and once for the time weighted by that event. Appendix~H improves the row bound needed for the second application.

\begin{proof}[Proof of Theorem~\ref{thm:main}, lower bound]
Fix the exceptional minimizer of Section~\ref{sec:graph}. Thus (III) and (IV) hold. We consider four ranges. The numerical thresholds below are rational.

\smallskip\noindent
\textbf{Orders 3 through 59.}
For orders three and four, Sections~A.4 and~\ref{sec:four} also give direct proofs of the lower bound. For the argument including equality, Appendix~I lists vertices in reverse discovery order and expresses $\gamma$ in an orthonormal basis suited to the successive sets of unvisited vertices. The scalar calculation needs an upper bound on $T$, one minus the smallest eigenvalue of $L$ on contrasts. Up to order 42 use the direct trace estimate in I~(5).
For orders 43 through 59 use the five groups in F.5. The maximum test of G.1 bounds the largest shifted diagonal $K_{ii}+2Ah$, where $A$ bounds the $b_i$, after which the lower mass bound $z_i\ge .070$ follows. The closing edge in B.2 then gives $T<.736$. The two matrix templates and scalar inequalities of I.4--I.6 exclude the exceptional minimizer. Appendix~I uses the local convention $h=H/d$ throughout its certificate calculation. In the estimates for $z_i$ we always use $h=\gamma/d$.

\smallskip\noindent
\textbf{Orders 60 through 148.}
Write $b_{\max}=\max_i b_i$. Equation (III) already gives $b_{\max}\le1.214$.
In E.1 we use two choices for an upper bound on $b_{\max}$, namely $1.079$ and $1.214$. For each, the calculation uses G.1 at a maximum and G.2--G.4 for the lower mass, including a final check at the target.
When $b_{\max}\le1.079$, apply the expansion of J.2--J.5. Its error terms are bounded by rewards for discovering vertices during excursions from a set of size one or two. The prices of K.1--K.3 are upper bounds for the rewards still to come. The rational tests of L.4 verify that these bounds force $L=\Pi$.
When $1.079<b_{\max}\le1.214$, use the rational slope estimate in K.4--K.5 with cap $1.214$. The result contradicts (III).

\smallskip\noindent
\textbf{Orders 149 through 4599.}
Use the mixture and moment tests of L.1--L.4. The mixture test combines two bounds for the probability of a last discovery (G.2). The moment test also accounts for its time (G.1). It suffices to compare the affine lower bound in Appendix~F with $H/d$ at the extreme orders of a group. Use the shifted diagonal target $1.310$ through order 166 and $1.290$ thereafter. Apply (III) again with the resulting mass bound, then use Appendices~J and K for the excursion costs. This gives $L=\Pi$.

\smallskip\noindent
\textbf{Orders at least 4600.}
The integer comparison in Appendix~L gives $H>9$.
Apply M.1--M.4, using J.4 and K.2 with the potential evaluated at the actual minimum for the forbidden set. No terminal refund is needed. The resulting inequalities again force $L=\Pi$.

Each range contradicts the choice of the graph. Hence the uniform clique is the unique minimizing graph at every order, which proves (II). Applying (II) to $p=\pi$ proves (I).
\end{proof}
\section{Estimates used in several appendices}\label{sec:inputs}
%
% From inputs.tex
We give the calculations used more than once in Appendices~\ref{app:B}--\ref{app:H}. They can be read as needed. In this section $h=\gamma/d$, $z_i=\mu_i/h$ and $D=L^2+\mu\mu\trans/h$ as in Section~\ref{sec:graph}. A shift $\sigma$ is admissible if $c_{ij}\ge\mu_i\mu_j/\sigma$ for every $i\ne j$. The shift allows us to cut a walk into independent paths as explained below.

\paragraph{First variation and integral conventions.} The grounded inverse of a connected graph on the complement of a nonempty target exists since a column zero on the target and having zero Laplacian energy is constant, hence zero. For $F$ the whole set its zero extension is the zero matrix. For the square root of the positive semidefinite Laplacian $W_{0}$ of Appendix B.2 use

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sqrt{W_{0}} = \int _{0}^{\infty } [I-x(W_{0}+xI)^{-1}] d\omega ,\qquad d\omega =dx/(\pi \sqrt{x}).}\par
\end{center}
Here $\pi $ in an integral denotes the circle constant. Diagonalization and the substitution $x=t^{2}$ reduce this to the arctangent integral. Similarly $\int (B+xI)^{-1} d\omega =B^{-1/2}$ for positive definite $B$. Every inverse used here for a positive definite matrix with nonpositive off-diagonals is nonnegative entrywise. Indeed, for such a matrix $B$, take $s$ larger than its largest eigenvalue. The matrix $I-B/s$ is entrywise nonnegative and has norm less than one. Expand $B^{-1}$ as $s^{-1}\sum_{k\ge0}(I-B/s)^k$. The series also gives strict positivity within a connected component. We use the integral to estimate the inverse square roots in Appendix B.5. For the off-diagonal sign in $(IV)$, the signed sum of entrance probabilities at $i,j$ cancels unless the first visits to $i$ and $j$ have opposite order in the two walks and the strict prefixes in $C$ together cover the exterior of the pair. This is just the adjacency event of $C$ \S\,1.

\paragraph{Stopping the walk at random times.} If $c_{ij}\ge \mu _{i} \mu _{j}/\sigma $ for all $i\ne j$, use conductances $c_{ij}-\mu _{i} \mu _{j}/\sigma $ and positive killing weights $\mu _{i}/\sigma $. A draw starts at $i$ with intensity $\mu _{i}/\sigma $. At each step choose an edge or killing with probabilities proportional to its weights. Assign the entire finite path to one point of the Poisson process. It suffices to mark each point by the ordered list of distinct labels, giving finitely many independent types. Let $B$ be the Laplacian of the modified conductances plus the diagonal matrix of killing weights. Then the expected counts of visits divided columnwise by $B_{jj}$ form $B^{-1}$, by the first-step equations. This is the model used in $B$ \S\,4. For thinning with additional failed killing $a$ at $i$, put $B'=B+a e_{i} e_{i}^{\mathsf{T}}$ and let $q$ be the success column, $B' q$ equal to the original killing column. The matrix $\operatorname{diag}(q)B'\operatorname{diag}(q)$ realizes the surviving paths. Its killing column is the original one multiplied by $q$. Along each path the intermediate factors of $q$ cancel and the terminal factor restores the original killing probability relative to the increased diagonal. This proves the kernel transformation in $B$ and $G$. The case $\sigma =2Ah$ when $b_{i}\le A$ is admissible since

\begin{center}\setlength{\parskip}{2pt}
\eqline{\mu _{i} \mu _{j}/h \le  -(L^{2})_{ij} \le  (a_{i}+a_{j})c_{ij} \le  2A c_{ij}.}\par
\end{center}
\paragraph{Reduced shift.} In $B$ \S\,5 let $C$ bound $D_{ii}$ above, let $b$ bound $z_{i}$ above and let $r>0$ bound them below. Use $\kappa _{0}\le \kappa =1/(nh)$ with $\kappa _{0}\ge r$. Write $a=\sqrt{r}$, $d'=\sqrt{C}$, $w=(C/b-1)r$. Define

\begin{center}\setlength{\parskip}{2pt}
\eqline{u=(a+2d')/[a(a+d')^{2}],\qquad v=(a^{2}+3ad'+d'{}^{2})/[a^{3}(a+d')^{3}],}\par
\eqline{c=\kappa _{0}+2w+[w^{2}+2w(\kappa _{0}-r)]u+w^{2}(\kappa _{0}-r)v.}\par
\end{center}
Integrating the lower bound on $c_{ij}$ in $B$ \S\,5 gives admissible shift $2h\sqrt{C}/(1+c/C)$. To check the evaluation expand $(x+\kappa _{0})[1+w/(x+r)]^{2}$ as

\begin{center}\setlength{\parskip}{2pt}
\eqline{x+\kappa _{0}+2w+[w^{2}+2w(\kappa _{0}-r)]/(x+r)+w^{2}(\kappa _{0}-r)/(x+r)^{2}.}\par
\end{center}
After division by $(x+C)^{2}$ integrate against $d\omega $. The coefficients of $x$ and the constant term are $1/(2\sqrt{C})$ and $1/(2C^{3/2})$. The other two integrals are $u$ and $v$ times the latter, by the derivatives in $B$ \S\,5. Larger shifts are valid too. This gives the shift $2Afh$ in $E$ and $G$, using the checked lower cut on $f$.

\paragraph{Inputs to the diagonal calculations.} In this paragraph $W$ denotes a local bound on reciprocal degrees, $\ell$ (also written $l$) is half a lower bound on effective resistance, and $g_i$ is the expectation of the completion time multiplied by the indicator that $i$ is last, as in Appendix~\ref{app:B}.4. The constants for blocks 43--148 use exact harmonic sums, rounded down at the lower end and up at the upper end to multiples of $2^{-50}$. At 43--59 put $\varepsilon =.024$, $u=.550$. At 60--148 put $\varepsilon =.018$, $u=.535$. The program checks $\operatorname{log} d<H-.57$ at orders 43--148, $h_{-}<h<h_{+}$ by (III) and the harmonic averages, and the constants in $E$ and $F$. Write $s$ for the largest $d/n$ in the block, $C_{0}=1+\operatorname{max}[(d-1)/d]/H_{0}$ with $H_{0}$ the lower harmonic endpoint, and $c_{0}=1-B/\operatorname{min} d$ with $B=1.230$ or 1.214 respectively. The upper calculation of $L$ uses the second set of constants, with its own $H_{0},h_{-},h_{+}$. Under a cap $U$ on $K_{ii}+2Ah$, write $W=U-(2-2u)Ah_{-}$. Then $1/a_{i}\le W$ and

\begin{center}\setlength{\parskip}{2pt}
\eqline{t_{i} \ge  [1/(s b_{i})+2l-W]/2}\par
\end{center}
by resistance and $K_{ii}\ge 1/a_{i}-2u A h$, with $2l$ the resistance lower bound. To test a proposed upper bound $b$ on $z_{i}$, the square root $y$ in $E$ \S\,2 bounds $b_{i}$ below if $z_{i}\ge b$. Check that the right side with $b_{i}=y$ is positive and

\begin{center}\setlength{\parskip}{2pt}
\eqline{2s y^{2}>c_{0} b,\qquad y+c_{0} b [1/(s y)+2l-W]/2 > C_{0}.}\par
\end{center}
The second expression increases with $y$ thereafter, contradicting (III), using $t_{i}\ge 0$ even if the hitting bound becomes negative.

At a maximizing vertex $t_{i}\ge l$. For a degree upper bound $a^{\ast}$ from $E$ (3) and an upper bound $\nu $ on $\mu _{j}$ put $\nu _{1}(a)=\operatorname{min}(\nu ,h_{+}(C_{0}-a/s)/(c_{0} l))$. Then $\mu _{i}\le \nu _{1}(a_{i})$ by (III). At shift $2Afh$ we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{g_{i}/h \le  a^{\ast}(1+\nu )+(2Af-a^{\ast})\nu _{1}(a^{\ast}).}\par
\end{center}
Indeed first use the actual degree in the right side, by the identity in $B$ \S\,4, then increase to $a^{\ast}$ by the derivative test in $G$ \S\,4. In the individual trial $z_{i}<t$, the low-diagonal branch at $K_{ii}+2Ah\le T$ tests the lower bound

\begin{center}\setlength{\parskip}{2pt}
\eqline{(1-\mu _{i})^{3}+rh(1-\mu _{i})^{2}+2Af \mu _{i}(T-2Ah)}\par
\eqline{\ge  1+.98 r h_{-}-\operatorname{max}(0,3-2Af(T-2Ah_{+})) h_{+}t}\par
\end{center}
for $(T-2Ah)g_{i}/h$. This uses $h_{+}t<.01$ and $K_{ii}\ge (1-\mu _{i})^{2}/a_{i}$. For the higher boxes, if the squared residual in $E$ \S\,3 is bounded by $E_{0}>0$, the off-diagonal inner product in $G$ \S\,4 gives $K_{ij}\le \sqrt{(E_{0}(U-2Ah_{-}))}$ for $j\ne i$. This is the extra cap on $p_{j}$ after adding the shift and dividing by the lower reduced diagonal. Thus the individual test requires neither a degree partition nor a separate expression for the budget of high labels.
%
%
% From checks.tex
\section{The finite checks}\label{sec:checks}
The edge weights range over all nonnegative real numbers. The finite calculations verify bounds valid on entire intervals and certify positivity of quadratic forms. The table gives counts for the calculations in Appendices~\ref{app:I}--\ref{app:M}. Decimal constants in a comparison denote exact rationals. A rounded lower bound may be decreased, and a rounded upper bound increased, at any stage.

\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Orders & Object checked & Count\\
\midrule
3--59 & Quadratic forms, two per order & 114\\
3--59 & Scalar intervals for the spectral test & 1,343\\
43--4599 & Intervals for the maximum tests & 955\\
60--148 & Boxes in the deletion test & 4,212\\
60--4599 & Explicit price steps & 3,176\\
60--4599 & Further steps covered by continuation & 22,182\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Small orders.}
Use the two templates in Appendix~N and the rescaling rule in I.6. For each matrix count signs of the pivots after the downward perturbations in I.6.
For each scalar interval in I.5, bound each quotient of quartics by comparing corresponding coefficients after subdivision. Every accepted lower bound must satisfy the strict scalar test in I.4.

\paragraph{Intermediate orders.}
For each of the groups in F.5 and L.2--L.4 start at the target diagonal and work upwards to 5.
For orders 60 through 148 the ten groups end at
$61,64,68,73,79,88,100,116,134,148$.
In a trial interval $[V,U]$, first use $U$ as the cap and improve the mass bound by G.4. Use this information at a maximizing vertex with diagonal at least $V$.
If the test is inconclusive, halve the interval and retry. A successful exclusion covers the entire interval, and the next interval starts at the preceding upper endpoint.
Finally run the mass calculation with the target itself as cap.
An upper bound below its target would also suffice.
The directed quadrature is in F.3. The second branch of the deletion test is in K.4--K.5.
For the price comparison in L.4, checking the affine inequalities for each of the first 100 stages, or all stages if fewer, suffices together with the continuation estimate. A second calculation also checked the continued steps individually with the same input parameters and price proposals.

\paragraph{Infinite range.}
The last finite comparisons concern only fixed constants in Appendix~M.
They use rational bounds on the exponential and check the payment inequalities through stage 80. The argument for all subsequent stages is analytic.

\paragraph{Reproducibility and scope.}
Appendix~\ref{app:N} records the integer inputs, the results of the price comparisons and the file digests for the arithmetic routines. The names \texttt{small45core}, \texttt{unified45} and \texttt{infinite43} used in the appendices refer to those routines. Each verifies numerical inequalities after the relevant mathematical reductions. The two price calculations share input data, so agreement checks the evaluation of the proposed prices.
\par The Lean proof starts from the \href{https://prove2.me/theorems/5c4a252c-659e-5212-96fa-19fcb0d1c2b7}{TCS-7480 statement} in the \href{https://github.com/vaclavrozhon/TCS500/blob/b8c7c680650176a0e5b4a613c7f16a5b1df24065/Atlas500/GroupC/Chains.lean\#L44}{TCS500 collection}. Appendix~\ref{app:O} describes the formal argument, including the differences between its arithmetic and the checks tabulated here. Section~\ref{sec:verification} links to the public verification record.
\clearpage%
% From equality.tex
\section{Equality}\label{sec:equality}
\begin{proof}[Proof of Theorem~\ref{thm:main}, equality cases]
We know that every minimizing graph has $L=\Pi$. On this graph the last vertex is uniform among the vertices other than the start.
Write $G_{ij}$ for the expected number of visits to $j$ strictly before coverage from $i$, divided by $a_j$. The identity $GL=I-R$ from Appendix~B.1 gives $G\Pi=(n/d)\Pi$.
For the uniform probability column $u$ the coupon collector calculation gives $Gu=H\one$. Expanding $p=u+(p-u)$ yields
\[
 \Gamma(\Pi,p)=p\trans Gp=H+\frac nd\|p-u\|_2^2 .
\]
Thus equality in (II) requires $p=u$, which also suffices.
Applying this with $p=\pi$ and using $c_{ij}=d\pi_iP_{ij}/W$ gives $P_{ij}=W/d$ for distinct $i,j$ and hence $P_{ii}=1-W$. Conversely, in this case the mean time to the next discovery with $k$ missing states is $d/(Wk)$, proving equality. To attain $dH$ we also need $W=1$.
\end{proof}

\paragraph{Use of AI.}
The author directed the project and has checked and understood only a small part of the proof. OpenAI's Codex developed the mathematical argument, implemented the arithmetic checks, wrote the Lean proofs and drafted the manuscript. The computations and the Lean proof were checked locally. Section~\ref{sec:verification} describes the scope of the formalization and the checks on Prove2Me. The manuscript has not undergone independent mathematical review.
%
%
% From references.tex
\phantomsection
\clearpage
\pdfbookmark[1]{Contents}{manuscriptcontents}
\begingroup
\setlength{\parskip}{0pt}
\small
\tableofcontents
\endgroup
\clearpage
\appendix
%
% From details.tex
\clearpage\section{The finite recurrence}\label{app:A}
\subsection{A finite tail bound}
Let $V$ be a finite set of size $n\ge 2$. Let $P$ be a nonnegative real matrix on $V$ with each row summing to one. Assume that for each pair $i,j$ some nonnegative integer $t$ has $(P^{t})_{ij}>0$. A configuration is a pair $(i,S)$ where $i\in S\subseteq V$. It is terminal if $S=V$. Define the linear operator $Q$ on real functions on configurations by

\begin{center}\setlength{\parskip}{2pt}
\eqline{(Q f)(i,S) = 0\qquad \;\text{if}\; S=V,}\par
\eqline{= \sum _{j} P_{ij} f(j,S\cup \{j\})\qquad \;\text{otherwise}\;.}\par
\end{center}
Let $u$ equal one on nonterminal configurations and zero elsewhere. Write $\one$ for the constant one function. The tail recursion is

\begin{center}\setlength{\parskip}{2pt}
\eqline{r_{0}=u,\qquad r_{t+1}=Q r_{t}.\qquad (1)}\par
\end{center}
Thus $r_{t}$ is the mass still uncovered after $t$ transitions. The subscript counts transitions, including a transition from a state to itself. We require no positive diagonal assumption.

Choose $p$ to be the minimum strictly positive entry of $P$. It exists and $0<p\le 1$. For each distinct $i,j$ there is a directed path of positive entries from $i$ to $j$ of length at most $n-1$. Indeed the matrix power recurrence and nonnegativity first give some walk, and removing repeated vertices yields a simple path. From any configuration concatenate such paths to one as yet unvisited vertex at a time until the visited set equals $V$. This takes at most $N=(n-1)^{2}$ steps. From a nonterminal configuration the product of the probabilities along this walk is at least $\varepsilon =p^{N}>0$.

The vector needed for contraction is $u$. The row at a terminal configuration of $Q$ is zero, but $Q^{0}\one$ is still one there. First prove $Q^{N} u\le (1-\varepsilon )\one$ by following the chosen walk. The functions $v_{t}=\one-Q^{t} u$ are nonnegative since $Q$ preserves order and $Q\one\le\one$. They equal one at terminal configurations for every $t$. Off the terminal set $v_{t+1}$ is the $P$ average of $v_{t}$ over the next configurations, hence is bounded below by the term for any chosen successor. At a walk of length $m\le N$ start the backward induction at $v_{N-m}=1$ at its terminal configuration. This gives $v_{N}\ge \varepsilon $. Since $Q\one=u$, the conclusion for $\one$ holds at \textbf{$N+1$}. On functions vanishing at the terminal set, the stronger estimate holds at $N$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{|Q^{N} f| \le  \Vert f\Vert _\infty  Q^{N} u \le  (1-\varepsilon ) \Vert f\Vert _\infty  u.\qquad (2)}\par
\end{center}
The last factor $u$ is valid because $Q^{N} u$ is zero at terminals. The extra step for the constant function matters, for example on the deterministic two-state alternation with $N=1$.

\subsection{First-step equations and uniqueness}
By (2), $Q^{t} u\le (1-\varepsilon )^{k} u$ whenever $t=kN+j$ with $0\le j<N$. This also covers $\varepsilon =1$ by the convention that a zeroth power is one. In particular for any bounded function $f$ vanishing at terminals,

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{t\ge kN} \Vert Q^{t} f\Vert _\infty  \le  N \Vert f\Vert _\infty  (1-\varepsilon )^{k}/\varepsilon .\qquad (3)}\par
\end{center}
For each configuration the infinite sum of $Q^{t} f$ therefore converges absolutely and is the unique solution $F$ of

\begin{center}\setlength{\parskip}{2pt}
\eqline{F=f+QF.\qquad (4)}\par
\end{center}
Existence follows by applying $Q$ to finite partial sums and taking limits in each finite row. Any difference of solutions vanishes at terminals and equals its own image by $Q^{N}$, hence has norm zero by (2). In the case $f=u$ call the solution $F_{P}$. The stationary tail sum for an initial distribution $\pi $ is exactly

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{t\ge 0} \sum _{i} \pi _{i} r_{t}(i,\{i\}) = \sum _{i} \pi _{i} F_{P}(i,\{i\}).\qquad (5)}\par
\end{center}
Indeed the identity holds for partial sums, and (3) justifies passing to a limit. Thus summability is proved before using infinite-sum linearity over the reals.

\subsection{Remove holding and normalize}
Assume now $\pi _{i}>0$, $\sum _{i} \pi _{i}=1$ and $\pi _{i} P_{ij}=\pi _{j} P_{ji}$. Set $d=n-1$, $s_{i}=1-P_{ii}$ and $W=\sum _{i} \pi _{i} s_{i}$. Each $s_{i}>0$ by the path argument. Thus $0<W\le 1$. Define symmetric weights $c_{ij}=d \pi _{i} P_{ij}/W$ for $i\ne j$, $c_{ii}=0$, and $a_{i}=\sum _{j} c_{ij}=d \pi _{i} s_{i}/W$. The weighted graph is connected, and its degree sum is $d$. Define $J_{ij}=c_{ij}/a_{i}$. It is a stochastic matrix with the same positive off-diagonal entries in its support as $P$, so \S\S\,1--2 apply to $J$ as well.

For a probability column $b$, the graph energy at $b$ equals $\sum _{i} b_{i} F_{b}(i,\{i\})$ for the solution of (4) with $J$ in place of $P$ and $f(i,S)=u(i,S)b_{i}/a_{i}$. This definition charges each nonterminal visit including the first one. To match it to the path definition, the induction giving (1) with $f$ instead of $u$ gives the expected charge at step $t$ by expanding the finite sum over paths of length $t$. The bound (3) justifies summation.

For $S\ne V$ the term at $j=i$ in (4) for $F_{P}$ is $P_{ii} F_{P}(i,S)$, since $i\in S$. Isolate that term and divide by $s_{i}$ to obtain

\begin{center}\setlength{\parskip}{2pt}
\eqline{F_{P}(i,S) = 1/s_{i} + \sum _{j} J_{ij} F_{P}(j,S\cup \{j\}).}\par
\end{center}
The terminal value is zero. Multiplying by $W/d$ and using $W/(d s_{i})=\pi _{i}/a_{i}$ shows by uniqueness that $F_{\pi }=(W/d) F_{P}$ pointwise. Combining with (5), the energy at $\pi $ is exactly $W/d$ times the stationary tail sum. Thus the all-column energy inequality $(II)$ of the main proof suffices for the stated model, with no rationality or aperiodicity restriction. This calculation alone does not establish the energy inequality.

%
% From triangle.tex
\subsection{A three-vertex calculation}
Here is a direct check of (II) on three vertices that also illustrates the role of the common distribution.
Use arbitrary connected conductances, with $a,b,c$ opposite vertices $0,1,2$ respectively. Write $s=a+b+c$ and $D=ab+bc+ca$. Both are positive. Take $p=(u,v,w)\trans$ with $u+v+w=1$, and charge $p_i$ divided by the degree on each visit to $i$ before coverage.
Let $X_i$ denote the expected total charge from $i$, and put $G=\sum_i p_i X_i$.
The target at this scale is $2sG\ge3$.

When the walk starts at 0, the first move is to 1 with probability $c/(b+c)$ and to 2 with probability $b/(b+c)$. In the first case, write $Y$ and $U$ for the remaining expected charges to hit 2 from 1 and 0, respectively. Then
\[
 (a+c)Y-cU=v,\qquad (b+c)U-cY=u,
 \qquad DY=(b+c)v+cu.
\]
Eliminating the other two-state system in the same way gives
\[
 D X_0=\left(s-\frac{bc}{b+c}\right)u+cv+bw .
\]
The point is that there is an exact square in this expression. Substituting $u=1-v-w$ gives
\begin{align*}
 D uX_0={}&s u^2+cuv+buw-b(v-1/2)^2-c(w-1/2)^2\\
 &+\frac{[b(v-1/2)-c(w-1/2)]^2}{b+c}.
\end{align*}
Sum this identity and its two cyclic variants. The terms outside the three squares with denominators sum to $s/2$. Consequently $2sG\ge s^2/D\ge3$, where the last step follows by summing the three squared differences of edge weights.
This check also works when one edge is absent.
\clearpage\section{Minimum equations and discovery laws}\label{app:B}
\subsection{Existence and the choice of starting law}
We use the normalization of Section~2. Appendix A accounts for every transition before the last new label, including the holding steps. To prove $(II)$ it remains to work on a connected graph with an arbitrary common starting and charging column.

For a connected normalized Laplacian $L$ of trace $d$, write $G$ for the matrix of mean visit counts strictly before coverage, with column $i$ divided by $a_i$, and $R$ for the last-state transition. Before a nonempty target set $F$ the analogous count matrix equals the grounded inverse $Z_{F}$ of $L$ on its complement extended by zeros (here the subscript names the target), by left multiplication of the first-step equations by the degree diagonal. Inclusion-exclusion over unseen targets at each time gives $G$ as the signed sum of these symmetric matrices. Approaching a disconnected limit forces the charge for every probability $p$ to diverge. On either side of a fixed vanishing cut with $p$-mass at least $1/2$, the charge until exit is at least $1/(4w)$, where $w$ is the cut weight, by testing the inverse against the indicator. More explicitly, on the side $A$ test the grounded inverse on the restriction of $p$. Cauchy--Schwarz gives a lower bound $p(A)^{2}/(1_{A}^{\mathsf{T}} L 1_{A})$. This contribution to pre-cover cost ends upon leaving $A$ and the remaining costs are nonnegative. Compactness of the closed nonnegative weight simplex and of the probability simplex, together with continuity of the grounded inverses on connected graphs, now gives a minimizing pair.

Summing expected increments up to coverage gives $GL=I-R$. A stationary column $\mu $ for $R$ satisfies $LG\mu =0$. The symmetric matrix $\sqrt{L} G \sqrt{L}$ is positive semidefinite because its eigenvalues equal those of $I-R$, hence are real and nonnegative. It follows that $G$ is nonnegative as a quadratic form on contrasts, since these are precisely the range of $\sqrt L$. By connectivity $G\mu$ is a constant column, say $\gamma\one$. Given another probability column $p$, the cross term vanishes in
\[
  p\trans Gp=\gamma+(p-\mu)\trans G(p-\mu)\ge\gamma .
\]
Thus $\mu$ minimizes the payment on this graph. For $L=\Pi $, the projection onto contrasts, the uniform column is stationary for $R$ by symmetry. It gives energy $H$ since each visit costs $1/d$ and the waiting means are $d/j$ with $j$ unseen. At two states the charge is twice the sum of the squared masses.

\subsection{First variation and boundaries}
For each $F$ let $u_{F}$ be its entrance law from $\mu $ and $v_{F}=Z_{F} \mu $. Then $Lv_{F}=\mu -u_{F}$. With signs $(-1)^{|F|+1}$ write $B$ and $J$ for the signed sums of $v_{F} v_{F}^{\mathsf{T}}$ and $u_{F} u_{F}^{\mathsf{T}}$. The signed sum of $u_{F}$ is the last law by cancellation on the later vertices. Thus $LBL=J-\mu \mu ^{\mathsf{T}}=:W_{0}$. For two independent discovery orders the maximal vertices under the relation ``later in both'' form a list in the first order and its reverse in the second. For $i\ne j$ the signed contribution to $J_{ij}$ is $-1$ precisely for a forward consecutive pair $i,j$ on this list. Indeed the optional other members are the intersection of the strict successors of $i$ in the first and of $j$ in the second order. If nonempty, this intersection contains a maximal vertex. The opposite orientation has equal probability. The endpoints are independent with law $\mu $. Closing the path gives $W_{0}$ as half the expected cycle Laplacian, with two edges for length two and zero for one vertex. Thus $J_{ij}\le 0$ off diagonal, and $W_{0}$ dominates the variance form of $\mu $ by the closing edge. Its diagonal at $i$ is at least $2\mu _{i}(1-\mu _{i})$, by the event that exactly one endpoint is $i$. Also $\mu _{i}\le 1/2$ since first and last cannot coincide.

%
% From boundary.tex
\paragraph{Why no edge can be missing.}
Keep $\mu$ fixed. The graph still minimizes the cost, whose derivative in a Laplacian direction $D$ is $-\tr(BD)$. Indeed, for each target $F$ we differentiate the inverse of the submatrix obtained by deleting the rows and columns in $F$. The identity for the derivative follows by differentiating the product with the original submatrix. All of these submatrices stay invertible in a neighborhood of the minimum.
We have
\[
 \tr(BL)=\gamma>0,\qquad \Pi B\Pi=MW_0 M,
\]
where $M$ inverts $L$ on contrasts and vanishes on constants. The first identity follows by summing $v_F\trans L v_F=\mu\trans v_F$, since $u_F$ is supported on $F$ and $v_F$ vanishes there. The second follows from $LBL=W_0$.

For $i\ne j$ set $s_{ij}=B_{ii}+B_{jj}-2B_{ij}$.
Moving a small amount of conductance from any positive edge to any other pair is feasible. Its one-sided derivative is the sensitivity $s$ of the edge losing weight minus the sensitivity of the pair gaining weight. Thus all positive edges have a common sensitivity and every other pair has at most this sensitivity. Since
\[
 \sum_{i<j}c_{ij}s_{ij}=\tr(BL)=\gamma,\qquad
 \sum_{i<j}c_{ij}=d/2,
\]
the common value is $2h$ for $h=\gamma/d$.

Define the symmetric matrix $E$ by $E_{ii}=0$ and $E_{ij}=h-s_{ij}/2$ off the diagonal. It is entrywise nonnegative and vanishes on every edge of positive weight.
Since $E-(B-hI)$ is a sum of a matrix constant along rows and a matrix constant along columns, we have
\[
 LEL=W_0-hL^2 .
\]
If $E_{ij}>0$, then $c_{ij}=0$ and $(L^2)_{ij}=\sum_k c_{ik}c_{jk}\ge0$. Also $(W_0)_{ij}\le0$ by the two-order calculation. Thus $E_{ij}(LEL)_{ij}\le0$ for every $i,j$. On summing, we obtain
\[
 0\ge\sum_{i,j} E_{ij}(LEL)_{ij}
 =\frac14\sum_{i,k,j,l}c_{ik}c_{jl}
       (E_{ij}-E_{kj}-E_{il}+E_{kl})^2\ge0 .
\]
The identity follows by applying the usual Laplacian quadratic form first to the rows and then to the columns.
For a positive edge $ik$ the difference of rows $i,k$ is therefore constant along every positive edge $jl$. Connectivity makes it constant everywhere. Applying connectivity once more gives the same conclusion for any two rows. Evaluating their difference at the two diagonal positions and using symmetry and the zero diagonal gives $E=0$.

This proves $W_0=hL^2$. Two nonadjacent vertices now have no common neighbor, since otherwise $(L^2)_{ij}>0$. A shortest path between nonadjacent vertices would contain a path of length two with nonadjacent ends. Therefore the graph is complete. Any vertex other than the start can be visited last with positive probability, so $R$ has positive off-diagonal entries and $\mu$ has full support. Finally $D_2=L^2+\mu\mu\trans/h=J/h$ has nonpositive off-diagonal entries.

\subsection{Accounting on a trace}
For $n\ge 3$ deleting $i$ gives a connected network on the others, with weights $c_{jk}+c_{ji} c_{ik}/a_{i}$ and trace $d-b_{i}$ for $b_{i}=(L^{2})_{ii}/a_{i}$. Writing $p_{j}=c_{ij}/a_{i}$, the initial column there is $\mu _{j}+\mu _{i} p_{j}$. An attempt at $j$ costs $\mu _{j}/a_{j}$ plus a mean $\mu _{i} p_{j}/a_{j}$ for an intermediate visit to $i$. It returns immediately to $j$ via $i$ with probability $a_{i} p_{j}^{2}/a_{j}$. Dividing by the success probability gives the trace cost per step, with the induced initial column as cost column. No conditional independence of this payment and the next destination is needed. The decision to take a trace step is known before the attempt. The trace stops at coverage of the others, and whether $i$ is still unseen is measurable there. Its probability is $\mu _{i}$. With $K_{ij}=(e_{i}-\mu )^{\mathsf{T}}M(e_{j}-\mu )$ the hit cost from $j$ is $K_{ii}-K_{ij}$ by the grounded equations. Conditional on missing $i$ we therefore still pay at least $t_i=\min_{j\ne i}(K_{ii}-K_{ij})$. When the original walk starts at $i$, it pays $\mu_i/a_i$ before entering the traced set. This contributes $\mu_i^2/a_i$ to the mean. Rescaling the trace to $d-1$ multiplies the cost by $(d-b_i)/(d-1)$. The preceding order therefore gives
\[
 \gamma\ge\frac{d-1}{d-b_i}(H-1/d)+\frac{\mu_i^2}{a_i}+\mu_i t_i .
\]
Appendix~O.6 gives a direct algebraic proof of this estimate. In what follows we drop the middle term.
In particular, with deficit $x=H-\gamma $ and $z_{i}=\mu _{i}/h$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{b_{i}+(1-b_{i}/d) z_{i} t_{i} \le  1+(d-1)(1/d-x)/(H-x)}\par
\eqline{\le  1+(d-1)/(dH).}\par
\end{center}
Since $\operatorname{tr} L^{2}>d$ at a nonuniform graph, some $b_{i}>1$. Hence $x<1/d$. The upper bound on $b_{i}$ in this display can be used to lower the coefficient of $z_{i} t_{i}$. This is where the preceding-order hypothesis enters. This argument does not assume $\gamma <H$.

\subsection{Poisson model, deletion and the last label}
Locally $R$ now means $K+\sigma \one\one\trans$ with $\sigma >0$ such that $c_{ij}\ge \mu _{i} \mu _{j}/\sigma $. Direct multiplication gives $R$ inverse equal to $L+\mu \mu ^{\mathsf{T}}/\sigma $, a conductance Laplacian with positive killing weights $\mu /\sigma $ added on the diagonal. Concatenating the independent killed paths gives transitions to distinct $j$ with probability $c_{ij}/(a_{i}+\mu _{i}^{2}/\sigma )$ by splitting between continuation and restart. Deleting repetitions gives the original jump law, so even the full order agrees.

For an arbitrary killed model let $R$ denote the inverse of its grounded matrix and let draws start at intensities equal to the killing weights. The expected visits per unit time divided by the destination diagonal are all one by the inverse equations. Conditioning on first reaching $F$ within a draw gives $R_{FF}$ times the entrance intensity vector equal to one. Its sum $r_{F}$ is the Poisson rate and its normalization is the entrance law $u_{F}$, independent of the first time. At the shifted model $R u_{F}$ on $F$ is constant of value $\sigma +\mu ^{\mathsf{T}}v_{F}$, using \S\,2. Inclusion-exclusion then gives $E Y=\sigma +\gamma $ for the completion time $Y$. Let $\ell$ denote the last label and put $g_j=\E[Y\one\{\ell=j\}]$, where $\one\{\cdot\}$ denotes an indicator. Then $g_{j}=(RJ)_{jj}$, by cancellation over the subsets later than $j$ when the first hit of $F$ is at $j$. Inserting \S\,2 gives $g_{j}=h(a_{j}-(L\mu )_{j})+\sigma \mu _{j}$. Since on this event $Y$ is the first arrival time at $j$, integrating the lesser of $\mu _{j}$ and $\exp(-t/R_{jj})$ gives $g_{j}\le R_{jj} \mu _{j}(1-\log \mu _{j})$.

For a fixed target subset the differential of its completion mean in $R$ is the trace pairing with the signed sum of entrance-law outer products, by differentiating $1/r_{F}$. The latter matrix is positive semidefinite. At each realization of two orders the symmetrized signed matrix is diagonal one at retained vertices with $-1/2$ at path edges, zero elsewhere. It is diagonally dominant. Here and below the order in a draw resolves ties. For clarity, multiplying the differential matrix on the left by the target kernel gives diagonal entries equal to the corresponding last-label moments. Indeed for each nonempty subset $F$ of the target, the restricted kernel times its entrance law is constant $1/r_{F}$ on $F$. Multiplication and cancellation therefore give just the completing times weighted by their last-label indicators, exactly as for the whole set.

At label $i$ write $S=R_{ii}$ and $p_{j}=R_{ij}/S$. Thinning draws by a factor per visit to $i$ amounts to adding a killing rate $u/[(1-u)S]$ at $i$ and suppressing failed draws, $0\le u<1$. The success probabilities $1-up_{j}$ follow by the rank-one inverse formula. The diagonal change of basis by these probabilities cancels in each surviving path intensity. The new kernel has entries

\begin{center}\setlength{\parskip}{2pt}
\eqline{(R_{jl}-uS p_{j} p_{l})/[(1-up_{j})(1-up_{l})].}\par
\end{center}
Its derivative consists of two diagonal scalings and a negative rank-one term. Dropping the latter against the positive semidefinite differential bounds the derivative of the mean by twice the expectation of the product of time and $p_{j}/(1-up_{j})$ at the completing label $j$. With $p_{j}\le \eta <1$ on the target set this proves the factor $(1-\eta )^{-2}$ at $u=1$. Singleton draws keep the limit finite. Appendix $G$ \S\,3 refines this estimate using weighted last-label moments.

\subsection{Spectral inputs}
For distinct $i,j$, condition on the first path before $i$. In the second path begin counting visits to $j$ upon joint coverage outside $i$, stopping before hitting $i$. On a first counted visit the mean number counted divided by $a_{j}$ is the resistance $r_{ij}$, by grounding at $i$. Inclusion-exclusion gives the unconditional mean divided by $a_{j}$ as the $(i,j)$ entry of the signed sum of $u_{F} v_{F}^{\mathsf{T}}$. This sum is $\mu  \gamma\one\trans-LB$ by \S\,2. Its diagonal vanishes, and subtracting the $(i,i)$ entry gives $h(a_{i}+c_{ij})$ since $\Pi B\Pi =h\Pi $. The event of any counted visit requires retention of $i$ and excludes the opposite adjacency of the two orders. This proves $C$ (2). Averaging orientations, bounding the common-neighbor sum by the mean of squared norms and testing $e_{i}-e_{j}$ gives, with $b_{i}\le A$, $v=(a_{i}+a_{j})/(2A)$, $q=v+c_{ij}/A$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{q/(A r_{ij}) \le  2v-q^{2}+\;\text{error}\;,\quad r_{ij}\ge 2/(Aq),\quad v^{2}+(q-v)^{2}\le v.}\par
\end{center}
Here error bounds $\mu _{i}(\mu _{i}+\mu _{j})/(hA^{2})$ and its reverse. The three rational checks in $E$ \S\,1 and $F$ \S\,5 exclude $r_{ij}<2\ell $ by these inequalities.

Fix the second order ending at $j$. In the first walk target $j$ and repeatedly target the last vertex of the fixed order still unvisited. A vertex passed over is dominated by that leg's target, so these targets are precisely the retained list. By the hitting formula the first hit costs $K_{jj}$ in expectation, and each open leg $a\to b$ costs $(r_{ab}+K_{bb}-K_{aa})/2$ conditionally on the past. The endpoint has law $\mu $. This gives the conditional expected sum of resistances $2\gamma -K_{jj}-\sum  \mu _{i} K_{ii}$. It bounds the expected number $N$ of legs by $D_{0}/(2\ell )$ given either endpoint, where $H_{+}\ge H$ and $D_{0}=2(H_{+}-\min K_{ii})$. The chance of zero legs conditional on $j$ is $\mu _{j}$. For the two endpoint values $X,Y$ of a $\mu$-centered function of variance $V$, and $\nu _{0}$ bounding every $\mu _{j}$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{E[N(X-Y)^{2}] \le  2V+2 E[(N-1)_{+}(X^{2}+Y^{2})] \le  (2D_{0}/\ell -2+4\nu _{0})V.}\par
\end{center}
Cauchy--Schwarz on the expected counting measure of legs pairs their differences with $X-Y$, with inner product $2V$. Thus the open legs contribute at least $\alpha V$ to $hL^{2}$ with $\alpha =\ell /[D_{0}-\ell (1-2\nu _{0})]$, in addition to $V$ from the closing edge. If $r\le z_{i}\le b$ for every $i$, then on contrasts $V\ge hr$ times the squared norm, by minimizing over the centering constant. This proves the norm bound $m=1/\sqrt{[(1+\alpha )r]}$.

\textbf{Inverse formulas.} For $t>0$ put $T=(D_{2}+tI)^{-1}$, $v=Tz$, $a=\mu ^{\mathsf{T}}v$, $\kappa =1/(nh)$. The row sums of $D_{2}$ are $z$, so $T$ is nonnegative by the minimum principle and $r/(t+r)\le v_{i}\le b/(t+b)$. Write $C=I-\one\mu\trans$. The rank-one update and its centered version are

\begin{center}\setlength{\parskip}{2pt}
\eqline{R=(L^{2}+tI)^{-1}=T+hvv^{\mathsf{T}}/(1-a),}\par
\eqline{CRC^{\mathsf{T}}-T=h(\one-v)(\one-v)\trans/(1-a)-h\one\one\trans.}\par
\end{center}
Here $\one$ denotes the all-ones column. Testing $T$ against this column gives $1-a=ht(n-t\one\trans T\one)\le t/(t+\kappa )$. In the other direction $D_{2}\ge \operatorname{diag} z$ by its signs and row sums. Invert this bound and use the chord of $u/(t+u)$ on $[r,b]$ to get $1-a\ge t(t+\beta )/[(t+r)(t+b)]$ for any $0<\beta \le br/\kappa $. Integrating the centered formula with $dt/(\pi \sqrt{t})$ therefore gives, with $Q=D_{2}^{-1/2}$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{K_{ij}-Q_{ij} \le  h (b-r-\beta -\sqrt{(r\beta )})/(\sqrt{r}+\sqrt{\beta }).}\par
\end{center}
Indeed the upper integrand divided by $h$ is $t(t+b)/[(t+r)(t+\beta )]-1$. For the uncentered $M$ subtract $\one\one\trans/(nt)$ from $R$ before integrating. Dropping $T$ and using the lower bounds on $v$ and $1/(1-a)$ gives $M_{ij}\ge -h(3\kappa -r)/(2\sqrt{r})$, by integrating $[r^{2}(t+\kappa )/(t+r)^{2}-\kappa ]/t$.

\textbf{Admissibility.} If $D_{2},ii\le B$ with $B\ge b$, the ith row equation and the lower bound on $v$ give

\begin{center}\setlength{\parskip}{2pt}
\eqline{v_{i} \ge  z_{i} [1+w/(t+r)]/(t+B),\quad w=(B/b-1)r.}\par
\end{center}
In fact the lower expression with the true diagonal and $b=z_{i}$ decreases upon enlarging that diagonal because $z_{i}\ge r$. For $i\ne j$, integrating $t R_{ij}$ gives $c_{ij}$. Its lower integrand divided by $\mu _{i} \mu _{j}/h$ is $(t+\kappa )[1+w/(t+r)]^{2}/(t+B)^{2}$. The integrals of $1/[(t+B)^{2}(t+r)]$ and $1/[(t+B)^{2}(t+r)^{2}]$ are minus the $B$ derivative and the mixed derivative of $1/[\sqrt{(Br)}(\sqrt{B}+\sqrt{r})]$. These give exactly the coefficients $u$ and $v$ in Section~\ref{sec:inputs} after multiplying by $2B^{3/2}$. In bounding $\kappa -r$ from below the checker enforces $r\le \kappa _{0}$. The initial shift $2Ah$ follows directly from $(IV)$ as in Section~\ref{sec:inputs}.

\clearpage\section{Two prefixes}\label{app:C}
\subsection{Suffixes of walks ending at i}
Consider a connected graph with Laplacian $L$ on $V$. We initially allow an arbitrary strictly positive probability column $\mu $ for both starting and charging. The charge per visit to $x$ is $\mu _{x}/a_{x}$. Let $X$ and $Y$ be independent jump walks from $\mu $. Their orders are the permutations given by first appearances. Write $\pi _{i}$ for the probability $i$ is last in one order. Write $J_{i}$ for the probability that the two prefixes strictly before the first visits to $i$ together cover $V\setminus \{i\}$. Call $i$ retained on this event.

Fix distinct $i,j$. Let $b_{ij}$ be the probability that $X$ hits $i$ first in the pair, $Y$ hits $j$ first, and their paths strictly before these two hits together cover $V\setminus \{i,j\}$. This is the adjacency probability in $B$ \S\,2. In particular $b_{ij}=b_{ji}$. Write $r_{ij}=(e_{i}-e_{j})^{\mathsf{T}} M(e_{i}-e_{j})$, the effective resistance, and $u_{i},u_{j}$ for the probabilities of hitting the pair first at $i,j$ from $\mu $.

On the event that $i$ is retained, let $\tau $ be the first time at which $Y$ through that time together with the whole $X$ prefix before $i$ covers $V\setminus \{i\}$. If the $X$ prefix alone suffices start counting $Y$ at time zero. We count visits of $Y$ from $\tau $ inclusive until it reaches $i$, which can give the empty string. Let $A_{ij}$ be the expected number of counted visits to $j$ divided by $a_{j}$, with zero if $i$ is not retained. In fact if $F$ is a nonempty target set, let $u_{F}$ be its first-hit distribution and $v_{F}$ its column of mean charges to hit $F$. Inclusion-exclusion gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{A_{ij} = \sum _{F\ni i} (-1)^{|F|+1} u_{F}(i) v_{F}(j).}\par
\end{center}
Indeed the term $v_{F}(j)$ counts visits to $j$ before hitting $F$ from $\mu $, divided by $a_{j}$, by reversing each path up to that visit. For a fixed $X$ prefix and a marked visit in the $Y$ prefix, the other elements of $F$ can be any subset of vertices still missed by both. Their signs cancel unless the visit is counted.

We have

\begin{center}\setlength{\parskip}{2pt}
\eqline{\max\{b_{ij}, \pi _{i} u_{j}\} \le  A_{ij}/r_{ij} \le  J_{i} - \max\{b_{ij}, \pi _{i} u_{i}\}.\qquad (1)}\par
\end{center}
To see this, condition on $X$. The first counted visit at $j$, if there is one, is a stopping time in $Y$ since the required set is now specified. The expected number of visits to $j$ from this point before $i$ is $a_{j} r_{ij}$, including the first one. This follows by grounding $L$ at $i$, since the solution with unit injection at $j$ and zero boundary at $i$ has value $r_{ij}$ at $j$. Thus $A_{ij}/r_{ij}$ is exactly the probability of at least one counted visit to $j$. This occurs on the event defining $b_{ij}$ and also when $X$ has $i$ last and $Y$ hits $j$ before $i$. Conversely the event defining $b_{ji}$ has $i$ retained but $Y$ hits $i$ before $j$, as does the event that $X$ has $i$ last and $Y$ hits $i$ before $j$. These observations give both sides of (1). In particular we need no independence between the event defining $b_{ij}$ and the event that $X$ has $i$ last.

At the global minimum of $B$ normalize $\operatorname{tr} L=d=n-1$, put $h=\gamma /d$ and take $\mu $ stationary for the last-vertex transition. By $B$ \S\S\,1--2,5,

\begin{center}\setlength{\parskip}{2pt}
\eqline{\pi _{i}=\mu _{i},\qquad J_{i}=h(L^{2})_{ii}+\mu _{i}^{2},\qquad b_{ij}=-h(L^{2})_{ij}-\mu _{i} \mu _{j},}\par
\eqline{A_{ij}=h(a_{i}+c_{ij}).}\par
\end{center}
For example a necessary condition at every ordered pair is

\begin{center}\setlength{\parskip}{2pt}
\eqline{(a_{i}+c_{ij})/r_{ij} \le  (L^{2})_{ii}+(L^{2})_{ij}+\mu _{i}(\mu _{i}+\mu _{j})/h.\qquad (2)}\par
\end{center}
\subsection{A Poisson bound for the same adjacency}
Consider independent Poisson draws, each giving an ordered list of vertices. Assume finitely many possible lists and positive individual rates. This includes the walks of $B$ \S\,4 after retaining only first visits. Write $Y$ for the time at which all vertices have been seen and $\ell $ for the last in the order, using the order in a draw to resolve ties. Define $\pi _{i}$ and $b_{ij}$ by the orders of this model, and $g_{i}=E[Y 1\{\ell =i\}]$.

Let $a,b$ be the rates of draws that hit the pair first at $i,j$ respectively, $r=a+b$, $m$ the rate of draws containing $i$, and $\delta =r-m$ the rate containing $j$ but missing $i$. Assume $a,b,\delta $ positive. We require that in draws hitting the pair first at $j$, the prefix strictly before $j$ has the same distribution whether or not the draw continues on to $i$, whenever these conditionings have positive probability. This follows from the Markov property in the walk model.

For each $t\ge 0$ let $f(t)$ be the probability of covering $V\setminus \{i,j\}$ using three independent sources. Use the draws avoiding the pair through time $t$, a prefix strictly before the pair from a draw hitting it first at $i$, and the corresponding prefix from a draw hitting it first at $j$. Then $f$ is nondecreasing. We have

\begin{center}\setlength{\parskip}{2pt}
\eqline{b_{ij} = ab \int _{0}^{\infty } t \exp(-rt) f(t) dt,}\par
\eqline{E[\varphi (Y) 1\{\ell =i\}] \ge  a \int _{0}^{\infty } \varphi (t) \exp(-mt) (1-\exp(-\delta t)) f(t) dt\qquad (4)}\par
\end{center}
for any nonnegative measurable $\varphi $. Indeed in two independent copies, integrate over their first pair times with the indicated orientations. Their joint density at $x,y$ is ab $\exp(-r(x+y))$, and the two earlier collections of draws avoiding the pair have the law of one such collection through $x+y$. This gives the first identity. In a single copy require that the first draw containing $i$ arrives at time $t$ and visits $i$ first in the pair. Independently there must be at least one earlier draw hitting $j$ and avoiding $i$. Keep the prefix of the first such earlier draw and the prefix of the draw at $t$. By the assumption on the $j$ prefix and independence of the Poisson processes, these have the required laws. Together with the draws avoiding the pair they suffice for coverage with probability $f(t)$, since $j$ has also been seen. There may be other ways to complete. This proves (4).

\clearpage\section{The endpoint inequality}\label{app:D}
\subsection{Endpoint lemma}
Let $t>0$, $0\le w<\eta <P<1$, $0\le a\le 1$ and $b\ge 1$. For $\eta \le p\le P$ set

\begin{center}\setlength{\parskip}{2pt}
\eqline{G(p) = -\log(1-\exp(-t(1-p)/(1+p))) / [(1+p)^{a} (p-w)^{b}].}\par
\end{center}
Then $G$ has its maximum at an endpoint. This includes $a=b=1$ for the products in $G$ \S\,3 and $M$ \S\,2.

\textbf{Proof.} Substitute $q=(1-p)/(1+p)$ and $A=(1+w)/(1-w)$. Thus $0<q<1/A$. $Up$ to a constant positive factor the function becomes

\begin{center}\setlength{\parskip}{2pt}
\eqline{g(q) (1+q)^{a+b}/(1-Aq)^{b},\qquad g(q)=-\log(1-\exp(-tq)).}\par
\end{center}
The second derivative of $\log g$ is strictly positive. Indeed $g$ is the sum of $\exp(-mtq)/m$ over $m\ge 1$. After normalizing these summands to probabilities, the derivative in question is the variance of mt. Termwise differentiation twice is justified locally by geometric decay. The remaining logarithmic derivative is

\begin{center}\setlength{\parskip}{2pt}
\eqline{D=(a+b)/(1+q)+bA/(1-Aq).}\par
\end{center}
We show that every stationary point of the logarithm of the product has strictly positive second derivative. This follows already if $D'\ge 0$. Otherwise write $c=\sqrt{(a+b)}$, $d=\sqrt{b}$. Then $dA/(1-Aq)<c/(1+q)$, so $c>d$ and $q<(c-d)/(c+d)$ using $A\ge 1$. Consequently

\begin{center}\setlength{\parskip}{2pt}
\eqline{1/q > (c+d)^{2}/a \ge  (c+d)^{2},\quad D < c^{2}+cd,\quad D' \ge  -D.}\par
\end{center}
In particular $1/q-D>1$. At a stationary point $g'/g=-D$. Since $-g''/g'=t/(1-\exp(-tq))\ge 1/q$, the second derivative of the logarithm is at least $D'+D(1/q-D)>0$. This rules out an interior maximum. $\square $

\clearpage\section{Initial mass bounds and projection}\label{app:E}
\subsection{Statement and resistance correction}
Write $n$ for the number of vertices, $d=n-1$, $H$ for the sum of the first $d$ reciprocal integers and $\gamma $ for the minimizing common-column energy. Let $L$ be the minimizing Laplacian with trace $d$ and let $\mu $ be its minimizing probability column invariant for taking the last discovery. Write $M$ for the inverse of $L$ on columns of sum zero, extended by zero on constants. For coordinate columns $e_{i}$ put

\begin{center}\setlength{\parskip}{2pt}
\eqline{a_{i} = L_{ii},\qquad b_{i} = (L^{2})_{ii}/a_{i},\qquad h = \gamma /d,\qquad z_{i} = \mu _{i}/h,}\par
\eqline{K_{ij} = (e_{i}-\mu )^{\mathsf{T}} M (e_{j}-\mu ),\qquad t_{i} = \min_{j\ne i}(K_{ii}-K_{ij}).}\par
\end{center}
Assume $H-1/d < \gamma  \le  H$ and, for every $i$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{b_{i} + (1-b_{i}/d) z_{i} t_{i} \le  1 + (d-1)/(dH).\qquad (1)}\par
\end{center}
These are the induction inputs of \S\,2. The table and its conclusions below are for \textbf{$60\le n\le 148$ only}. The estimates that follow are also used with different constants at 43--59 as in $F$ \S\,5, and with different target values at 149--4599 as in $L$ \S\,3. The checker needs the weak upper endpoint only, so the comparisons also work at $\gamma =H$ if (1) holds. For each pair $(A,U)$ in the table assume every $b_{i}\le A$. Then every $K_{ii}+2Ah$ is less than $U$. Also all $z_{i}$ lie between the initial lower bound of \S\,2 multiplied by the last column and the upper bound of that section, evaluated at this $U$. The program checks each lower bound improvement by the individual tests of \S\,3 and $G$ \S\,4.

\begin{center}\begin{tabular}{@{}lcc@{}}\toprule
A & $U$ & factor\\
\midrule
1.079 & 1.460 & 1.32\\
1.214 & 1.600 & 1.32\\
\bottomrule\end{tabular}\end{center}
The resistance of a pair of distinct vertices $i,j$ is $R=K_{ii}+K_{jj}-2K_{ij}$. Set $v=(a_{i}+a_{j})/(2A)$ and $q=v-L_{ij}/A$. The two-prefix comparison of $B$ \S\,5 and $C$ \S\,1 and the rough mass bounds of \S\,2 here give

\begin{center}\setlength{\parskip}{2pt}
\eqline{v^{2}+(q-v)^{2}\le v,\qquad q/(AR)+q^{2}\le 2v+.067,\qquad q\ge 2/(AR).}\par
\end{center}
Fix $q_{0}=1/.865$. Under $R<1.73/A$ we have $1/(AR)>q_{0}/2$ and $q>q_{0}$. Consequently

\begin{center}\setlength{\parskip}{2pt}
\eqline{2v+.067 \ge  q/(AR)+q^{2} > 1.5 q_{0}^{2}.}\par
\end{center}
This gives $v>v_{0}=.75q_{0}^{2}-.067/2$. Since $v\le 1<q_{0}$ and $4v_{0}-2q_{0}-1>0$, the first inequality above contradicts $v_{0}^{2}+(q_{0}-v_{0})^{2}>v_{0}$. Thus $R\ge 1.73/A$ as needed. The program tests the polynomial at the fixed $q_{0}$.

\subsection{Conditional masses and the smaller shift}
For a block of orders let $H_{0},G$ enclose the harmonic sums and $h_{-},h_{+}$ enclose the possible $h$ strictly. Let $s_{-},s$ be the smallest and largest $d/n$. The function \texttt{clock} checks the harmonic bounds, $\log d < H-.57$ and the preliminary scalar bounds used below. In particular at 60--148, with $B=1.214$, the inequalities $a_{i}\le s b_{i}$, $\mu _{i}\le 1/2$ and $2\mu _{i}(1-\mu _{i})\le h a_{i} b_{i}$ imply $\mu _{i}<.064$ and $z_{i}\le .535 a_{i} b_{i}$. The resulting bounds on the diagonal of $D=L^{2}+\mu \mu ^{\mathsf{T}}/h$ and the error in the resistance comparison are $D_{ii}\le 1.018 A^{2}$ and $2h z_{i}^{2}\le .067 A^{2}$. The same function verifies the initial exclusion of a maximum shifted diagonal at least five, using level .17 as in $G$ \S\,4. Both strict bounds on $h$ remain valid at $\gamma =H$. The upper endpoint exceeds the first $H/d$ in the block by at least two grid units.

Temporarily assume all $K_{ii}+2Ah\le U$ for an upper endpoint $U\le 5$. Put $W=U-.930 A h_{-}$. The coordinate bound $K_{ii}\ge (1-\mu _{i})^{2}/a_{i}$ gives $W\ge 1/a_{i}$. In \texttt{setup} the upper bound $b$ on all $z_{i}$ uses the test in Section~\ref{sec:inputs} and a grid of spacing .00001. In particular a candidate $b$ bounds $z_{i}$ if $z_{i}\ge b$ would force $b_{i}\ge y$, with $y$ the lower square root of $2b(1-h_{+}b)/s$, and hence violate (1) by substituting the increasing lower bound on its left side. The other option is the unconditional bound $s A^{2}/(2\cdot .936)$. Bisection only finds passing values. No monotonicity of the success predicate is needed.

For the lower bound use $G$ \S\,2 with ten terms. When the rate ratio is at least $x$ in (0,1], a lower bound $\varepsilon (x)$ on the correction is the sum of $y^{j}/j$ for $j=2,\ldots ,11$ and $y=x/(k+x)$, summed over $k=1,\ldots ,10$. Indeed the full sum over $j\ge 2$ is $\log(1+x/k)-x/(k+x)$, increasing in $x$. The correction applies up to mass $1/30$ by the tangent argument of $G$ \S\,2. To check the constants, write $H_{11}$ for the eleventh harmonic sum. The degree-12 partial sum for $\exp(2.398)$ exceeds 11, so $\log(11)-H_{11}+1<.38$. Also $\log(3)>2(1/2+1/24+1/160)>1.09$. Thus the tangent slack is at least $1/3+\log(3)-1-.38>0$. With $\varepsilon =\varepsilon (1/(AU))$ pick $C>1$ satisfying

\begin{center}\setlength{\parskip}{2pt}
\eqline{\exp((C-1)H_{0}-.43+\varepsilon )(1-.018/H_{0}) > C U W.\qquad (2)}\par
\end{center}
This retains $W$ in the logarithm. The trial probability $p=h/(C H U W)$ is below $1/d$ since $UW>1$. From (2) and $\log d < H-.57$ we get $\log(1/p)<CH-1+\varepsilon $. If $\mu _{i}<p$, the expectation of the Poisson completion time times the indicator of finishing at $i$ would be less than $U p C H=h/W$. Its exact formula gives at least $h a_{i}\ge h/W$. Thus $r_{0}=1/(C G U W)$, rounded down, bounds every $z_{i}$ from below.

For an already established $r\le \min_{i} z_{i}$, the class \texttt{Bounds} uses the shift $2Afh$ derived in Section~\ref{sec:inputs}. It substitutes upper square roots $a,d$ of $r$ and $1.018 A^{2}$ in both coefficients

\begin{center}\setlength{\parskip}{2pt}
\eqline{(a+2d)/(a(a+d)^{2}),\qquad (a^{2}+3ad+d^{2})/(a^{3}(a+d)^{3}).}\par
\end{center}
Both decrease in each argument, as direct differentiation shows. The lower bound on $1/(nh)$ is $s_{-}/G$. The signed error in the bound $K_{ij}\le Q_{ij}+hJ$, where $Q=D^{-1/2}$, simplifies to

\begin{center}\setlength{\parskip}{2pt}
\eqline{\beta  = b r (H_{0}-.018)/s,\qquad J = (b-\beta )/(\sqrt{r}+\sqrt{\beta })-\sqrt{r}.}\par
\end{center}
Here $\beta \le b$, so rounding both square roots down suffices. For a lower bound $V$ on the reduced diagonal $S=K_{ii}+2Afh$ set $p_{j}=(K_{ij}+2Afh)/S$. A baseline $w>(2Af+J)h_{+}/V$ gives $Q_{ij}\ge V(p_{j}-w)_{+}$, where $x_{+}=\max(0,x)$. This works simultaneously for the individual projection and the mean estimate. At a cutoff $\eta >w$ the low set $p_{j}\le \eta $ is nonempty by the separate check $2Afh_{+}/V<\eta $ and the $\mu$-average of the $p_{j}$.

\subsection{Individual projection and the degree at a maximum}
At the reduced shift let $g_{i}$ be the expectation of the completion time multiplied by the indicator that $i$ is last. The Poisson identities hold here because admissibility gives nonpositive off-diagonal entries of $L+\mu \mu ^{\mathsf{T}}/(2Afh)$. Its inverse is $K+2Afh\one\one\trans$. The initial hit laws, hence also the two-order probabilities, are unchanged by this shift, by $B$ \S\,4. In testing $z_{i}<t$ with $h_{+}t<.01$ and $K_{ii}+2Ah\le T$ put $T'=T-2A(1-f)h_{-}$. The routine \texttt{moment} uses

\begin{center}\setlength{\parskip}{2pt}
\eqline{a_{i} \le  g_{i}/h \le  T' t [1+\log(1/(h_{-}t))-\varepsilon (1/(AT'))].}\par
\end{center}
This follows directly from the corrected moment estimate since $x(1+\log(1/x)-\varepsilon )$ is increasing up to $h_{+}t$. The upper bound on the logarithm uses the least passing value found in steps of .0001. The low-diagonal and residual tests are those of Section~\ref{sec:inputs} with this bound on $a_{i}$. In particular if $a^{\ast}$ denotes this upper bound, the squared residual in the $M$ inner product after projection onto $L e_{i}$ is strictly less than $T-2Ah_{-}-(1-h_{+}t)^{2}/a^{\ast}$. The tested interval starts where the low test ends. All later intervals meet at their endpoints. The routine \texttt{mass} works up a fixed list of factors, stopping at the required improvement. Each test uses only the preceding established $r$.

Here is a useful improvement for the maximum test. Let $a=a_{i}$, let $p$ be the jump probability column from $i$, so $p_{i}=0$, and let $\nu =h_{+}b$. Define

\begin{center}\setlength{\parskip}{2pt}
\eqline{c=(1-h_{-}r)^{2},\qquad e=h_{+}[b-r+2r\nu -br(H_{0}-.018)/s].}\par
\end{center}
The projection residual $\xi =e_{i}-\mu -(1-\mu _{i})L e_{i}/a$ is zero at $i$. Off $i$ it equals $(1-\mu _{i})p_{j}-\mu _{j}$. Since $\sum \mu _{j}^{2}\le h(b+r)-nh^{2}br$ by $(b-z_{j})(z_{j}-r)\ge 0$, and $\sum p_{j} \mu _{j}\ge hr$, we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{\Vert \xi \Vert ^{2} \le  c(A/a-1)+e.}\par
\end{center}
Indeed $\Vert p\Vert ^{2}\le A/a-1$ and the bracket defining $e$ is nonnegative, checked before use. If $m$ bounds the norm of $M$ and $K_{ii}+2Ah\ge V_{0}$, then $K_{ii}=(1-\mu _{i})^{2}/a+\xi ^{\mathsf{T}}M\xi $ yields

\begin{center}\setlength{\parskip}{2pt}
\eqline{a \le  c(1+mA)/(V_{0}-2Ah_{+}+m(c-e)).\qquad (3)}\par
\end{center}
The function \texttt{degree\_bound} intersects (3) with $sA$. It needs no quadratic degree equation. The value of $m$ is given by the list variance bound of $B$ \S\,5, whereas the original bound $1/\sqrt{r}$ is used for the row of $Q$.

\clearpage\section{Integration by a supporting line}\label{app:F}
\subsection{Keeping the last exponential waiting time}
Let $X$ be the time to cover a nonempty finite set by finitely many independent types of Poisson draws, each type covering a fixed subset. Suppose the total rate of draws containing each label belongs to $(0,1/v]$, where $v>0$. Put $H_{k}=\sum _{j=1}^{k} 1/j$. For integer $k\ge 1$ let $M_{k}$ be the maximum of $k$ independent exponential variables of mean $v$, and set $u(t)=1-\exp(-t/v)$ for $t\ge 0$. Thus the distribution function of $M_{k}$ is $u^{k}$ and its mean is $v H_{k}$ by integrating its survival function with the substitution $u$.

The variable $X$ is a mixture of the $M_{k}$. Here is a short proof to fix the hypotheses. Order the labels in each draw arbitrarily to define a unique last label. In the density for completion at $t$ with last label $i$ and last type $D$, the first point containing $i$ contributes the rate of $D$ times $\exp(-r_{i} t)$, where $r_{i}$ is the total rate containing $i$. Independently, the types missing $i$ must already have covered every other label except those preceding $i$ in $D$. By induction on the number of labels the latter probability has a power series in $u$ with nonnegative coefficients. For empty requirements use the constant one, and if a required label has rate zero use zero. Changing variable in the density introduces the factor $v(1-u)^{vr_{i}-1}$, again with nonnegative coefficients. Integrating termwise and summing proves the claim, since completion has probability one and there is no atom at zero.

We shall use the last spacing in this representation. A unimodal function here is nondecreasing up to some point and nonincreasing thereafter. Let $T$ be exponential of mean $v$. After sampling $k$ in the mixture, wait until only one of the $k$ independent exponentials has not yet arrived. Call the elapsed time $Y$, with $Y=0$ for $k=1$. By memorylessness the remainder has law $T$ independently of $Y$ and $k$. Thus $X=Y+T$ in law. In particular $E Y\le Z-v$ when $E X\le Z$, writing $E$ for expectation.

For the bounded nonnegative unimodal piecewise linear function $g$ constructed in \S\,2 below put

\begin{center}\setlength{\parskip}{2pt}
\eqline{I(x) = \int _{x}^{\infty } g(t) dt,\quad A(x) = E[g(x+T)],\quad F(x) = E[I(x+T)].}\par
\end{center}
Fix $Z\ge E X$. For any $x>0$ test

\begin{center}\setlength{\parskip}{2pt}
\eqline{I(0) - v A(0) > I(x) + (x-v) A(x).\qquad (1)}\par
\end{center}
If this passes we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{E[I(X)] \ge  I(x) + (x-Z) A(x).\qquad (2)}\par
\end{center}
Indeed integrating the exponential distribution function gives $F(x)=I(x)-v A(x)$, and $F'=-A$ with A continuous. We have $v A'=A-g$. On the nonincreasing side of $g$ one has $A\le g$ by averaging over future values. On its nondecreasing side, once $A(x)\le g(x)$, then $A(t)\le g(t)$ until the mode. Indeed $\exp(-t/v)(A(t)-g(t))$ has nonpositive derivative on each such linear piece and is continuous. Thus A is unimodal.

Test (1) means the average of A on [0,x] exceeds $A(x)$, so A is on its nonincreasing side at $x$. For $t\le x$ the set where $A(t)\ge A(x)$ is a final interval, and for $t\ge x$ one has $A(t)\le A(x)$. It follows that $F(t)+t A(x)$ has its minimum at 0 or $x$. Test (1) selects $x$. Taking expectations at $t=Y$ proves (2). Taking $Z=\zeta H/H_{0}$ as in \S\,4 below, the right side remains affine in the actual harmonic sum $H$. We use this fact in $L$ \S\,2.

\subsection{A piecewise linear minorant}
In the applications $f$ is $t^{p} \exp(-t)$, with $p=0$ or 1, multiplied by a product of positive powers of $1-\exp(-b t)$, $b>0$, or a minimum of such products. The resulting function is $\log$ concave on the positive half-line by differentiating twice and taking the minimum of concave logarithms. Extend to zero by the right limit. Use a uniform grid up to a finite cutoff. The following construction bounds $f$ from below on every cell using only lower bounds at nodes.

Suppose $x,y\ge 0$ bound $f$ from below at consecutive nodes. We can interpolate linearly after reducing both by a common factor. For $x+y>0$ set $c=4xy/(x+y)^{2}$. With relative position $t$ in [0,1],

\begin{center}\setlength{\parskip}{2pt}
\eqline{c [(1-t)x+t y] \le  x^{1-t} y^{t}.}\par
\end{center}
Indeed for $x,y>0$ the product of the arithmetic average and the average reciprocal is

\begin{center}\setlength{\parskip}{2pt}
\eqline{[(1-t)x+t y][(1-t)/x+t/y] = 1+t(1-t)(x-y)^{2}/(xy) \le  1/c.}\par
\end{center}
Take the reciprocal of the second factor and use the weighted arithmetic and geometric mean inequality. If either endpoint is zero take the zero function throughout this cell.

Use the smaller incident value at each node, rounding down. Make the last node zero and extend by zero after it. Choose a largest remaining value. Move outward in both directions taking the running minimum, so no value increases. Linear interpolation now gives a continuous unimodal minorant $g$.

\subsection{Certified integration}
Use the notation of $E$ and $G$. The symbol $v$ in \S\,1 here is a \textbf{time scale}, distinct from the reduced diagonal lower bound in that subsection. If $A$ bounds the degree ratios there and $U'$ bounds the reduced diagonals, take $v=1/(AU')$. Each scaled marginal rate is at most $AU'$, by the one-label formula and the lower bound $1/A$ on a shifted diagonal. Here $A$ denotes the degree-ratio cap, distinct from the function $A(x)$ in \S\,1. The latter diagonal bound follows from $K_{jj}\ge (1-\mu _{j})^{2}/a_{j}$, $\mu _{j}=h z_{j}$, $z_{j}\le .535 a_{j}A$ and the shift at least $2\cdot .536 A h$, using $A\ge 1$. Equivalently, $1/a_{j}\ge 1/A$ and $2\mu _{j}/a_{j}\le 2\cdot .535 Ah$. For the smaller orders in \S\,5 these constants become .550 and .551. The low set is nonempty since the cutoff is above the $\mu$-average of the hitting probabilities, as verified by the strict comparison of $E$ \S\,2. Every low label has positive rate even after excluding draws containing $i$, by the two-label formula with $p_{j}<1$. Use $Z=\zeta H/H_{0}$ from the mean comparison of $G$ \S\,3, with $H_{0}$ the lower bound on the harmonic sum $H$.

Let $\eta $ be the high-label cutoff, $P$ the upper bound on the other hitting probabilities, $w$ the baseline, $\rho $ the bound on the ratio of reduced diagonals and $B$ the budget of high excess. When $\eta <P$, use $\delta =(1-P^{2})/(\rho -P^{2})$. For exponent $p=0$ or 1, the function minorized by the piecewise linear function is

\begin{center}\setlength{\parskip}{2pt}
\eqline{t^{p} \exp(-t) \min_{a \;\text{in}\; \{\eta ,P\}}}\par
\eqline{[1-\exp(-\delta t(1-a)/(1+a))]^{B(1+(1-\delta )P)/((a-w)(1+a))}.}\par
\end{center}
This follows by $D$ \S\,1 applied before rounding. Use the empty product one when $\eta \ge P$. With $m=3$ or 6 the nodes are $j/m$ up to 16. Let $S=2^{93}$. Write $y=1-\exp(-bt)$ for a positive rate $b$ and a grid node $t$. For any $p>0$ put $k=\operatorname{ceil}(p)$ and $\alpha =k-p$ in [0,1). Then

\begin{center}\setlength{\parskip}{2pt}
\eqline{y^{p} \ge  y^{k}/(1-\alpha +\alpha y)}\par
\end{center}
by weighted arithmetic and geometric means. At $y=0$ both sides vanish. The right side increases in $y$, as seen by differentiating and using $k\ge 1$. For node $j$ compute an upper integer bound on $S \exp(-bj/m)$ by successive upper multiplication, starting at $S$ and using $\operatorname{ceil}(S/\exp_{lo}(b/m))$ for the step. Subtract from $S$ and use this lower $y$ in both numerator and denominator. Binary powering rounds each product down. With $\alpha =h/d$, $y$ represented by $x/S$ and $q$ a lower integer bound on $S(x/S)^{k}$, the return is

\begin{center}\setlength{\parskip}{2pt}
\eqline{\operatorname{floor}(q S d/[Sd-h(S-x)]).}\par
\end{center}
For the factor $\exp(-t)$ use successive lower multiplication instead. Use the smaller of the two lower endpoint products at each node and multiply by the lower factor and, for power one, by $t$. These are the initial node bounds for the interpolation in \S\,2. Perform the reductions of \S\,2 on this scale, taking integer floors. The values after all reductions, divided by $S$, are the nodal heights of $g$.

For a positive argument $a\le 45$ the exponential routine brackets $\exp(a)$ using $(1+a/N)^{N}$ and $(1-a/N)^{-N}$ with $N=2^{60}$. It rounds the bases outwards on a grid of step $2^{-136}$ and rounds in the same direction after each of 60 squarings. Explicitly for $C=2^{136}$ and $j=\operatorname{floor}(Ca/N)$, the scaled lower base is $C+j$ and the upper base is $1+\operatorname{floor}(C^{2}/(C-j-1))$. The denominator is positive. The final conversion to units of $2^{-60}$ also rounds outwards. This works at zero as well. Reciprocal bounds reverse directions.

On the grid $j/m$ write $g_{j}=g(j/m)$, $A_{j}=A(j/m)$, $L=mv$, $r=\exp(-1/L)$, $q=L(1-r)$. Then

\begin{center}\setlength{\parskip}{2pt}
\eqline{A_{j} = (1-q)g_{j}+(q-r)g_{j+1}+r A_{j+1}.}\par
\end{center}
This follows by integrating the linear function against the exponential density and using memorylessness at the end of the cell. Here $r<q<1$ by integrating $\exp(-u/L)$ from 0 to 1. Each trapezoid gives the exact integral of $g$ over its cell. At the last node $t=16$ initialize I and A to zero. Write $l,h$ for lower and upper integer bounds on $Sr$, and $a,d$ for lower and upper integer bounds on $Sq$, using $L(S-h)$ and $L(S-l)$. The calculation checks $0<l\le h<a\le d<S$. For the upper recurrence enclose the three coefficients of $A_{j}$ from above by $(S-a)/S$, $(d-l)/S$, $h/S$. For the lower recurrence use $(S-d)/S$, $(a-h)/S$, $l/S$. Use scale $S^{2}$ for A, rounding products outwards. In the program T[j] is the sum of the pairs of integer heights from cell $j$ onwards, so $S T[j]/2$ is exactly $m S^{2} I(j/m)$ since $S$ is even. Test (1) with the upper value at 0 and the larger product with $x-v$ at $x$. For (2) take the smaller product with $x-Z$ at $x$. For the first trial the code takes the nearest integer to $m(\zeta -v)$ with ties to even, increased to at least one, as the node index. It then tries a finite list of offsets. Node selection affects success only. Every returned positive value must pass (1) and the comparison derived from (2). The return rule and power choice are described in \S\,4.

\subsection{How the program uses the integrals}
The following describes the inputs to \texttt{integral} for the probabilistic applications in $G$. The group of orders and the bounds on the shifted diagonal determine the time scale $v$ of \S\,3. Denote the lower bound on the chosen diagonal by $v_{0}$ here to distinguish it from $v$. The routine \texttt{mean} returns the number $\zeta $ for which the low-label completion time in these units has mean at most $\zeta  H/H_{0}$. The minorant for power 0 or 1 depends on the trial order group, diagonal interval, shift, cutoff and bound for the sum over high labels. It does not depend on the particular order in the group.

The program seeks a node $x>0$ and checks (1). When this passes, \texttt{integral} uses (2) to give a lower bound divided by an upper bound on $h=\gamma /d$ at the given order, taking the minimum over the group as in $L$ \S\,2. When testing several indices it uses only a positive certified result or the trivial lower bound zero. Thus rounding a proposal is irrelevant to validity. The outputs mean the following, as proved in $G$ \S\,3.

\begin{center}\begin{tabular}{@{}lcc@{}}\toprule
Test & Power & Lower bound obtained\\
\midrule
Individual mass & 0 & $\mu _{i}/h$\\
Maximum, first comparison & 1 & $g_{i}/h$ after multiplying by $v_{0}$\\
Maximum, row update & 0 & $\mu _{i}/h$\\
\bottomrule\end{tabular}\end{center}
Here $g_{i}$ is the expected completion time times the indicator that the chosen vertex finishes last, in the unscaled Poisson process. The first comparison uses the upper bound in Section~\ref{sec:inputs}. The row update is used only if the power-zero test improves the current lower mass bound. A new trial interval starts with its own inputs.

\subsection{The same test gives the spectral input at 43 through 59}
For each early block in the following table the target is $z_{i}\ge .070$ for every $i$. The column $U$ is an upper bound on $K_{ii}+2Ah$.

\begin{center}\begin{tabular}{@{}lcc@{}}\toprule
orders & A & $U$\\
\midrule
43--46 & 1.230 & 1.850\\
47--50 & 1.230 & 1.800\\
51--52 & 1.230 & 1.800\\
53--56 & 1.220 & 1.750\\
57--59 & 1.220 & 1.750\\
\bottomrule\end{tabular}\end{center}
Here are the changes in the estimates, using the notation of $E$ \S\S\,1--3. For $n$ in a block let $s$ bound $(n-1)/n$ from above, $h_{-}<h<h_{+}$ and $H_{0}\le H\le G$. Each A bounds $1+(n-2)/((n-1)H)$ by the check in 'verify', hence bounds $b_{i}$ by $E$ (1). In 'clock' take $B=1.230$ and substitute .024 for the upper bound on $1/(n-1)$. The initial conditional bound five follows from $K_{ii}\le \gamma \le G$ and $G+2Bh_{+}<5$. Since $2\mu _{i}(1-\mu _{i})\le s h_{+} B^{2}$ and $\mu _{i}\le 1/2$, the checked inequality $s h_{+} B^{2}<2\cdot .090\cdot .910$ gives $\mu _{i}<.090$. Hence $z_{i}\le .550 a_{i} b_{i}$ and $z_{i}\le b_{0} A^{2}$ for $b_{0}=s/(2\cdot .910)$. The checks using $b_{0}$ give

\begin{center}\setlength{\parskip}{2pt}
\eqline{D_{ii} \le  1.032 A^{2},\quad 2h z_{i}^{2} \le  .095 A^{2},\quad K_{ii} \ge  1/A-.150.}\par
\end{center}
In the last inequality use $K_{ii}\ge (1-\mu _{i})^{2}/A$. The fixed-threshold argument of $E$ \S\,1 with .095 in place of .067 and $q_{0}=1/.862$ gives resistance at least $2\ell $, where $\ell =.862/A$. In \texttt{setup} use $W=U-.900 A h_{-}$. Indeed $2-2\cdot .550=.900$, as needed both for the reciprocal degree bound and the test in Section~\ref{sec:inputs}. All trial probabilities in the initial lower bound remain below $1/30$ since $n\ge 43$. For the shift use $1.032A^{2}$ in place of $1.018A^{2}$ and $f\ge .551$. Retain the strict trial test $h_{+}t<.01$. In all lower bounds on $\gamma $ use $H_{0}-.024$. Thus the mean, moment, inverse and residual formulas of $E$ remain applicable with these constants.

At any order in 43--4599 the individual test may use the same partition as the maximum test. On a closed interval $[l,u]$ for the sum of high excesses off $i$, use $u$ in the product and $B'-l$ in the low tail, where $B'$ is the total excess budget as in $G$ \S\,3. Keep $B'$ for the \emph{total} weighted last moment. The individual test uses up to four levels of subdivision in every order range. The cutoff is fixed before subdivision, and the two child intervals meet at their midpoint.

For every block the program first checks the mass implication conditional on the target upper bound. It then rules out a largest shifted diagonal anywhere from the target through five. Every closed subinterval recomputes the necessary mass bounds from its own upper endpoint. In particular there is no use of the target implication inside this exclusion. The trial improvements increase the already proved bound $r$ one at a time. Each step is rechecked with that $r$. For the individual upper degree estimates needed while excluding larger diagonals, apply the norm bound of $B$ \S\,5 with $\nu _{0}=1/2$ and $D_{0}=2(G-1/A+.150)$. This gives $\Vert M\Vert \le 1/\sqrt{[(1+\alpha )r]}$ with $\alpha =\ell /[2(G-1/A+.150)]$ at each conditional lower bound $r$.

At the target we need only the closing edge in $B$ \S\,2. For any contrast $x$, the variance under $\mu $ is

\begin{center}\setlength{\parskip}{2pt}
\eqline{\min_{c} \sum _{i} \mu _{i} (x_{i}-c)^{2} \ge  .070 (\gamma /d) \Vert x\Vert ^{2}.}\par
\end{center}
The closing edge bounds this variance above by $(\gamma /d) x^{\mathsf{T}}L^{2}x$. Thus the least contrast eigenvalue of $L$ is at least $\sqrt{.}070>.264$, which gives I (4). Here $z_{i}=d\mu _{i}/\gamma $ throughout. In Appendix I the normalization $h$ changes to $H/d$ only after this step.

\clearpage\section{Mass, thinning and maximum tests}\label{app:G}
\subsection{Two uses of the integral at a maximizing vertex}
Use the minimum equations of $B$ and the notation of $E$ \S\,1, with constants from $F$ \S\,5 or $L$ \S\,3 when outside 60--148. In particular $L$ is a minimizing Laplacian with trace $d=n-1$, $\gamma $ is its minimizing mean, $\mu $ the invariant starting and last law, $h=\gamma /d$ and $z_{i}=\mu _{i}/h$. Let $H_{j}$ denote the sum of the first $j$ reciprocals and $H=H_{d}$. Write $H_{0},G$ for lower and upper harmonic endpoints on the current block, using $H_{0}$ as a label for the lower bound. Let $M$ be the inverse of $L$ on columns of sum zero, extended by zero on constants. For coordinate columns $e_{i}$, write $K_{ij}=(e_{i}-\mu )^{\mathsf{T}}M(e_{j}-\mu )$. Assume every ratio $(L^{2})_{jj}/L_{jj}$ is at most A. Put $D=L^{2}+\mu \mu ^{\mathsf{T}}/h$ and $Q=D^{-1/2}$. Write $\one$ for the all-ones column. Suppose $r>0$ is a \textbf{proved} lower bound on all $z_{j}$. Fix a maximizer $i$ of $K_{ii}$. Let $V\le K_{ii}+2Ah\le U$. Take $h_{-}<h<h_{+}$. For the shift fraction $f$ in (0,1) of $E$ \S\,2 put $\sigma =2Afh$ and set

\begin{center}\setlength{\parskip}{2pt}
\eqline{R=K+\sigma \one\one\trans,\quad S=R_{ii},\quad p_{j}=R_{ij}/S,\quad v=V-2A(1-f)h_{+}.}\par
\end{center}
Here $v$ is a lower bound on $S$. For a signed bound $K_{ij}\le Q_{ij}+hJ$, use the tested $2Af+J>0$ and $w>(2Af+J)h_{+}/v$. Let $x_{+}$ denote the positive part of $x$ and put $W_{j}=(p_{j}-w)_{+}$. Then $Q_{ij}\ge vW_{j}$, with strict inequality at $i$ since $p_{i}=1>w$. Thus $Q_{ii}>N=v(1-w)>0$.

Suppose $B$ \textbf{strictly} bounds the sum $X=\sum _{j\ne i}W_{j}$ from above. Initially one can use $B=m_{0}/v-1+w$, where $m_{0}\ge 1/\sqrt{r}$, since the row sum of $Q$ is at most $m_{0}$. Fix $\max(w,\sigma /S)<\eta <1$ and a closed interval $[l,u]$ containing the sum of $W_{j}$ over $j\ne i$ with $p_{j}>\eta $. If $B\le l$ the case is impossible. Otherwise use $B$ for the total, $B-l$ for the low tail and $\min(B,u)$ for the high product in \S\S\,2--3 below.

\noindent\textbullet\quad First use the power 1 in $F$ \S\,3. As usual this bounds $g_{i}/S$ from below, with $g_{i}$ the expected shifted Poisson completion time times the indicator of $i$ last. Divide by an upper bound on $h$. Through 148 use $H/d$ and afterwards the two extreme orders in $L$ \S\,2. Multiplication by $v$ gives a lower bound on $g_{i}/h$ for a positive result. Exclude the case if this exceeds the upper bound.

\noindent\textbullet\quad Otherwise use the \textbf{same comparison with power 0}. Its result after the same division, if positive, is a lower bound $t$ on $z_{i}$. If $t>r$ then $H$ (1) yields

\begin{center}\setlength{\parskip}{2pt}
\eqline{X < (m_{0}/v) [1-N^{2}(t-r)/(1+\sqrt{r} N)]-1+w.\qquad (1)}\par
\end{center}
Indeed the bracket bounds the ith row sum of $Q$ divided by $1/\sqrt{r}$ from above. Its nonnegativity follows on any feasible instance. Use the strict comparison at $i$ for the other direction on the row sum. Rounding $\sqrt{r}$ up in the bracket is safe.

Decrease $B$ to the new upper bound when sharper and repeat. Each step uses the previous strict bound. Only $B$ changes, so the quantity in $[l,u]$ remains fixed. Reverting to the original $B$ on subdivision is safe. The procedure stops after finitely many tries, and an inconclusive trial can only lead to a subdivision or failure. Each trial at a maximum uses just the upper degree estimate $E$ (3) and the upper moment estimate of Section~\ref{sec:inputs}. Every new cutoff restarts the full partition.

\subsection{Two distinct uses of the mixture}
$F$ \S\,1 gives a mixture of maxima of independent exponentials for the time to cover any nonempty target by Poisson draws with positive marginal rates. We use its supporting line for the low labels in \S\,3. There is a second use for an individual last label $i$. Let $r_{i}$ be its marginal rate. Use a time scale $v_{0}$ such that every marginal rate is at most $1/v_{0}$, and put $u(t)=1-\exp(-t/v_{0})$. Condition on the type of the first $i$ draw, independently of its time. To finish at $i$, all labels except $i$ and its predecessors in this draw must have appeared earlier, using types missing $i$. By $F$ \S\,1 the chance of this by time $t$ is a mixture of $u(t)^{k}$. The empty requirement gives $k=0$, and a required label with remaining rate zero gives a zero component.

Use this smaller cover \textbf{before} multiplication by the density. Write $\theta =v_{0} r_{i}$. A component $u^{k}$ contributes $a=\prod _{j=1}^{k} j/(j+\theta )$ to the success probability and $a(1+\sum _{j=1}^{k} \theta /(j+\theta ))$ to the time moment times $r_{i}$. Substitution of $\exp(-t/v_{0})$ and differentiation in $\theta $ at fixed $k$ give these formulas. For $k\ge 10$ the latter expression is bounded by $a(1-\log a-\varepsilon )$, with $\varepsilon $ the ten-term lower correction of $E$ \S\,2. For $k<10$, $a\ge 1/10$. At a trial $p\le 1/30$ the tangent to the corrected curve dominates even the uncorrected value there, since

\begin{center}\setlength{\parskip}{2pt}
\eqline{p/a+\log(a/p)-1-\varepsilon  \ge  1/3+\log 3-1-.38 > 0.}\par
\end{center}
The tangent intercept $p$ also covers the zero component. This gives the stated bound by averaging, including when the true mass is below the trial since the tangent has positive slope. In the applications take $v_{0}=1/A$ and $\theta \ge 1/(A T')$ at a reduced diagonal bounded by $T'$. All reduced diagonals exceed $1/A$ because $z_{j}\le .550 A L_{jj}$ and $f\ge .551$ in the early blocks, or .535 and .536 in the remaining finite blocks. For $X$ in the supporting line, instead scale time by $S$ and use only types missing $i$. Its marginal rates are positive by immediate termination at each low label and at most $AS$. The time scale in the code is at most $1/(AU')$ with $U'$ bounding all the reduced diagonals.

\subsection{Thinning and the input to the supporting line}
We give the comparison in detail because the draw which completes the low labels need not be a singleton. Fix a label $i$ as in \S\,1 or an individual trial as in \S\,4. Use the admissible shift $\sigma $, inverse kernel $R$, diagonal $S=R_{ii}$ and hit probabilities $p_{j}=R_{ij}/S$ from \S\,1. Put $F=\{j:p_{j}\le \eta \}$ where $\max(w,\sigma /S)<\eta <1$. The $\mu$-average of $p_{j}$ is $\sigma /S$, so $F$ is nonempty and excludes $i$. Write $Y_{u}$ and $j_{u}$ for completion and last label on $F$ after thinning at parameter $u$ of $B$ \S\,4. We need an upper bound on the mean of $X=Y_{1}/S$. The result at $u=1$ keeps exactly the draws missing $i$.

\textbf{Differentiation.} Restrict the full inverse kernel after thinning to $F$. By $B$ \S\,4 at $0\le u<1$ it has entries

\begin{center}\setlength{\parskip}{2pt}
\eqline{R(u)_{jk} = (R_{jk}-u S p_{j} p_{k})/[(1-u p_{j})(1-u p_{k})].}\par
\end{center}
With $c_{j}=p_{j}/(1-u p_{j})$, its derivative is $\operatorname{diag}(c)R(u)+R(u)\operatorname{diag}(c)-S c c^{\mathsf{T}}$. Drop the last term when paired with the positive semidefinite differential of the completion mean in $B$ \S\,4. The diagonal of the product of the kernel and the differential consists of the last-label moments. It follows that

\begin{center}\setlength{\parskip}{2pt}
\eqline{[(1-uw)^{2} E Y_{u}]' \le  2(1-uw) E[Y_{u} W_{j_{u}}/(1-u p_{j_{u}})],}\par
\end{center}
using $(1-uw)c_{j}-w=(p_{j}-w)/(1-u p_{j})$ and $W_{j}=(p_{j}-w)_{+}$. Using $w=\eta $ instead yields $E Y_{1}\le E Y_{0}/(1-\eta )^{2}$. All singleton draws at $F$ survive, so inclusion-exclusion extends the mean continuously to $u=1$.

\textbf{Retention of the last draw.} For $j$ in $F$ let $r_{u,j}$ denote the marginal rate of $j$ and let $f_{u,j}$ be the density of completion of $F$ with $j$ last. For a finite path prefix $P$ ending at its first $j$ write $\lambda _{u}(P)$ for the intensity of retained draws with this prefix and $C_{u,P}(x)$ for the probability that retained draws missing $j$ by time $x$ cover $F$ outside $P$. The first draw hitting $j$ must occur at completion with such a prefix. Independence of draws hitting and missing $j$ gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{f_{u,j}(x) = \exp(-r_{u,j}x) \sum _{P} \lambda _{u}(P) C_{u,P}(x).}\par
\end{center}
The suffix after first reaching $j$ is unrestricted. In particular a label seen only in the suffix within this draw has to be covered by earlier draws. The sums over prefixes are absolutely convergent since their total intensity is finite. We have $C_{u,P}\le C_{0,P}$ by adding back draws. If $\alpha $ is the survival factor per visit to $i$ and $m_{i}(P)$ is the number of such visits in $P$, then

\begin{center}\setlength{\parskip}{2pt}
\eqline{\lambda _{u}(P)=\lambda _{0}(P) \alpha ^{m_{i}(P)} (1-u p_{j}).}\par
\end{center}
Indeed given the prefix the remaining survival probability from $j$ is the success probability of $B$ \S\,4. Thus for $d_{j}=r_{0,j}-r_{u,j}$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{f_{u,j}(x) \le  (1-u p_{j}) \exp(d_{j} x) f_{0,j}(x).}\par
\end{center}
This cancels the denominator in the derivative even when a specific prefix is required.

\textbf{The two bounds on the measure.} Give an outcome weight $Y_{0} W_{j_{0}}$ at $x=Y_{0}/R_{j_{0}j_{0}}$, and call the resulting measure $\nu _{0}$. Use $Y$ and $J$ for the time and last label for the \emph{whole} target in the original process. Put $g_{j}=E[Y 1\{J=j\}]$. Let $U'$ be the reduced diagonal ceiling. With $B$ and $l$ as in \S\,1 we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{\nu _{0}([0,\infty )) \le  E[Y \min(W_{J},\eta -w)] \le  (\eta -w)g_{i}+\sum _{j\ne i} W_{j} g_{j},}\par
\eqline{\nu _{0}([x,\infty )) \le  U'(B-l)(1+x)\exp(-x)\quad \;\text{for}\; x\ge 0.}\par
\end{center}
If $J\in F$, then $j_{0}=J$ and $Y_{0}=Y$. Otherwise the clipped weight is $\eta -w$, which bounds $W_{j_{0}}$. For the second estimate, on $j_{0}=j$ the time $Y_{0}$ is the first arrival at $j$, so dropping the event $j_{0}=j$ after replacing $Y_{0}$ by that first arrival gives the exponential tail integral. Only the second bound subtracts the guaranteed high part $l$.

Let $\nu $ bound every $\mu _{j}$ and $s$ bound $d/n$. Since $2Af\ge A\ge a_{j}$ the Poisson identity gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{a_{j} \le  g_{j}/h = a_{j}+(2Af-a_{j})\mu _{j}+\sum _{k\ne j} c_{jk} \mu _{k} \le  A(s+2f\nu )=q.}\par
\end{center}
Here $c_{jk}$ denotes the graph conductance. For the upper bound use $\mu _{j}\le \nu $ and bound the conductance sum by $a_{j} \nu $. Since $2Af-a_{j}$ is nonnegative, the two terms together contribute at most $2Af\nu $. Finally $a_{j}\le sA$ follows by summing the squares of the incident conductances and applying Cauchy--Schwarz. Let $g$ be the upper bound for $g_{i}/h$ in Section~\ref{sec:inputs} at a maximum, or use $g=q$ in an individual test. Thus $m=h_{+}[Bq+(\eta -w)\min(q,g)]$ bounds the total measure. Choose $z\ge 0$ with $U'(B-l)(1+z)\exp(-z)\le m$. All upper tails of $\nu _{0}$ are bounded by those of the measure of mass $m$ with density proportional to $x \exp(-x)$ for $x\ge z$, by using the total below $z$ and the tail bound at and above $z$. This bounds integrals of nonnegative increasing functions by integrating their upper level sets.

\textbf{A convex upper bound.} Take $\rho \ge 1$ bounding all $R_{jj}/S$. On $F$ the probabilities $p_{j}$ are at most $t=\min(\eta ,w+B-l)<1$. Thus the one-label formula for the new rate gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{1/(1-R_{jj} d_{j}) = (1-u p_{j}^{2} S/R_{jj})/(1-u p_{j})^{2}}\par
\eqline{\le  a(u) = (1-u t^{2}/\rho )/(1-ut)^{2}.}\par
\end{center}
After substituting $1/\rho $ for $S/R_{jj}$ the derivative with respect to $p_{j}$ is $2u(1-p_{j}/\rho )/(1-u p_{j})^{3}\ge 0$. By the density comparison the derivative of $(1-uw)^{2} E Y_{u}$ is at most $2(1-uw)$ times the integral of $\exp((1-1/a(u))x)$ against $\nu _{0}$. Integrating instead against the dominating tails yields the upper bound $2(1-uw)m \Phi (u)$, where

\begin{center}\setlength{\parskip}{2pt}
\eqline{\Phi (u) = a(u) [z+a(u)] \exp(z-z/a(u))/(1+z).}\par
\end{center}
The function $\Phi $ is convex on [0,1]. Indeed

\begin{center}\setlength{\parskip}{2pt}
\eqline{a(u) = (1-t/\rho )/(1-ut)^{2} + (t/\rho )/(1-ut)}\par
\end{center}
is increasing and convex. On positive $y$ the function $y \exp(-z/y)$ is nonnegative, increasing and convex, with second derivative $z^{2} \exp(-z/y)/y^{3}$. Multiplication by $z+y$ preserves these three properties. Composing with a proves convexity.

For $M=8$ let $u_{j}=j/M$, $B_{j}=\Phi (u_{j})$ and $l_{j}=1-w u_{j}$. Using the chord on each interval and integrating the product of two affine functions gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{(1-w)^{2} E Y_{1} \le  E Y_{0} + m/(3M) \sum _{j=0}^{M-1}}\par
\eqline{[(2l_{j}+l_{j+1}) B_{j} + (l_{j}+2l_{j+1}) B_{j+1}].}\par
\end{center}
The coefficients in the sum are $6l_{j}$ at interior nodes, $3-w/M$ and $3-3w+w/M$ at the ends. All are positive. The program uses upper exponentials and rounds each $B_{j}$ up. For $E Y_{0}$ use $E Y=\gamma +\sigma \le H+2Af h_{+}$. Both this comparison and the simpler one with $w=\eta $ give upper bounds on $E X$ by dividing by $v\le S$. Each bound is affine in $H$ with nonnegative constant term, so evaluating at $H_{0}$ and multiplying by $H/H_{0}$ is safe, also when taking the better of the two bounds.

\textbf{The lower integrals.} Condition on the first $i$ draw at scaled time $y$ and its strict prefix. Require the low set covered by draws avoiding $i$ and the other high labels covered by those draws or the prefix. Conditional on the prefix the required coverage events are positively associated. Indeed their indicators are increasing functions of independent Poisson counts. For this comparison one may group the draws by the sets of labels visited, giving only finitely many counts. For one count, two increasing functions have nonnegative covariance by multiplying their differences at two independent copies and taking expectations. Conditioning on the last count and inducting gives the result for all counts. Iterating with products of indicators gives the joint lower bound. For $p=p_{j}$ the scaled rate and prefix inclusion probability are

\begin{center}\setlength{\parskip}{2pt}
\eqline{(1-p)^{2}/(R_{jj}/S-p^{2}),\quad p(1-p)/(R_{jj}/S-p^{2}),}\par
\end{center}
by inverting the two-label block and continuing at $j$. Thus for $p\le P<1$, with $\delta =(1-P^{2})/(\rho -P^{2})$, the rate is at least $\delta (1-p)/(1+p)$ and the omission probability at most $[1+(1-\delta )P]/(1+p)$. Jensen applied to the exponential of the sum of $\log$ probabilities gives a lower bound on the conditional probability of covering the remaining high labels, averaged over the prefix, namely the product over high $j\ne i$ of

\begin{center}\setlength{\parskip}{2pt}
\eqline{[1-\exp(-\delta  y(1-p_{j})/(1+p_{j}))]^{[1+(1-\delta )P]/(1+p_{j})}.}\par
\end{center}
Indeed each label contributes its $\log$ coverage probability only when omitted from the prefix. The low event has probability $\operatorname{Pr}(X\le y)$ for $X=Y_{1}/S$, independently of the prefix. Multiplication by $\exp(-y)$, or by $y \exp(-y)$, and integration in $y$ therefore bounds $\mu _{i}$ or $g_{i}/S$ from below by the expectation of the corresponding integral starting at $X$. Apply $D$ \S\,1 with $a=b=1$ to the negative logarithm of the product, weighting each term by $p_{j}-w$. This gives the smaller of the two endpoint powers in $F$ \S\,3 as a minorant. No independence of prefix membership is needed. For an empty high set the product is one.

\subsection{Conditional bounds and the logic of the trial tests}
For the individual tests at a vertex $i$, use $V\le K_{ii}+2Ah$ and $K_{jj}+2Ah\le U$ for every $j$. With $R=K+2Afh \one\one\trans$, $S=R_{ii}\ge v$, $U'$ bounding every $R_{jj}$, and resistance at least $2\ell $, we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{R_{jj}/S \le  \rho =1+(U-V)/v,}\par
\eqline{p_{j}=(S+R_{jj}-\operatorname{resistance}(i,j))/(2S) \le  (1+\rho )/2-\ell /U'\quad \;\text{for}\; j\ne i.}\par
\end{center}
At a maximum take $\rho =1$. Intersect the bound on $p_{j}$ with the projection estimate of Section~\ref{sec:inputs} in the individual test.

The following checks apply in the finite blocks, with the constants in $L$ from order 149.

\noindent\textbullet\quad Put $a_{i}=L_{ii}$ and $b_{i}=(L^{2})_{ii}/a_{i}$. Averaging the two orientations of $C$ (2) gives the inequalities in $E$ \S\,1, with error at most $2h\max_{j} z_{j}^{2}/A^{2}$. Here $2\ell $ denotes the resulting lower bound on pair resistance. Under the proposed violation of the resistance lower bound, use \textbf{both} strict comparisons at the fixed reciprocal threshold $q_{0}$ before multiplying. The new .095 and $q_{0}=1/.862$ also work. At $U=5$, the early blocks need only $K_{ii}\le \gamma $ because the hit of $i$ precedes or coincides with completion. All remaining finite blocks use the same thinning proof as \S\,3 with $w=\eta =.17$ in the derivative, discarding all nonpositive terms directly. For $S\ge 5$ the chance of finishing the low labels before the first $i$ draw is at least $\exp(-(\gamma +2Ah)/(S\cdot .83^{2}))$. The unrestricted last law bounds this chance by $2Ah/(.17S)$. The check at five contradicts it.

\noindent\textbullet\quad Let $t_{i}$ be the smallest hitting charge to $i$ from any other vertex and let $s$ bound $d/n$ above. Assume the original diagonals are bounded by $U$. If $z_{i}\ge b$ at a trial, then $s b_{i}^{2}\ge 2z_{i}(1-h z_{i})\ge 2b(1-h_{+}b)$, using $\mu _{i}\le 1/2$ and $a_{i}\le s b_{i}$. This gives the lower square root used in Section~\ref{sec:inputs}. Insert the increasing lower estimate there, using $t_{i}\ge 0$ when that estimate is negative. The reciprocal degree bound used here is $1/a_{i}\le W$ with $W=U-(2-2u)Ah_{-}$ for $u=.550$ or .535 since $K_{ii}\ge (1-\mu _{i})^{2}/a_{i}$ and $z_{i}\le u a_{i} A$. In the lower mass estimate, take $C>1$ from $E$ (2), so $p=h/(C H U W)<1/d<1/30$. The exponential test in \texttt{setup} gives $\log(1/p)<CH-1+\varepsilon $ by $\log d<H-.57$ and $\gamma >H-.024$ or $H-.018$. A mass below $p$ would give $g_{i}<U p C H=h/W$ by \S\,2, impossible since $g_{i}\ge h a_{i}$.

\noindent\textbullet\quad Use the shift and signed-error comparisons of $B$ \S\,5 as evaluated in Section~\ref{sec:inputs} and $E$ \S\,2, with $\kappa $ between $s_{-}/G$ and $s/(H_{0}-\varepsilon )$. In the upper error $J$ substitute $\beta =br(H_{0}-\varepsilon )/s$. Here $\varepsilon =.024$ at orders below 60 and .018 thereafter. This also applies at $\gamma =H$.

\noindent\textbullet\quad In the individual test the shift uses the old $r$. If $z_{i}<t$ and $h_{+}t<.01$, the time moment bound of \S\,2 works directly at the reduced shift and $K_{ii}+2Ah\le T$. Its lower estimate is $g_{i}/h\ge (1-\mu _{i}+rh)a_{i}+2Af\mu _{i}$. For the low branch insert $a_{i}\ge (1-\mu _{i})^{2}/(T-2Ah)$ and group the terms linear in $\mu _{i}$ before taking the positive part in 'easy'. The result holds for \textbf{every} diagonal up to the tested $T$. For a higher box, projecting $e_{i}-\mu $ on $L e_{i}$ in the $M$ inner product leaves a residual with squared norm $K_{ii}-(1-\mu _{i})^{2}/a_{i}$. Its inner product with $e_{j}-\mu $ is $K_{ij}+\mu _{i}(1-\mu _{i})/a_{i}$ for $j\ne i$. The residual test thus bounds the off-i probabilities simultaneously.

\noindent\textbullet\quad At a maximum the Euclidean squared norm of that same residual is at most $c(A/a_{i}-1)+e$ in $E$ (3). Indeed the jump probabilities $p$ from $i$ satisfy $\Vert p\Vert ^{2}\le A/a_{i}-1$, $p^{\mathsf{T}}\mu \ge hr$ and the residual off $i$ equals $(1-\mu _{i})p_{j}-\mu _{j}$. Sum the scalar inequalities $z_{j}^{2}\le (b+r)z_{j}-br$ to bound $\Vert \mu \Vert ^{2}$. Applying the norm bound on $M$ to the residual gives exactly the new upper degree. For the upper moment at this degree the derivative of the upper bound in Section~\ref{sec:inputs} on the affine mass branch is at least $1-2Af h_{+}/(s c_{0} \ell )>0$, where $c_{0}$ bounds $1-A/d$ below. On the constant branch it equals one. This justifies using the upper degree endpoint in the product and total estimates.

\noindent\textbullet\quad The conditional improvements are applied in the correct order. At every $U$ each increase of $r$ uses the preceding established value, up to the required factor. The final target check is an implication independent of the exclusion of larger maxima. Closed boxes for those maxima use their own $U$, and any changed cutoff restarts the full excess partition.

\clearpage\section{A bound on row sums}\label{app:H}
\subsection{Row sums}
Let $D$ be a real symmetric matrix with nonpositive off-diagonal entries and row sums $k_{i}\ge r>0$. Write $\one$ for the all-ones column, $Q=D^{-1/2}$, $m=1/\sqrt{r}$ and $N=Q_{ii}$ at a chosen $i$. Thus $D\ge rI$ in quadratic form since $D-\operatorname{diag}(k)$ is a Laplacian. We have $Q\ge 0$ entrywise and

\begin{center}\setlength{\parskip}{2pt}
\eqline{(Q\one)_{i} \le  m [1-N/(1+\sqrt{r} N) \sum _{j} Q_{ij} (k_{j}-r)]}\par
\eqline{\le  m [1-N^{2}(k_{i}-r)/(1+\sqrt{r} N)].\qquad (1)}\par
\end{center}
Let $C=\sqrt{D}$ and $s=\sqrt{r}$. By the square-root integral in Section~\ref{sec:inputs}, $C$ has nonpositive off-diagonal entries. Thus $Q$ and $(C+sI)^{-1}$ are entrywise nonnegative. Put $k=D\one$ and factor $D-rI$ to get

\begin{center}\setlength{\parskip}{2pt}
\eqline{b=(C+sI)^{-1}(k-r\one)=(C-sI)\one\ge 0,\qquad e=Qb=\one-sQ\one\ge 0.}\par
\end{center}
Then $Q(k-r\one)=b+s e$. Since $e_{i}\ge N b_{i}$, we have $(1+sN)e_{i}\ge N [Q(k-r\one)]_{i}$. This is the first inequality of (1). The second follows by retaining just the diagonal term.

\clearpage
\addtocontents{toc}{\protect\nextcontents{The estimates and their numerical inputs}{For orders up to 59 start with Appendix I. For larger orders start with the expansion in J.3. Appendix N gives the numerical data for both arguments.}}
\section{The discovery-order calculation}\label{app:I}
\subsection{Hypotheses}
Let $n$ be the number of vertices. Write $d=n-1$, $H=\sum _{j=1}^{d} 1/j$, $h=H/d$ and $\rho =d/n$. For a connected symmetric conductance network normalized so its Laplacian $L$ has trace $d$, write $a_{i}=L_{ii}$ for the degrees. The jump chain chooses a neighbor with probability proportional to conductance. It starts at the probability column $\mu $ and costs $\mu _{i}/a_{i}$ at every visit to $i$ strictly before coverage. Suppose some $n$ in [3,59] is the least order with a nonuniform minimizer. Take its Laplacian $L\ne \Pi $ and let $\gamma \le H$ be the minimum mean cost over all networks and probability columns. The letter $h$ here differs from $\gamma /d$ in the spectral estimates. Use a minimizing pair whose starting and final discovery laws are both $\mu $.

The proof uses the order of discoveries to express $\gamma $ as a weighted trace of the inverse Laplacian. This identity gives a lower bound on the least contrast eigenvalue even before imposing further constraints on the discovery order.

A contrast is a column summing to zero. Write $\Pi $ for orthogonal projection onto contrasts and $M$ for the inverse of $L$ on contrasts, zero on constants. Use coordinate columns $e_{i}$ indexed by vertices until we order them in \S\,3. By (III) of the main proof we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{b_{i}=(L^{2})_{ii}/a_{i} \le  A,\qquad A=1+(d-1)/(dH).\qquad (1)}\par
\end{center}
\subsection{A diagonal inequality and the spectral bounds}
Set $J=L^{2}/A-L$. For every vertex $i$, (1) implies

\begin{center}\setlength{\parskip}{2pt}
\eqline{e_{i}^{\mathsf{T}} J e_{i} \le  0.\qquad (2)}\par
\end{center}
This pointwise inequality will be used in \S\,4. Also $a_{i}\le \rho  b_{i}$ by Cauchy--Schwarz on the off-diagonal entries in a row of $L$. By $(IV)$ of the main proof $L^{2}$ is a Laplacian. Its norm is at most twice the largest diagonal entry, by bounding each squared edge difference by twice the sum of squares. Hence every contrast eigenvalue $\lambda $ of $L$ satisfies

\begin{center}\setlength{\parskip}{2pt}
\eqline{\lambda ^{2} \le  2 \max_{i} a_{i} b_{i} \le  2\rho  A^{2} < 4.\qquad (3)}\par
\end{center}
The last comparison is checked by \texttt{constants}. Write $T$ for one minus the least contrast eigenvalue of $L$. The only additional hypothesis needed from $F$ \S\,5 is

\begin{center}\setlength{\parskip}{2pt}
\eqline{T<.736 \;\text{for}\; 43\le n\le 59.\qquad (4)}\par
\end{center}
\subsection{Equations from the discovery order}
List vertices in reverse discovery order so the start is in position $n$ and the last discovery in position 1. From now on $e_{i}$ denotes the coordinate column at position $i$. Write $B_{k}$ for the uniform column on the first $k$ positions, $g_{j}=j(j-1)$, $H_{j}=(j-1)(e_{j}-B_{j-1})$ and $v_{j}=H_{j}/\sqrt{g_{j}}$ for $j=2,\ldots ,n$. These unit Helmert columns form an orthonormal basis of contrasts. Let $P_{k}=\sum _{j=2}^{k} v_{j} v_{j}^{\mathsf{T}}$. This projects onto the contrasts supported on the first $k$ positions.

At the discovery of position $k+1$, the unvisited set of $k$ positions is known. The column of mean costs to hit it has Laplacian $\mu $ outside that set. The same holds for $M(\mu -B_{k})$, so their difference is harmonic outside the set. Stop this bounded harmonic function at the next discovery, almost surely finite by connectivity. The stage cost has conditional mean equal to the conditional expectation of

\begin{center}\setlength{\parskip}{2pt}
\eqline{(e_{k+1}-e_{k})^{\mathsf{T}} M(\mu -B_{k}).}\par
\end{center}
On summing, the linear term in $\mu $ cancels in expectation by the endpoint laws. With $D_{k}=B_{k}-B_{k+1}$, summation by parts using $e_{k+1}=B_{k}-(k+1)D_{k}$ gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{k=1}^{d} (e_{k}-e_{k+1})^{\mathsf{T}} M B_{k}}\par
\eqline{= \sum _{k=1}^{d} [k D_{k}^{\mathsf{T}} M D_{k} + D_{k}^{\mathsf{T}} M B_{k}]}\par
\eqline{= e_{1}^{\mathsf{T}} M e_{1}/2 + \sum _{k=1}^{d} (k+1/2) D_{k}^{\mathsf{T}} M D_{k}.}\par
\end{center}
The second identity follows by telescoping the energies of $B_{k}$, since $M B_{n}=0$. Replace the first position by the start in expectation. As $D_{k}=-v_{k+1}/\sqrt{g_{k+1}}$ and $\Pi  e_{n}=\sqrt{\rho } v_{n}$, this yields

\begin{center}\setlength{\parskip}{2pt}
\eqline{\gamma /h = \E \sum _{j=2}^{n} w_{j} v_{j}^{\mathsf{T}} M v_{j},}\par
\eqline{w_{j}=(1/j+1/(j-1))/(2h) \;\text{for}\; j<n,\qquad w_{n}=n/(2dh).\qquad (5)}\par
\end{center}
The weights sum to $d$. Since $L\ne \Pi $ and $\operatorname{tr} L=d$, we have $T>0$. For $n\le 42$ use $h w_{j}\ge 1/d$ for all $j$ in (5). Since the $v_{j}$ form an orthonormal basis of contrasts, this gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{H \ge  \gamma  \ge  \operatorname{tr} M/d \ge  1/[d(1-T)].}\par
\end{center}
The routine \texttt{constants} checks $.0055\,dH<1$. Hence $T<.9945$.

For symmetric matrices $U,C$ killing constants define

\begin{center}\setlength{\parskip}{2pt}
\eqline{q_{k}(U,C) = (e_{k}-e_{k+1})^{\mathsf{T}} U P_{k} \operatorname{diag}(P_{k} C P_{k})\qquad \;\text{for}\; 3\le k<n,}\par
\eqline{q_{n}(U,C) = -\rho  \sum _{k=2}^{d} (e_{k}-e_{k+1})^{\mathsf{T}} U P_{k} \operatorname{diag}(C)/(k-1).}\par
\end{center}
Here $\operatorname{diag}$ is the column of diagonal entries. For $C$ fixed on named vertices the column after $U$ in each summand is a contrast supported on the unvisited set and known at the preceding discovery. With $U=M$ the same stopping argument gives zero expected form. With $U=\Pi $ the kth form for $k<n$ is the kth entry of $\operatorname{diag}(P_{k} C P_{k})$ minus its prefix mean, hence

\begin{center}\setlength{\parskip}{2pt}
\eqline{[(k-2)v_{k}^{\mathsf{T}} C v_{k} - \sum _{j=2}^{k-1} v_{j}^{\mathsf{T}} C v_{j}]/k.}\par
\end{center}
For $q_{n}$, writing $m_{k}$ for the prefix mean of $\operatorname{diag}(C)$, the kth summand before multiplying by $-\rho $ equals $m_{k}-m_{k-1}$. The result is $(d C_{11}+C_{nn}-\operatorname{tr} C)/n$. The two endpoint expectations agree, giving the same displayed formula at $k=n$ in expectation.

Define $Q$ on lists $t$ indexed from 3 to $n$ by

\begin{center}\setlength{\parskip}{2pt}
\eqline{Q(t)_{j} = (1/h) \sum _{k=3}^{n} t_{k} [1\{j<k\}-(k-2)1\{j=k\}]/k.}\par
\end{center}
Its entries sum to zero. For $r>0$ and $u\ge 0$ set $f=1/r+u$, $U=M/r-f\Pi $. Linearity now gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{E \sum _{k} t_{k} q_{k}(U,C)/h = f E \sum _{j} Q(t)_{j} v_{j}^{\mathsf{T}} C v_{j}.\qquad (6)}\par
\end{center}
\subsection{Quadratic forms and a scalar contradiction}
Use endpoint differences of fixed columns, all with expectation zero. For a column indexed by $j$ write $\Delta $ for its value at position 1 minus that at $n$. The endpoint forms in coefficient order are

\begin{center}\setlength{\parskip}{2pt}
\eqline{(e_{n}-e_{1})^{\mathsf{T}} U \operatorname{diag}(C),\qquad \Delta ((UC)_{jj}),\qquad \Delta (U_{jj} C_{jj}),}\par
\eqline{\Delta (U_{jj}) \operatorname{tr} C/n,\qquad \Delta (C_{jj}) \operatorname{tr} U/n.}\par
\end{center}
Add a linear combination of these to

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{k} t_{k} q_{k}(U,C) + h \sum _{j} b_{j} v_{j}^{\mathsf{T}} U C v_{j}.}\par
\end{center}
The coefficient list $b$ here is unrelated to the degree ratios in (1). Call three such forms $D,K,F$ with list pairs $(t,b)$, $(s,p)$, (0,a). For every template used, \S\,6 verifies positive definiteness on all pairs of symmetric matrices killing constants of

\begin{center}\setlength{\parskip}{2pt}
\eqline{D(U,U)-2K(U,C)+F(C,C).\qquad (7)}\par
\end{center}
One fixed order suffices because every other order permutes the coordinates invertibly.

Fix an orthonormal eigenbasis of $L$ on contrasts before sampling the walk. Write $1+r y_{i}$ for the eigenvalues of $M$ and $\lambda _{i}=1/(1+r y_{i})$ for those of $L$. Take $C$ diagonal in this basis with entries $z_{i}$. Then $U$ has entries $y_{i}-u$. Let $X_{ji}$ be the squared inner product of $v_{j}$ and eigenvector $i$. Every row and column sums to one. Put $q=Q(t)$, $s'=Q(s)$. Given nonnegative $\beta ,\eta $ define

\begin{center}\setlength{\parskip}{2pt}
\eqline{G_{j}(y,z) = y[(f+\eta )w_{j}-f q_{j}-(\beta +f)/(1+r y)]}\par
\eqline{-b_{j}(y-u)^{2} + 2z[f s'_{j}+(y-u)p_{j}] - a_{j} z^{2}.}\par
\end{center}
Add $E \sum _{j,i} X_{ji} G_{j}(y_{i},z_{i})$ to the expectation of (7) divided by $h$. By (6), the only uncanceled terms are the weights $w$ and a trace term, since $\sum  q_{j}=0$. The trace term vanishes by $\sum  y_{i} \lambda _{i}=0$. Using (5), the result is $(f+\eta )(\gamma /h-d)/r\le 0$. Since $U=0$ would make $M$ a scalar multiple of $\Pi $ and hence $L=\Pi $ by trace, (7) is strictly positive for every order. We must therefore have

\begin{center}\setlength{\parskip}{2pt}
\eqline{E \sum _{j,i} X_{ji} G_{j}(y_{i},z_{i}) < 0.\qquad (8)}\par
\end{center}
At $T\le .30$ normalize template 0 so $q=w-1$, as checked by \texttt{near}. Use $r=3/7$, $u=\beta =\eta =0$ and $z=\alpha  r y^{2}$ with $\alpha =57/20$. At $y=0$ the scalar form vanishes. Otherwise writing $x=r y$, the product $(1+x)G_{j}/y^{2}$ equals

\begin{center}\setlength{\parskip}{2pt}
\eqline{1+(1+x)[-b_{j}+2\alpha (s'_{j}+p_{j} x)-\alpha ^{2} a_{j} x^{2}].}\par
\end{center}
Use the interval $[-1/2,R]$ with $R=3/7$. It contains all $x=1/\lambda _{i}-1$ by \S\,2 and the current bound on $T$. The cubic is positive there. For an interval $[l,v]$ the checker tests $P(l)$, $P(l)+(v-l)P'(l)/3$, $P(v)-(v-l)P'(v)/3$ and $P(v)$. These are the four coefficients in the cubic Bernstein basis, nonnegative functions summing to one. The subdivision points are $-1/4$, 0 and $R/2$. This contradicts (8).

For a table interval $[T_{1},T_{2}]$ containing $T$, put $r=T_{2}/(1-T_{2})$. All $y_{i}$ lie in $[-1/(2r),1]$. Before sampling, choose one eigenvector of $M$ for its largest eigenvalue, breaking ties arbitrarily. Its $y_{i}$ lies in $[T_{1}/((1-T_{1})r),1]$. Give it $z_{i}=t_{0}$. For every other column choose $z_{i}$ by linear interpolation at the five nodes

\begin{center}\setlength{\parskip}{2pt}
\eqline{y = -1/(2r), -.18/r, 0, .12/r, 1.}\par
\end{center}
The ordinates are tabulated. All these choices depend on $L$ and the fixed eigenbasis only. In particular $C$ is fixed before sampling.

Let $P\ge 0$ be a further coefficient from the table. Put $p'_{j}=0$ for $j<n$ and $p'_{n}=P$. Since $\Pi  e_{n}=\sqrt{\rho } v_{n}$, (2) gives pointwise

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{j,i} X_{ji} p'_{j} (\lambda _{i}^{2}/A-\lambda _{i}) = P v_{n}^{\mathsf{T}} J v_{n} \le  0.}\par
\end{center}
For each $j$ let $L_{j}$ and $U_{j}$ be lower bounds on $G_{j}$ plus this individual term $p'_{j} (\lambda ^{2}/A-\lambda )$ over all four ordinary intervals together and over the distinguished interval, respectively. The checker verifies

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{j} L_{j} + \min_{j} (U_{j}-L_{j}) > 0.\qquad (9)}\par
\end{center}
The first sum uses the row sums of the squared overlaps $X_{ji}$. The correction is valid because the distinguished column sums to one. Explicitly, in row $j$ the improvement over $L_{j}$ is at least the distinguished weight in that row times $U_{j}-L_{j}$. Thus (9) contradicts (8).

\subsection{The polynomial certificate}
The data in Appendix $N$ (\texttt{small45core.json}) give two templates numbered 0 and 1, the offsets for template 0 indexed by $n-3$, then two tables of six rows each. For template 1 the offset is zero except at $n=5$, where it is 200000 in the same integer units. Use the first table through order 42 and the second at 43--59. Each row gives the right endpoint in units of .0001, the template number, then $u,\beta ,\eta ,t_{0},P$ and the five interpolation ordinates in units of .00001.

The routine \texttt{table} keeps the first two rows and fills each of the remaining four gaps with $c$ rows, including the row at the right end. For successive stored rows $a,b$ of integers these are

\begin{center}\setlength{\parskip}{2pt}
\eqline{a + \operatorname{round}(j(b-a)/c),\qquad j=1,\ldots ,c,}\par
\end{center}
entrywise with ties to even. Both template numbers are 1 in every such gap. The four counts $c$ in order are

\begin{center}\begin{tabular}{@{}lc@{}}\toprule
Orders & Counts\\
\midrule
3--20 & 4, 2, 4, 5\\
21--35 & 5, 3, 7, 8\\
36--40 & 7, 6, 16, 9\\
41 & 8, 8, 27, 9\\
42 & 8, 12, 91, 10\\
43--56 & 3, 6, 3, 1\\
57--59 & 4, 8, 8, 3\\
\bottomrule\end{tabular}\end{center}
The left endpoint starts at .30 and is then the preceding right endpoint. Each resulting interval is checked separately. Filling the gaps only supplies candidates for the checks.

On $[a,b]$ write $Y=a x+b y$ with $x+y=1$ and $x,y\ge 0$. Let $I=x+y$, $V=I+r Y$, $U=Y-uI$ and $Z=z(a)x+z(b)y$ on a single interpolation interval or with $z$ constant on the distinguished interval. The denominator is $I^{2}V^{2}$. The numerator for a row of (9) is the homogeneous quartic

\begin{center}\setlength{\parskip}{2pt}
\eqline{[( (f+\eta )w_{j}-f q_{j} ) Y I - b_{j} U^{2} + 2f s'_{j} Z I}\par
\eqline{+ 2p_{j} Z U - a_{j} Z^{2}] V^{2}}\par
\eqline{-(\beta +f)Y V I^{2} + (p'_{j}/A) I^{4} - p'_{j} I^{3} V.}\par
\end{center}
This follows by setting $I=1$. The routines \texttt{line}, \texttt{mul}, \texttt{quartic} multiply integer coefficient lists and retain a common denominator per product. The routine \texttt{lower} clears the denominators jointly. The coefficients in order multiply $x^{4},x^{3}y,x^{2}y^{2},xy^{3},y^{4}$ with \textbf{no} binomial factors. The denominator coefficients are positive, so the least ratio of corresponding coefficients bounds the quotient below. Subdivision in \texttt{halves} substitutes $(2x+y,y)$ and $(x,x+2y)$. The factors of 16 cancel in each quotient. The choice to stop a subdivision need not be justified by any approximation theorem, since each leaf contributes its own lower bound rounded down to units of $10^{-8}$, even at depth 22. The minimum over all leaves therefore remains a valid lower bound.

\subsection{The matrix certificate}
In a template the three entries for $D,K,F$ each give endpoints, a list of local coefficients and a diagonal list. In $D$ the final endpoint is omitted and in $F$ the first and final endpoints are omitted. All omissions mean zero. The local list of $F$ is empty. Let $N$ equal one plus the length of the diagonal list. Preserve each list's final coefficient and truncate or repeat the penultimate entry as needed before it, to give a diagonal list of length $n-1$ and local lists of length $n-2$. For template 0 the local lists instead contain multipliers of the unique $t^{\ast}$ satisfying $Q(t^{\ast})=w-1$. Triangular substitution from $j=n$ down to 3 constructs $t^{\ast}$, and \texttt{near} checks the result, including $j=2$. Rescale diagonal integers by $h(N)/h(n)$, rounding to nearest with ties to even. For $D$ and $F$ add the offset after rounding. All template integers represent multiples of $10^{-7}$. In the scalar calculation divide the coefficients of template 0 by its positive $D$ multiplier. This rescales (7) without changing definiteness.

Here is the translation to \texttt{sparse.py}. For $U=\sum  X_{ij} H_{i} H_{j}^{\mathsf{T}}$ use symmetric coefficient matrix $X$, now unrelated to the overlaps in \S\,4. Write $Y$ for the analogous matrix of $C$. All indices begin at 2. Use independent coordinates

\begin{center}\setlength{\parskip}{2pt}
\eqline{z_{i}=\sum _{j\le i} g_{j} X_{jj},\qquad S_{ij}=\sum _{l\ge j} X_{il} \;\text{for}\; i<j.}\par
\end{center}
With $z_{1}=0$ and $S_{i,n+1}=0$, we recover $D_{i}=z_{i}-z_{i-1}=g_{i} X_{ii}$ and $X_{ij}=S_{ij}-S_{i,j+1}$ for $i<j$. Introduce row sums $T_{i}=\sum _{j} X_{ij}$ and $B=\sum _{i} T_{i}$ by $n$ linear equations. $Do$ the same for $Y$. The coefficients of the first and last rows of $U$ on the $H_{i}^{\mathsf{T}}$ are $-T_{i}$ and $d X_{\;\text{in}\;}$, respectively, including $d X_{nn}=D_{n}/n$. Thus $U_{11}=B$, $U_{nn}=\rho  D_{n}$ and $\operatorname{tr} U=z_{n}$. Row inner products use factors $g_{i}$. These formulas give all five endpoint forms, using the following expression at $k=n$ for the needed diagonal column,

\begin{center}\setlength{\parskip}{2pt}
\eqline{L_{ik}(Y)=H_{i}^{\mathsf{T}} \operatorname{diag}(P_{k} C P_{k})}\par
\eqline{=(i-2)D_{i}(Y)-z_{i-1}(Y)}\par
\eqline{-2g_{i} [S_{i,i+1}(Y)-S_{i,k+1}(Y)],\quad i\le k.}\par
\end{center}
Indeed the sum of the entrywise product of three Helmert columns vanishes unless the two least indices coincide. It is $-g_{i}$ for repeated least index $i$ and a larger third index, and $(i-2)g_{i}$ for three equal indices. This uses the entries $-1$ before position $i$, $i-1$ at $i$ and zero afterwards. It also gives the row difference at positions $k,k+1$ as a combination with only the $k,k+1$ basis indices active before multiplication by $U$. More precisely put

\begin{center}\setlength{\parskip}{2pt}
\eqline{D_{ik}(X)=g_{i}[(k-1)X_{ik}-(k+1)X_{i,k+1}].}\par
\end{center}
The contributions $q_{k}$ for $k<n$ are $\sum _{i\le k} D_{ik}(X)L_{ik}(Y)/g_{i}$. For $q_{n}$ sum instead with $L_{\;\text{in}\;}(Y)$ and factor $-\rho /(k-1)$ over $2\le k<n$. Finally the weighted diagonal form on $U,C$ is

\begin{center}\setlength{\parskip}{2pt}
\eqline{h \sum _{i} b_{i} D_{i}(X)D_{i}(Y)}\par
\eqline{+ h \sum _{i<j} (b_{i}+b_{j}) g_{i} g_{j} X_{ij} Y_{ij}.}\par
\end{center}
This accounts for both orientations of every off-diagonal entry. The three forms have multipliers $1,-2,1$. In the mixed form $U$ is always on the left, important for the local and first endpoint terms.

Add a multiplier variable times the residual of each of the $2n$ linear equations defining the row sums and totals. Write $m$ for the dimension after augmentation. A nonpositive line in (7) would lift to that line with the constraints imposed and all multiplier variables free. This gives a nonpositive subspace of dimension $2n+1$. It therefore suffices to find a positive definite subspace of dimension $m-2n$ in the augmented form.

The integer array in \texttt{verify} bounds twice the symmetric matrix times $10^{17}$ from below in quadratic form. Each ordered monomial is floored into the upper triangle, with the diagonal doubled afterwards. Each such operation contributes less than two to the absolute row error on each affected row. Subtracting twice the total monomial count on all diagonals suffices by $2|xy|\le x^{2}+y^{2}$. At a nonzero pivot $v$ complete a square. Let $b$ be the number of nonzero entries $x_{j}$ to the right of the pivot. Subtracting $\operatorname{floor}(x_{j} x_{l}/v)$ in the remaining matrix and then $b$ on the $b$ affected diagonals again gives a lower bound on the Schur complement by the same row estimate. This works for either sign of $v$. Each positive pivot contributes one dimension in addition to the positive subspace from the reduced matrix. The checker rejects zero pivots and verifies exactly $2n$ negatives, which proves (7).

\clearpage\section{Loss and its payment}\label{app:J}
\subsection{Conditional result and inputs}
Let $L$ be a connected conductance Laplacian on $n$ vertices. Thus $c_{ij}=-L_{ij}=c_{ji}\ge 0$ for $i\ne j$, $a_{i}=L_{ii}=\sum _{j\ne i}c_{ij}$, and the graph of positive conductances is connected. Let $d=n-1$, $H=\sum _{k=1}^{d} 1/k$. Normalize $\operatorname{tr} L=d$. Use a probability column $\mu $ both to start the jump walk with transitions $c_{ij}/a_{i}$ and to assign charge $\mu _{i}/a_{i}$ to every visit before coverage. Write $\gamma $ for the expected charge, $h=\gamma /d$, $z=\mu /h$, $\kappa =1/(nh)$. A contrast is a column summing to zero. Let $\one$ be the all-ones column, $\Pi =I-\one\one\trans/n$ and $M$ the inverse of $L$ on contrasts, zero on constants. For coordinate columns $e_{i}$ put $K_{i}=(e_{i}-\mu )^{\mathsf{T}}M(e_{i}-\mu )$ and let $R_{ij}=(e_{i}-e_{j})^{\mathsf{T}}M(e_{i}-e_{j})$ be the effective resistance.

\textbf{Claim.} Suppose $60\le n\le 148$, $H-1/d<\gamma \le H$, the minimum equations of $B$ \S\S\,1--2 hold, and we have the following bounds for $A=1.079$, $U=1.460$, $\lambda =1/A$ and $l=.865/A$.

\begin{center}\setlength{\parskip}{2pt}
\eqline{(L^{2})_{ii} \le  A a_{i},\quad K_{i}+2Ah \le  U,\quad K_{i} \ge  \lambda -.11,}\par
\eqline{R_{ij} \ge  2l \;\text{for}\; i\ne j,\quad r \le  z_{i} \le  b.\qquad (1)}\par
\end{center}
Here $r$ and $b$ are the lower and upper bounds of the first row after its final mass improvement in $E$ \S\,1 and $G$ \S\,4. For the larger orders use exactly the same proof with the inputs in $L$ \S\,4. Then $L=\Pi $ and $\gamma =H$. This excludes a nonuniform minimizer at the first such order under the primary threshold. The other threshold needs its own argument. This lemma is conditional on the diagonal and mass results.

\subsection{Passing from the hitting kernel to M}
Let $n_{-}\le n\le n_{+}$ be one order group, $H_{-}\le H\le G$, $h_{-}\le h\le h_{+}$. Set $J=(H_{-}-.018)n_{+}/(n_{+}-1)$ and $\kappa _{0}=(n_{-}-1)/(n_{-}G)$. Thus $J\le 1/\kappa $ and $\kappa _{0}\le \kappa $. Use upper roundings in

\begin{center}\setlength{\parskip}{2pt}
\eqline{m = 1/\sqrt{[r(1+\alpha )]},\quad \alpha  = l/[2(G-\lambda +.11-.43l)],}\par
\eqline{T = (3-rJ)/(2\sqrt{r}),\quad Z = M+(T/n)\one\one\trans.}\par
\end{center}
We prove $\Vert M\Vert \le m$, $Z\ge 0$ entrywise and bounds on differences of entries. Put

\begin{center}\setlength{\parskip}{2pt}
\eqline{a_{0}=b/\sqrt{(rbJ)},\quad c_{0}=(b-\kappa _{0})/\sqrt{b},}\par
\eqline{B_{1}=U+h_{-}(a_{0}+c_{0}-2A),\quad B_{2}=U/2+h_{-}(a_{0}-A)-1/(2n_{+}),\quad S=B_{1}+T/n_{-}.\qquad (2)}\par
\end{center}
Round $a_{0},c_{0}$ upwards by rounding the square roots down. The program checks $a_{0}<A$ and $a_{0}+c_{0}<2A$ and uses the resulting rational bounds $B_{1},B_{2},S$ directly.

The norm bound uses $B$ \S\,5 with the lower bound $\lambda -.11$ on $K_{i}$ and .07 bounding $\mu _{i}$. Indeed this is the list estimate in $B$ \S\,5 with $D_{0}=2(G-\lambda +.11)$ and $1-2\nu _{0}=.86$. The resulting $\alpha $ bounds the extra contribution of the open path relative to the closing edge in the variance estimate there.

We need only the elementary centering estimates given below. For $t>0$ put $B=L^{2}+\mu \mu ^{\mathsf{T}}/h$, $P=(B+tI)^{-1}$, $v=Pz$ and $q=\mu ^{\mathsf{T}}v$. The minimum equations give $B\one=z$ and nonpositive off-diagonals. The minimum principle yields $P\ge 0$ entrywise and $r/(t+r)\le v_{i}\le b/(t+b)$, by comparison to constant columns. Testing the inverse against $\one$ gives $\one\trans P\one\ge n/(t+\kappa )$. Since $v=\one-tP\one$, $1-q=ht(n-t\one\trans P\one)\le t/(t+\kappa )$. In the rank-one identity

\begin{center}\setlength{\parskip}{2pt}
\eqline{(L^{2}+tI)^{-1}=P+hvv^{\mathsf{T}}/(1-q),}\par
\end{center}
subtract $\one\one\trans/(nt)$ and integrate against $dt/(\pi \sqrt{t})$ over $t>0$ to get $M$ by diagonalization. Each integrand entry is at least $h(r^{2}-2r\kappa -\kappa t)/(t+r)^{2}$. Its integral is $-h(3\kappa -r)/(2\sqrt{r})\ge -T/n$, proving the sign. Put $y=M\mu $ and $u=\mu ^{\mathsf{T}}M\mu $. The corresponding integrand of $(y_{i}-u)/h$ is $(v_{i}-q)/(1-q)\le (b-\kappa )/(t+b)$, so $y_{i}-u\le h(b-\kappa )/\sqrt{b}$. For $x\ne i$ the integrand of $(y_{i}-M_{xi})/h$ is at most $v_{i}(1-v_{x})/(1-q)$, after dropping $-P_{xi}/h$. By $B$ \S\,5 we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{1-q \ge  t(t+rbJ)/[(t+r)(t+b)],}\par
\end{center}
since $J\le 1/\kappa $. Thus the last upper integrand is at most $b/(t+rbJ)$ and $y_{i}-M_{xi}\le h a_{0}$. The preceding estimate gives $y_{i}-u\le h c_{0}$. Use $M_{ii}=K_{i}+2y_{i}-u$ and $u\ge 0$ to conclude

\begin{center}\setlength{\parskip}{2pt}
\eqline{M_{ii}-M_{xi} \le  B_{1},\qquad M_{ii}/2-M_{xi}-1/(2n) \le  B_{2}.}\par
\end{center}
Here both coefficients of $h$ in the upper bounds before rounding are negative. The first inequality averaged over $x$, including $x=i$ where it is trivial, implies $M_{ii}\le B_{1}$ by the zero column sum. In particular $Z_{ii}\le S$ as required.

\subsection{What to pay for each discovery}
Write $E=M-\Pi $ and $t=\operatorname{tr} M-d$. Then $t\ge 0$ with equality only at $L=\Pi $, and $\operatorname{tr} E^{2}\le mt$ by the eigenvalue identities $\sum (\sigma -1)^{2}/\sigma =t$ and $0<\sigma \le m$, summing over the eigenvalues of $M$ on contrasts. Also $\Vert y\Vert ^{2}\le m u$.

For a forbidden set $F$ of size $s=1$ or 2 start at each $i$ in $F$ with weight $a_{i}$. Stop at first positive return to $F$ or exhaustion of its exterior. At each new exterior vertex, with $k$ unseen exterior vertices just before discovery, pay reward $r_{k}$. Let $Q(F)$ be the sum of expected rewards under these starting weights. Use $\varepsilon =.258$ throughout. Define

\begin{center}\setlength{\parskip}{2pt}
\eqline{P_{1}=(1+\varepsilon )/5,\quad Y_{1}=(1+1/\varepsilon )/5,}\par
\eqline{P_{j}=2(H_{j+1}-3/2)/[(j-1)j(j+1)],}\par
\eqline{Y_{j}=1/[(j+1)(j+2)(H_{j+2}-1)-1/(j P_{j})]\qquad (j\ge 2),}\par
\end{center}
where $H_{i}$ is the harmonic sum through $i$. For $s=2$ take $r_{k}=P_{k}$. For $s=1$ take $r_{1}=0$ and $r_{k}=Y_{k-1}$ at $k\ge 2$.

We derive the loss expansion to fix the counting. For a nonempty set $F$ let $v_{F}$ be the expected cost to hit $F$ from each vertex and $p_{F}$ uniform on $F$. The difference $M(\mu -p_{F})-v_{F}$ is harmonic outside $F$ and hence orthogonal to $v_{F}$ for the $L$ quadratic form. Thus $\mu ^{\mathsf{T}}v_{F}$ is the energy of $M(\mu -p_{F})$ minus that of its harmonic extension from its values on $F$. Sum with signs $(-1)^{|F|+1}$. The left side gives $\gamma $ by inclusion-exclusion. The first energy sums to $u+(H/d)\operatorname{tr} M$, since the signed sum of $p_{F}$ is uniform and the signed sum of $p_{F} p_{F}^{\mathsf{T}}$ is permutation invariant, with eigenvalue $1/n$ on constants and trace $H+1/n$ by integrating $[1-(1-x)^{n}]/x$ from 0 to 1.

The boundary energy of the extension is a sum of squares of boundary differences over $i<j$ in $F$. The coefficient is $a_{i}$ times the probability from $i$ of hitting $F$ next at $j$, by the first-step equations. Thus we can sum over paths from $i$ to $j$ with no endpoint internal, with weight $a_{i}$ times the path probability. Let $D$ be the missed vertices, $k=|D|$, $X_{l}=E_{il}-E_{jl}$ on $D$, $Y=y_{i}-y_{j}$ and $Z_{0}=M_{ii}-M_{jj}$. The contribution per unit weight to $\gamma -u-(H/d)\operatorname{tr} M$ is

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{J\subseteq D} (-1)^{|J|} [(Z_{0}+\sum _{l\in J} X_{l})/(2+|J|)-Y]^{2}.\qquad (3)}\par
\end{center}
It is nonnegative for $k=0$. For $k\ge 1$ write $X$ for the mean of the $X_{l}$, $a=1/((k+1)(k+2))$ and $b'=a(H_{k+2}-1)$. Then (3) is

\begin{center}\setlength{\parskip}{2pt}
\eqline{b'(Z_{0}-2X)^{2}+2a(Z_{0}-2X)(X-Y)-P_{k} \sum _{l\in D}(X_{l}-X)^{2}.}\par
\end{center}
Indeed the signed sums of 1, $1/(2+|J|)$ and its square are 0,a,b' by integrating $x(1-x)^{k}$ with weights 1 and $-\log x$. The centered linear terms vanish by symmetry. For $k\ge 2$ the centered squares give coefficient $-\int _{0}^{1}(-\log x)x^{2}(1-x)^{k-2} dx=-P_{k}$, by separating equal and distinct indices in the sum. Both $\log$ integrals follow by differentiating the beta integral with integer second parameter, evaluated by repeated integration by parts. For $k=1$ the centered square vanishes. Completing the square leaves a loss $(a^{2}/b')(X-Y)^{2}$. Weighted Cauchy--Schwarz bounds this by $kP_{k} X^{2}+Y_{k} Y^{2}$, since $1/(kP_{k})+1/Y_{k}=b'/a^{2}$. Positivity for all needed $k$ is verified by the reward calculation. Thus the loss is at most $P_{k} \sum  X_{l}^{2}+Y_{k} Y^{2}$.

Take symmetric nonnegative charges $B_{il}$ with $(E_{il}-E_{jl})^{2}\le B_{il}+B_{jl}$ for distinct $i,j,l$. For each fixed $i,l$ a path charged at $i$ discovers its endpoint before returning to $i$ or hitting $l$. When $k$ are missed, exactly $k$ exterior vertices are unseen just before the discovery with $F=\{i,l\}$. Reversal preserves path weight, so both starts contribute to $Q(\{i,l\})$. The singleton count with $F=\{i\}$ is $k+1$ and we use $Y^{2}\le 2(y_{i}^{2}+y_{j}^{2})$. Consequently

\begin{center}\setlength{\parskip}{2pt}
\eqline{\gamma -H \ge  (H/d)t+u - 2\sum _{i} y_{i}^{2} Q(\{i\}) - \sum _{i<l} B_{il} Q(\{i,l\}).\qquad (4)}\par
\end{center}
\subsection{Controlling the off-diagonal average}
Write $\rho =(T-\lambda )/n$. For a coordinate $x$ set $P=M-\lambda \Pi $, $X=P_{xx}$, $f=P e_{x}$ and $B=L+\lambda L^{2}$. By expansion,

\begin{center}\setlength{\parskip}{2pt}
\eqline{f^{\mathsf{T}}Bf=X-\lambda ^{2}a_{x}+\lambda ^{3}(L^{2})_{xx}\le X,\quad \Vert f\Vert ^{2}\le m_{1} X,\quad m_{1}=m/(1+\lambda /m).}\par
\end{center}
Thus $X\ge 0$, $Z_{xx}=\lambda +\rho +X$. Write $B^+$ for the inverse of $B$ on contrasts extended by zero on constants. For any probability column $p$ off $x$, Cauchy--Schwarz gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{(Zp)_{x}-\rho =f^{\mathsf{T}}p\le \sqrt{(X p^{\mathsf{T}}B^{+}p)},\quad p^{\mathsf{T}}B^{+}p \le  p^{\mathsf{T}}Zp-\rho -\lambda \Vert p\Vert ^{2}/2.\qquad (5)}\par
\end{center}
Indeed $B^{+}=M-(L+AI)^{-1}+\lambda \one\one\trans/n$, and testing the subtracted inverse at $\lambda p/2$ gives at least $\lambda \Vert p\Vert ^{2}/2$ since $p^{\mathsf{T}}Lp\le A\Vert p\Vert ^{2}$.

Let $p$ be uniform on $k-1$ vertices other than $x$, $k\ge 2$. Write $S$ for a bound on $Z_{jj}$, $2l$ for a lower bound on resistances and $\rho _{-}$ for a lower bound on $\rho $. Choose $0\le \theta \le 1/(n-1)$ and set

\begin{center}\setlength{\parskip}{2pt}
\eqline{c=1/(k-1)-\theta ,}\par
\eqline{C=\min\{m_{1} c/[2(1+\theta +\sqrt{((1+\theta )^{2}+c)})], [S-l+(l-\lambda /2)/(k-1)-\rho _{-}]/4\}.}\par
\end{center}
In the finite calculation use $\theta =1/(n_{+}-1)$. In $M$ use $\theta =0$. For all $a\ge 1$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{X-a f^{\mathsf{T}}p \ge  -a^{2} C.\qquad (6)}\par
\end{center}
The second choice of $C$ follows from (5) by completing a square in $\sqrt{X}$, using $p^{\mathsf{T}}Zp\le S-l+l/(k-1)$ by averaging resistances. For the first choice, keep the diagonal in the squared norm. Subtract $\theta $ from every coordinate of $p$ except $x$. The squared norm off $x$ becomes $1/(k-1)-2\theta +d\theta ^{2}\le c$. The row sum of $f$ is zero and $f_{x}=X$. Hence

\begin{center}\setlength{\parskip}{2pt}
\eqline{f^{\mathsf{T}}p \le  -\theta X + \sqrt{[c(m_{1}X-X^{2})]}.}\par
\end{center}
Minimizing $(1+a\theta )X-a\sqrt{[c(m_{1}X-X^{2})]}$ on $[0,m_{1}]$ gives $-m_{1}a^{2}c/[2(1+a\theta +\sqrt{((1+a\theta )^{2}+a^{2}c)})]$ by Cauchy--Schwarz on the circle with center $m_{1}/2$ and radius $m_{1}/2$. Replacing a by one in the denominator proves the improved first bound on $C$.

Equation (6) will control the drop in the potential used to pay for discoveries in $K$ \S\,2. Both the finite and infinite proofs use this estimate.

\subsection{Paying the positive and negative entries separately}
Write $\delta =(T-1)/n_{-}$. The sign of $Z$ gives $E_{il}\ge -\delta $ for $i\ne l$. Take $p$ bounding $2m Q(\{i\})$. For pairs let $V>0$ and let $a,c>0$ be such that for $x=E_{il}$ and $u=\min(V,\max(0,x)/2)$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{(d/H)m Q(\{i,l\}) \le  a+c u.}\par
\end{center}
The following tests suffice. Use $0<a<1$ and $v=\delta (2-a)/a$ in (0,V). Require

\begin{center}\setlength{\parskip}{2pt}
\eqline{p<1,\qquad 2a+c v<2,\qquad (a+cV)(1+\delta /V)<2.\qquad (7)}\par
\end{center}
%
% From quantitative.tex
\paragraph{An explicit margin.}
For clarity, keep the same $a,c,V,v,\delta$ as in (7) and define
\[
 q=\max\left\{p,\ a+cv/2,\ (a+cV)(1+\delta/V)/2\right\}<1 .
\]
For an off-diagonal entry $x=E_{il}$ write $u_x=\min\{V,\max(0,x)/2\}$
and assign it the charge
\[
 B_{il}=\frac{2q x^2}{a+c u_x}.
\]
This is at least $x^2$ since $a+cV\le 2q$. For two entries of the same sign the two charges therefore bound their squared difference.

Consider opposite signs $x>0$ and $-w<0$. Put $u=u_x$, so $0<w\le\delta$ and $x\ge 2u$. If $u\le v$, weighted Cauchy--Schwarz gives
\[
 (x+w)^2\le (2a+cu)\left(\frac{x^2}{a+cu}+\frac{w^2}{a}\right)
 \le 2q\left(\frac{x^2}{a+cu}+\frac{w^2}{a}\right).
\]
For $v\le u\le V$, consider the convex function $F(u)=(a+cu)(1+\delta/u)/2$. The definition of $q$ gives $F(V)\le q$, and
\[
 F(v)=\frac{a+cv}{2-a}\le a+cv/2\le q .
\]
Indeed, the difference between the middle expression and the fraction is $a(1-a-cv/2)/(2-a)\ge0$. Convexity now gives $F(u)\le q$. Since $2w/x\le\delta/u$, the positive charge covers $x^2+2xw$. The other charge covers $w^2$. This proves the entrywise estimate required in J.3.

Return to $t=\tr M-d$ and $y=M\mu$. The last sum in J~(4) is at most
$q(H/d)t$, by summing $2q(H/d)x^2/m$ over unordered pairs and using $\tr E^2\le mt$.
The singleton sum is at most $q\mu\trans M\mu$, since $\|y\|_2^2\le m\mu\trans M\mu$.
We obtain
\[
 \gamma-H\ \ge\ (1-q)\big[(H/d)t+\mu\trans M\mu\big].
\]
In particular $\gamma\le H$ forces $t=0$ and $L=\Pi$. For the finite groups where this comparison applies, Appendix~N.3 gives $1-q\ge0.000995352$. This margin is conditional on the estimates in J.1--J.4 and the price comparison of Appendices K and L.

\clearpage\section{Excursion prices and the deletion test}\label{app:K}
\subsection{Inputs}
Let $L$ be the conductance Laplacian of a connected network on $n$ vertices of trace $d=n-1$. Write $a_{i}=L_{ii}$ for the degrees, $c_{ij}=-L_{ij}$ for the off-diagonal weights and $b_{i}=(L^{2})_{ii}/a_{i}$. Write $H$ for the sum of the first $d$ reciprocal integers. The jump chain moves from $i$ to $j$ with probability $c_{ij}/a_{i}$. Use a probability column $\mu $ both to start the chain and to charge $\mu _{i}/a_{i}$ per departure from $i$ before coverage. At a minimum let $\gamma $ be the expected charge and take $\mu $ invariant under the transition to the last discovered vertex. Put $h=\gamma /d$, $z=\mu /h$, and assume $H-1/d<\gamma \le H$ and the deletion bound (1) in $E$. Write $\one$ for the all-ones column, $\Pi $ for the orthogonal projection off constants, $M$ for the inverse of $L$ on this subspace extended by zero on constants, and $e_{i}$ for coordinate columns. The hitting kernel has entries $K_{ij}=(e_{i}-\mu )^{\mathsf{T}}M(e_{j}-\mu )$. Write $R_{ij}=K_{ii}+K_{jj}-2K_{ij}$ for resistance.

In \S\S\,2--3 use the bounds of Appendix $J$ with the inputs of $L$ \S\,4 for the finite orders 60 through 4599. The same shifted inverse $Z$ is used for every forbidden set. The drop estimate in \S\,2 also applies to the separate inputs of $M$ \S\,3. Sections 4--5 instead assume the second row of $E$ \S\,1 and treat the higher degree ratios.

\subsection{A potential for each forbidden set}
Let $F$ be a forbidden singleton or pair, $s=|F|$, and $w$ the probability column supported on $F$ minimizing $w^{\mathsf{T}}Zw$. Write $b_{\star}=w^{\mathsf{T}}Zw$. Each column of $Z$ attains its unique maximum on the diagonal, by $LZ=\Pi $. Thus the pair optimum is interior and $Zw=b_{\star}$ on $F$. Also $Zw\le b_{\star}$ on the exterior by the maximum principle. Let $B$ be a constant such that

\begin{center}\setlength{\parskip}{2pt}
\eqline{b_{\star}-(Zw)_{x} \le  B\quad \;\text{for}\; \;\text{every}\; \;\text{exterior}\; x.}\par
\end{center}
Set $B'=\max(B,b_{\star})$ and $\Delta =B'-b_{\star}$. Since $Zw\ge 0$ we have $B'-(Zw)_{x}\le B$ on the exterior. For a nonempty set $D$ of $k$ unseen exterior vertices put $p_{D}$ uniform there and use

\begin{center}\setlength{\parskip}{2pt}
\eqline{V_{D} = B'1+Zp_{D}-Zw.}\par
\end{center}
This potential is nonnegative, harmonic outside $F$ and $D$, and equals $\Delta 1+Zp_{D}$ on $F$. Take it to be zero at exhaustion. For a newly found $x\in D$ and $k\ge 2$ write $z'=(Zp_{D \setminus x})_{x}$ and $q=(Zw)_{x}$. If the current price is $g$ and the next price $f$, the drop $g V_{D}(x)-f V_{D \setminus x}(x)$ times $k/g$ is the affine function

\begin{center}\setlength{\parskip}{2pt}
\eqline{D(t) = Z_{xx}-z'+t(B'-q+z'),\qquad t=k(1-f/g).\qquad (1)}\par
\end{center}
Write $\rho =(T-\lambda )/n$, $\rho _{-}=(T-\lambda )/n_{+}$, $\rho _{+}=(T-\lambda )/n_{-}$ and let $C$ be the loss bound in $J$ \S\,4. With $X=(M-\lambda \Pi )_{xx}$ we have $Z_{xx}=\lambda +\rho +X$ and, by $J$ (5),

\begin{center}\setlength{\parskip}{2pt}
\eqline{q\le \rho +\sqrt{(X(b_{\star}-\rho -\lambda /(2s)))}.}\par
\end{center}
Use $C$ from $J$ \S\,4 with these bounds on $\rho $. In the infinite calculation one may take $\rho _{-}=0$ and any upper bound $\rho _{+}$, with $B=b_{\star}$.

Define

\begin{center}\setlength{\parskip}{2pt}
\eqline{d_{0} = \lambda -C,}\par
\eqline{d_{1} = \lambda +B-(B-\rho _{-}-\lambda /(2s))/4,}\par
\eqline{d_{2} = \lambda +B+\lambda /(2s).}\par
\end{center}
The following are sufficient lower bounds for (1).

\begin{center}\setlength{\parskip}{2pt}
\eqline{t\le 0\qquad \lambda +t(B+\rho _{+})-(1-t)^{2}C,}\par
\eqline{t=1\qquad d_{1}+\Delta /4,}\par
\eqline{t=2\qquad d_{2}+\Delta .}\par
\end{center}
For $t\le 0$ use $B'-q\le B$ and $J$ (6) with $a=1-t$, since $z'=\rho +[(M-\lambda \Pi )p_{D \setminus x}]_{x}$. For all $t\ge 0$ the bound at zero also applies since the slope in (1) is nonnegative. At $t=1$ complete the square in $\sqrt{X}$. This also applies to the unscaled drop at $k=1$. At $t=2$ discard $z'\ge 0$ and minimize

\begin{center}\setlength{\parskip}{2pt}
\eqline{\lambda -\rho +2B'+X-2\sqrt{(X(b_{\star}-\rho -\lambda /(2s)))}.}\par
\end{center}
The two occurrences of $\rho $ cancel. Both positive endpoint tests first yield the displayed bounds with $B'$ in place of $B$ in $d_{1},d_{2}$. These are increasing in $B'$, so $B'\ge B$ gives the stated estimates. Interpolate the displayed lower bounds linearly on [0,1] and [1,2], valid by affinity of (1). In particular, compared to the same interpolation with $\Delta $ set to zero, throughout [0,2] there is an extra gain at least $t\Delta /4$.

Let $j=n-s$. As in $J$ \S\,3, an excursion starts at each $i$ in $F$ with weight $a_{i}$, paying rewards on exterior discoveries up to first positive return to $F$ or exhaustion. Let $f_{k}$ be prices that cover the rewards at each $k$ using only the preceding bounds with $\Delta $ set to zero. Precisely, for $k\ge 2$ the lower bound on $D(t)$, multiplied by $g=f_{k}$, must be at least $k r_{k}$ for $f=f_{k-1}$, where $r_{k}$ is the reward at $k$. At $k=1$ require $f_{1}d_{1}\ge r_{1}$. Suppose

\begin{center}\setlength{\parskip}{2pt}
\eqline{f_{1}\ge f_{j}/j,\qquad f_{k}\ge f_{j} \;\text{for}\; 2\le k\le j,\qquad f_{2}\ge \max(f_{1},4f_{j}).\qquad (2)}\par
\end{center}
These imply $f_{k}/k\ge f_{j}/j$ for $1\le k\le j$. The infinite calculation uses $B=b_{\star}$ and drops all terminal credit. It needs no conditions (2). For the finite calculation we retain two parts of the terminal value.

Telescope the expected drops of $f_{k} V_{D}$ from the first step through return or exhaustion, with zero potential at exhaustion. Between discoveries the expected change is zero by harmonicity, since the process stops on reaching $F$ or a new vertex. There are finitely many stages and the potentials are bounded. Irreducibility suffices for each stopping time to be finite almost surely. The initial weights are $a_{i}$ for $i\in F$. The weighted expected value after the first step, using $L V_{D}=p_{D}-w$ with $D$ all exterior vertices, equals

\begin{center}\setlength{\parskip}{2pt}
\eqline{f_{j} [1+\Delta  \sum _{i\in F} a_{i} + (1/j)\sum _{i\in F,y\notin F} a_{i} Z_{iy}].}\par
\end{center}
\textbf{The constant term.} On each path retain both the terminal value and the excess of each discovery drop over its required reward. At return with $k\ge 2$ still unseen, the constant part $f_{k}\Delta $ of the terminal value pays $f_{j}\Delta $ by (2). Every other path made the discovery at $k=2$, with $t=2(1-f_{1}/f_{2})\in [0,2]$. Its excess was at least $(f_{2}-f_{1})\Delta /4$ in unscaled units. Next either the return with one unseen pays $f_{1}\Delta $, or the final discovery has excess at least $f_{1}\Delta /4$. The total is at least $f_{2}\Delta /4\ge f_{j}\Delta $. This accounts for the entire term involving $\Delta $ in the weighted expectation.

\textbf{The missed vertices.} At return to $i$ with $k\ge 1$ remaining, the terminal value still has $f_{k}(Zp_{D})_{i}$. Because $f_{k}/k\ge f_{j}/j$, retain at least $(f_{j}/j)Z_{iy}$ for each $y\in D$. For any fixed $y$ outside $F$ put $A_{0}=F\cup \{y\}$. For $v,i$ in $A_{0}$ let $C_{vi}$ be $a_{v}$ times the probability from $v$ that the first positive hit of $A_{0}$ is at $i$. Its row sums are $a_{v}$. This matrix is symmetric, since a finite path weighted by its starting degree has weight given by its conductance product divided by the product of its internal degrees. The weighted mass of terminal returns to $i$ with $y$ unseen equals

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{v\in F} C_{vi} = a_{i}-C_{iy}.}\par
\end{center}
This event is exactly first positive hit of $A_{0}$ at $i$. Exhaustion is impossible on the event, and immediate returns are included. The residual coefficient of $Z_{iy}$ inside the sum is therefore $C_{iy}$. Dropping the other forbidden targets bounds this by $1/R_{iy}$ for effective resistance $R_{iy}$ by the two-point harmonic equation. Finally $\sum _{i\in F,y\notin F} Z_{iy}\le s(T-\lambda )$ since $Z$ is nonnegative with row sums $T$ and $Z_{ii}\ge \lambda $. Using $R_{iy}\ge 2l$ gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{Q(F) \le  f_{j} [1+s(T-\lambda )/(2lj)].\qquad (3)}\par
\end{center}
\subsection{Applying the price comparison}
Use $B_{1},B_{2},S$ of $J$ (2). For singletons take $B=B_{1}$. For a pair $\{i,j\}$, multiply $Zw$ by the uniform row on the pair. The values on both vertices equal $b_{\star}$. Keeping $w$ on the right, we obtain, for $x$ outside the pair,

\begin{center}\setlength{\parskip}{2pt}
\eqline{b_{\star}-(Zw)_{x} = M_{ij}/2 + w_{i}(M_{ii}/2-M_{xi}) + w_{j}(M_{jj}/2-M_{xj}).}\par
\end{center}
Writing $E=M-\Pi $ gives $b_{\star}-(Zw)_{x}\le B_{2}+E_{ij}/2$ by the estimate after $J$ (2). Also $b_{\star}\le S-l/2$ by testing the uniform probability in the minimization, using resistance at least $2l$. Thus take

\begin{center}\setlength{\parskip}{2pt}
\eqline{V=S-l/2-B_{2},\quad u=\min(V,\max(0,E_{ij})/2),\quad B=B_{2}+u.}\par
\end{center}
The offset is fixed along the entire excursion. A single affine price function at each stage works simultaneously for every $u$ in [0,V]. After multiplying (3) by $2m$ for singletons and $(d/H)m$ for pairs, the resulting bounds have exactly the form of $J$ \S\,5. Appendix $L$ \S\,4 explains the finite rational checks. Together they prove $L=\Pi $ for $\gamma \le H$ in the small degree-ratio case of 60--148 and throughout 149--4599. What remains at 60--148 is to exclude the larger degree ratios.

\subsection{A rational slope for deletion}
Suppose now that $60\le n\le 148$ and $A<\max b_{i}\le B$ with $A=1.079$ and $B=1.214$. Choose $i$ attaining that maximum. Take $U=1.600$ and $r,b$ at the second row in $E$ \S\,1 after the final mass test. Use $h_{0}\le h\le h_{1}$ and $H_{0}\le H\le G$ from the current block $n_{-}$ through $n_{+}$. Use the reduced admissible shift $\sigma =2Bfh$ from $E$ \S\,2 throughout. Write $R=K+\sigma \one\one\trans$, $Z_{j}=R_{jj}$, $V=U-2B(1-f)h_{0}$ and $L_{0}=1/B$. Then $L_{0}\le 1/a_{j}\le Z_{j}\le V$ by the diagonal estimate of $F$ \S\,3. Use $D=L^{2}+\mu \mu ^{\mathsf{T}}/h$, with $p_{j}=-D_{ij}\ge 0$ for $j\ne i$. The numbers $hp_{j}$ are the adjacency probabilities of $C$. They do not depend on the shift. Write $g_{i}$ for the time moment of $B$ \S\,4 at this shift, so $g_{i}/h=a_{i}-(L\mu )_{i}+2Bf\mu _{i}\ge a_{i}$.

For $j\ne i$ put

\begin{center}\setlength{\parskip}{2pt}
\eqline{q=1-R_{ij}/Z_{i},\qquad \lambda =q^{2}Z_{i}/[Z_{j}-(1-q)^{2}Z_{i}].}\par
\end{center}
The probability of missing $i$ after reaching $j$ on a draw is $q$, and the rate of draws containing $j$ but missing $i$ is $\lambda /Z_{i}$. Let $\alpha $ and $\beta $ be the rates of draws seeing $i$ and $j$ first in the pair, respectively. Then $\beta q=\lambda /Z_{i}$ and $\alpha +\beta =(1+\lambda )/Z_{i}$.

Use $C$ \S\,2. Let $F(t)$ denote the chance of covering the exterior with pair-avoiding draws through time $t$ together with independent strict prefixes of the two orientations. Conditional on a first hit at $j$, the prefix preceding $j$ has the same law given the subsequent miss of $i$, by the Markov property. In units of $Z_{i}$ let $A_{i}(y)\exp(-y)$ be the density of finishing at $i$. By $C$ (4),

\begin{center}\setlength{\parskip}{2pt}
\eqline{P(y)=\alpha Z_{i}(1-\exp(-\lambda y)) F(Z_{i} y) \le  A_{i}(y) \le  1,}\par
\eqline{h p_{j}=\alpha \beta \int _{0}^{\infty } t \exp(-(\alpha +\beta )t) F(t) dt.}\par
\end{center}
For $\varphi (x)=1-x/(\exp(x)-1)$, $\varphi (0)=0$, substitution gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{q h p_{j} = \int _{0}^{\infty } [1-\varphi (\lambda y)]P(y)\exp(-y) dy}\par
\eqline{\le  \mu _{i}-\int _{0}^{\infty } \varphi (\lambda y) A_{i}(y) \exp(-y) dy.}\par
\end{center}
This uses $1-\varphi \ge 0$. The function $\varphi $ is increasing on $[0,\infty )$ since $(\exp(x)-1)/x$ has nonnegative Taylor coefficients. For $x\ge 0$ we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{\varphi (x) \ge  x/(2+x/3+x^{2}/15).}\par
\end{center}
For $x>0$ clear denominators. In the desired nonnegative expression

\begin{center}\setlength{\parskip}{2pt}
\eqline{(2-2x/3+x^{2}/15)(\exp(x)-1)-x(2+x/3+x^{2}/15)}\par
\end{center}
all coefficients through degree three vanish. In degree $j\ge 4$ the coefficient multiplied by j! is $(j-5)(j-6)/15$, nonnegative at every such integer. At zero use continuity.

Suppose $\lambda \ge \theta \Lambda $ with $0<\theta \le 1$ and $\Lambda >0$. Put

\begin{center}\setlength{\parskip}{2pt}
\eqline{s(\Lambda )=3\Lambda /[6+5\Lambda (1+\Lambda )],\qquad e=1/(148h_{0}).}\par
\end{center}
First use monotonicity at $t=\theta \Lambda  \min(y,5)\le \lambda y$, then the rational bound at $t$. Since $t\le 5\Lambda $, replacing $t$ by $5\Lambda $ just in its denominator gives $\varphi (\lambda y)\ge \varphi (t)\ge \theta  s(\Lambda )$ $\min(y,5)$. In the last integral the cost of replacing $\min(y,5)$ by $y$ is bounded using $A_{i}\le 1$ and $\int _{5}^{\infty } (y-5)\exp(-y)dy=\exp(-5)<1/148$. The last comparison follows by the degree-12 Taylor sum. Dividing by $h$ gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{z_{i} \ge  q p_{j} + \theta  s(\Lambda ) [a_{i}/Z_{i}-e].\qquad (4)}\par
\end{center}
Here the moment term uses $g_{i}/h\ge a_{i}$. The same result applies with $i$ and $j$ reversed, leaving $p_{j}$ unchanged.

\subsection{A direct upper bound on the largest adjacency}
Write $k=\min_{j\ne i}(1-R_{ij}/Z_{i})$, so $kZ_{i}=t_{i}$, the least cost to hit $i$ from elsewhere. Put $F=.996$, $g=1.0001-H_{0}(A-1)(n_{+}-1)/(n_{+}-2)$. We will rule out

\begin{center}\setlength{\parskip}{2pt}
\eqline{F H z_{i} k Z_{i} < g.\qquad (5)}\par
\end{center}
This suffices since $(d-b_{i})/(d-1)\ge F$. Indeed multiplying $E$ (1) after subtracting one by $H d/(d-1)$ would then give

\begin{center}\setlength{\parskip}{2pt}
\eqline{1 \ge  H d(b_{i}-1)/(d-1)+H(d-b_{i}) z_{i} kZ_{i}/(d-1) \ge  1.0001.}\par
\end{center}
Above 1.214 the first term alone suffices by the check in 'finish'.

Let $d_{0}=1.73/B$ be the resistance bound and set

\begin{center}\setlength{\parskip}{2pt}
\eqline{p(u)=\min_{a=L_{0},V} [1+(d_{0}-u)/a]/2.}\par
\end{center}
The resistance $Z_{i}+Z_{j}-2R_{ij}$ is at least $d_{0}$. Thus $k\ge p(V)>0$, using monotonicity in the reciprocal of $Z_{i}$. The reverse probability $1-R_{ij}/Z_{j}$ is at least $p(X)$ when $Z_{i}\le X$. We subdivide the closed rectangle $L_{0}\le Z_{i}\le V$, $p(V)\le k\le 1$. Both children of each split are retained. A rectangle is discarded only by one of the comparisons below. Subdivision depth is checked before each split.

In a rectangle $x\le Z_{i}\le X$ and $y\le k\le Y$ use $v=xy$, $m=g/(F H_{0} v)$, $\nu =bh_{1}$. Suppose (5) holds. Then $z_{i}<m$ and $\mu _{i}$ is below the trial mass $m_{\star}=gh/(F H k Z_{i})\le h_{1}m\le 1/3$. The last bound is checked on the initial rectangle. We first need two bounds $a_{-}\le a_{i}\le a_{+}$. For the lower one use

\begin{center}\setlength{\parskip}{2pt}
\eqline{D_{0}=X-2Bfh_{0}-\max(0,x(1-Y)-2Bfh_{1})^{2}/(V-2Bfh_{0}),}\par
\eqline{a_{-}=(1-h_{1}m)^{2}/D_{0}.}\par
\end{center}
Indeed, at an index $j$ attaining $k$, $K_{ij}\ge x(1-Y)-2Bfh_{1}$. As in $G$ \S\,4 the projection residual has squared norm $K_{ii}-(1-\mu _{i})^{2}/a_{i}$ and inner product $K_{ij}+\mu _{i}(1-\mu _{i})/a_{i}$ with $e_{j}-\mu $ in the $M$ inner product. Cauchy--Schwarz gives $D_{0}\ge (1-\mu _{i})^{2}/a_{i}>0$. For the other direction use

\begin{center}\setlength{\parskip}{2pt}
\eqline{\delta =F Y X/[g(1-.018/H_{0})]-.57,}\par
\eqline{a_{+}=\min(B(n_{+}-1)/n_{+}, g[1+\max(0,\delta )/H_{0}]/(F y)).}\par
\end{center}
The first term follows by Cauchy--Schwarz on the incident edges. For the second, $B$ \S\,4 gives $h a_{i}\le g_{i}\le Z_{i} m_{\star}(1-\log m_{\star})$, since $t(1-\log t)$ increases up to one. Use $\log d<H-.57$, $\gamma >H-.018$ and $\log u\le u-1$ on $u=F k Z_{i} H/(g \gamma )$ to get $1-\log m_{\star}\le H+\delta $.

Let $P=\max_{j\ne i}p_{j}$. For a largest edge $c$ incident to $i$, the common-neighbor sum with its other endpoint $j$ is at most $c(a_{j}-c)$. Thus $P+\nu m\ge -(L^{2})_{ij}\ge c(a_{i}+c)$. Since $a_{i}+c\ge b_{i}>A$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{P \ge  \max(0,A(A-a_{+})-\nu m).}\par
\end{center}
In (4) take $j$ attaining $P$, $\theta =1$ and

\begin{center}\setlength{\parskip}{2pt}
\eqline{\Lambda =y^{2}x/V,\quad \ell =s(\Lambda ),\quad G_{0}=g/(F H_{0} y)-\ell (a_{-}-eX).}\par
\end{center}
Indeed $\lambda \ge \Lambda $ by dropping the subtraction in its denominator. Multiply (4) by $kZ_{i}$, use (5), $q\ge k$ and the checked $a_{-}>eX$. Then

\begin{center}\setlength{\parskip}{2pt}
\eqline{P < M_{0}=G_{0}/v.\qquad (6)}\par
\end{center}
If this contradicts the preceding lower bound we are done.

To handle the other rectangles use (4) in reverse for every $j\ne i$. With $p=p(X)$, drop the subtraction in the rate denominator. This gives a reverse rate at least $p^{2}Z_{j}/X$, so we may use $\theta =Z_{j}/V$ and $\Lambda =p^{2}V/X$. Then $\theta (a_{j}/Z_{j}-e)\ge 1/V^{2}-e>0$ by $1/a_{j}\le Z_{j}$ and the arithmetic check. Consequently

\begin{center}\setlength{\parskip}{2pt}
\eqline{z_{j} \ge  (p_{j}/M_{0}) z,\qquad z=\max(r,p M_{0}+s(p^{2}V/X)(1/V^{2}-e)).\qquad (7)}\par
\end{center}
This uses $p_{j}<M_{0}$ and the nonnegative intercept.

For $t>0$ the matrix $N=(D+tI)^{-1}$ is entrywise nonnegative, with positive diagonal. Keep the contribution at $i$ in its column sum, and put $a=Aa_{-}+M_{0} r/z$. By (7), the row sums of $D+tI$ and the ith row equation for column $j\ne i$ give

\begin{center}\setlength{\parskip}{2pt}
\eqline{1 = \sum _{l} (t+z_{l})N_{lj}}\par
\eqline{> (t+r)N_{ij} + [(t+z)/M_{0}] \sum _{l\ne i}p_{l} N_{lj}}\par
\eqline{\ge  [(t+z)(t+a)/M_{0}] N_{ij}.}\par
\end{center}
Indeed $D_{ii}\ge Aa_{-}$ and $(t+r)\ge (r/z)(t+z)$ since $z\ge r$. Strictness uses $t>0$, $N_{jj}>0$ and $p_{j}<M_{0}$. Integrating as in $B$ \S\,5,

\begin{center}\setlength{\parskip}{2pt}
\eqline{(D^{-1/2})_{ij} < M_{0}/[\sqrt{(az)}(\sqrt{a}+\sqrt{z})].}\par
\end{center}
At $j$ attaining $k$, the left side is at least $w=x(1-Y)-h_{1}(2Bf+J)$, where $J$ is the upper error coefficient of $E$ \S\,2 and $2Bf+J>0$. For $w>0$ put $E_{0}=M_{0}^{2}/(w^{2}az)-a-z$. If $E_{0}\le 0$ or $E_{0}^{2}\le 4az$ the bounds contradict each other. These are the last tests in 'deletion'. All computations use rational numbers after the directed bounds of $E$. This completes the exclusion of (5).

\clearpage\section{Connecting the finite calculations}\label{app:L}
\subsection{Conditional result}
Let $L$ be a connected conductance Laplacian on $n\ge 149$ vertices, with degrees $a_{i}$ and trace $d=n-1$. Assume it minimizes the common-column cost, with starting and last-discovery distribution $\mu $, as in $B$ \S\S\,1--3. The charge at vertex $i$ before coverage is $\mu _{i}/a_{i}$. Write $\gamma $ for the expected cost, $H=\sum _{j=1}^{d} 1/j$, $h=\gamma /d$, $z=\mu /h$, $b_{i}=(L^{2})_{ii}/a_{i}$ and $M$ for the inverse of $L$ off constants, extended by zero on constants. Use coordinate columns $e_{i}$ and put $K_{ij}=(e_{i}-\mu )^{\mathsf{T}}M(e_{j}-\mu )$. Assume $H-1/d<\gamma \le H$ and

\begin{center}\setlength{\parskip}{2pt}
\eqline{b_{i}+(1-b_{i}/d) z_{i} t_{i} \le  1+(d-1)/(dH),\quad t_{i}=\min_{j\ne i}(K_{ii}-K_{ij}).\qquad (1)}\par
\end{center}
These hypotheses hold at the graph selected in main \S\,2. If $149\le n\le 4599$ we shall prove that $L$ is the orthogonal projection off constants, so $\gamma =H$. This excludes a nonuniform minimum on this interval.

\subsection{Harmonic bounds and the supporting line}
The eight blocks are consecutive, beginning at 149 and ending respectively at 166, 200, 270, 440, 700, 1400, 4000 and 4599.

Use $n_{-}\le n\le n_{+}$ for the block. The function \texttt{harmonic(n)} brackets $H$ by summing $\operatorname{floor}(2^{50}/j)$ through $n-1$, adding $n$ in the upper numerator and dividing by $2^{50}$. Use $H_{0},G$ from the lower and upper ends at $n_{-},n_{+}$ respectively. The checks at 149 and 200 imply $H-.58<\log n<H-.57$ for every $n\ge 149$. Indeed $H-\log n$ increases, and $H+1/n-\log n$ decreases. Between 149 and 200 use the first sequence at 200 for its upper bound. These facts follow by comparison with the integral of the decreasing reciprocal. For $n_{-}\le n\le n_{+}$, let $H^+(j)$ denote the computed upper bracket on $H_{j-1}$. The program uses a lower rounding of $(H_{0}-.018)/(n_{+}-1)$ for $h_{-}$ and a strict upper rounding of $H^{+}(n_{-})/(n_{-}-1)$ for $h_{+}$. By $h=\gamma /d$ and the decreasing harmonic averages we have $h_{-}<h<h_{+}$. We also have $1/d<.018$.

Fix all inputs of $F$ (1)--(2) for the current trial, including the minorant $g$, node $x$, exponential scale $v$ and the coefficient $\zeta /H_{0}$ in the mean bound for $X$ from $F$ \S\,4. Formula $F$ (2) gives the affine lower bound on the expected upper integral of $g$ at $X$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{B(H)=I(x)+(x-\zeta H/H_{0}) A(x).\qquad (2)}\par
\end{center}
To show that this divided by $h$ is at least $c>0$, it suffices to show $B(H_{d})\ge c H_{d}/d$ at both $d=n_{-}-1$ and $d=n_{+}-1$. Indeed as a function of $H_{d}$ the values $H_{d}/d$ lie on a decreasing convex polygonal line. The slope to the next point is $1/(d+1)-H_{d}/d$. The increase in the following slope is

\begin{center}\setlength{\parskip}{2pt}
\eqline{[H_{d}/d-1/(d+1)-1/(d+2)]/(d+1)>0}\par
\end{center}
by $H_{d}/d\ge 2/(d+1)$, the arithmetic and harmonic mean inequality. So the difference from the affine bound is controlled by its endpoint comparisons, and $h\le H_{d}/d$. In each comparison the program rounds $H_{d}$ up on both sides, since $A(x)\ge 0$. It uses the smaller of the two certified ratios. $F$ \S\,3 rounds $A(x)$ in the appropriate direction for each sign, even if the two signs differ. Through 148 it suffices to check each actual order using $H/d$ directly.

This single rule covers both powers of the integral in $G$ \S\,1, including every update of the row sum. The cutoff and the interval for the high-label sum are held fixed in each such update. In particular no extrapolation of an individual last-label probability from one order to another is needed.

\subsection{Common diagonal target and the final prices}
At 149--4599 use one value A per block, rounding $1+1/H_{0}$ up to thousandths, which bounds all $b_{i}$ by the predecessor comparison. The routine clock verifies the same estimates as in $E$ \S\,2, with $B=1.214$, upper cutoff five and level .17 even on the last blocks. For the target bound on $K_{ii}+2Ah$ take $U=1.310$ through 166 and $U=1.290$ for the remaining seven groups. Use the tests of $G$ \S\,1 with the upper bound in Section~\ref{sec:inputs}. In the first three groups, at every conditional upper endpoint at most 1.400, improve the lower mass $r$ from $E$ \S\,2 by the factor 1.10 using the individual test of $G$ \S\,4. In the remaining cases keep the original $r$. Each conditional test is made at its own upper endpoint and repeated at the final target, independently of the exclusion of larger maxima. All these estimates precede the price tests.

\subsection{A single price calculation at every finite order from 60}
At 60--148 use $E$ \S\,1 with $A=1.079$, $U=1.460$ and the factor 1.32 on the initial lower mass. At 149--4599 take $A_{0},U_{0}$ from \S\,3 and the bounds $r\le z_{i}\le b$ there, including the factor 1.10 when $n\le 270$. Apply (1) a second time. Since $K_{ii}+2A_{0}h\ge 1/a_{i}\ge 1/A_{0}$ and all resistances are at least $1.73/A_{0}$ by $E$ \S\,1, we have

\begin{center}\setlength{\parskip}{2pt}
\eqline{2t_{i} \ge  1/A_{0}+1.73/A_{0}-U_{0} > 0.}\par
\end{center}
Thus for these larger orders use

\begin{center}\setlength{\parskip}{2pt}
\eqline{A=1+1/H_{0}-(1-A_{0}/(n_{-}-1)) r (2.73/A_{0}-U_{0})/2,}\par
\eqline{U=U_{0}-2h_{-}(A_{0}-A).}\par
\end{center}
Indeed $b_{i}\le A$ by (1). The program checks $1<A<A_{0}$, so $K_{ii}+2Ah\le U$. Repeat $E$ \S\,1 with this A, checking $2h_{+}b^{2}\le .067A^{2}$. Also $K_{ii}\ge (1-\mu _{i})^{2}/a_{i}\ge (1-2h_{+}b)/A\ge 1/A-.11$.

In both ranges the inputs to $J$ \S\,2 are therefore

\begin{center}\setlength{\parskip}{2pt}
\eqline{R_{ij} \ge  2l,\quad K_{ii} \ge  1/A-.11,\quad K_{ii}+2Ah \le  U,}\par
\eqline{r \le  z_{i} \le  b,\quad \mu _{i} \le  .07,\quad l=.865/A.}\par
\end{center}
Here $R_{ij}$ is the resistance. We use $H_{0}-.018$ in the lower bound on nh. The program checks the signs in $J$ (2) before substituting $h_{-}$. All estimates up to here are independent of the excursion prices.

\textbf{Finite prices.} Take a forbidden set of size $s=1$ or 2. Write $B$ for the base cap $B_{1}$ or $B_{2}$ of $J$ (2) and $V=0$ for singletons or $V=S-l/2-B_{2}$ for pairs. Apply $K$ \S\,2 at cap $B+u$ for $0\le u\le V$. Compute prices through $K=\min(100,n_{-}-s)$ in \texttt{prices} in unified45. Use exact rational arithmetic with harmonic sums through $K+1$. Use the grid of multiples of $2^{-50}$ for upper bounds on $m,T$ of $J$ \S\,2 and on the loss $C$ of $J$ \S\,4, rounding roots down in denominators. The function \texttt{upper} gives an upper square root by adding one grid unit to a lower square root.

For $k=1,2$ take prices independent of $u$. With $\lambda =1/A$ and $d_{0},d_{1},d_{2}$ from $K$ \S\,2 at the base cap and $k=2$, choose $f_{1}=.005$ for singletons and $\operatorname{round} P_{1}/d_{1}$ up for pairs. This pays the reward at one. For $g=f_{2}$ put $X=2(g-f_{1})$ and check

\begin{center}\setlength{\parskip}{2pt}
\eqline{0\le X\le g,\quad (g-X)d_{0}+X d_{1} \ge  2P_{2}\qquad \;\text{for}\; \;\text{pairs}\;,}\par
\eqline{g\le X\le 2g,\,(2g-X)d_{1}+(X-g)d_{2} \ge  2Y_{1}\qquad \;\text{for}\; \;\text{singletons}\;.}\par
\end{center}
The positive endpoint drops increase with the cap, so the checks hold for every $u$. The extra credit from $\Delta $ in $K$ \S\,2 is retained.

For $k=3,\ldots ,K$ write $f+u F$ for the preceding price and $g+u D$ for the current price, using nonnegative slopes and slope zero for a singleton. Let $C$ be the upper loss at $k$. Define

\begin{center}\setlength{\parskip}{2pt}
\eqline{t=k(1-f/g),\qquad w=B+\rho _{+}+(2-t)C,\qquad \rho _{+}=(T-\lambda )/n_{-}.}\par
\end{center}
The checker requires $0<g<f$, $Df\ge gF$ and $g+VD\le f+VF$. It tests the following inequalities with $r_{k}$ the reward of $J$ \S\,3,

\begin{center}\setlength{\parskip}{2pt}
\eqline{(\lambda -C)g+k(g-f)w \ge  k r_{k},}\par
\eqline{(\lambda -C)D+k(D-F)(w+u) \ge  k(f-g)\qquad \;\text{at}\; u=0,V \;\text{for}\; \;\text{pairs}\;.\qquad (3)}\par
\end{center}
Indeed the actual change parameter $\tau =k[1-(f+u F)/(g+u D)]$ lies between $t$ and zero. By $K$ \S\,2 the scaled drop is at least

\begin{center}\setlength{\parskip}{2pt}
\eqline{\lambda -C+\tau [B+\rho _{+}+u+(2-\tau )C] \ge  \lambda -C+\tau (w+u).}\par
\end{center}
Multiply by $g+u D$. The constant term is the first left side of (3). The rest is $u$ times the difference of the two sides in the second line, which is nonnegative by affinity. This proves payment on the whole interval. To find $g$ the program solves the first equality as a quadratic in $f/g-1$ and rounds the proposed price up. It rounds $D$ up from the largest lower bound in (3) and $gF/f$. Only the tests on the chosen prices matter.

\textbf{Harmonic continuation.} Write $f_{i}$ for the actual price at the chosen offset. For a singleton keep $f_{k}=f_{K}$ for $k\ge K$. For pairs set

\begin{center}\setlength{\parskip}{2pt}
\eqline{c=(K+1) f_{K}/H_{K+1},\qquad f_{k}=c H_{k+1}/(k+1)\qquad \;\text{for}\; k\ge K,}\par
\end{center}
where $H_{i}$ is the harmonic sum through $i$. These prices decrease weakly for $k\ge 2$ by the tests above and the formula. The checker requires $f_{K}\le \min(Kf_{1},f_{2}/4)$ at $u=V$, which suffices throughout by the nonnegative slope. Thus $K$ (2) holds at every $j=n-s\ge K$. For $K<k\le j$ the singleton has change parameter zero. For pairs, including $k=K+1$, the ratio identity gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{k(f_{k-1}/f_{k}-1)=1-1/H_{k+1} \le  1-1/G,}\par
\end{center}
where $G$ bounds $H=H_{n-1}$ above. The exact loss in $J$ \S\,4 decreases with $k$. Indeed $l>\lambda /2$ in the resistance branch. The other branch rationalizes to a positive constant times $\sqrt{[(1+\theta )^{2}+1/(k-1)-\theta ]}-(1+\theta )$. Take $C_{K}$ the last upper loss computed. Use $v=0$ for singletons or $1-1/G$ for pairs. A lower bound on the scaled drop for every $k>K$ through $j$ is

\begin{center}\setlength{\parskip}{2pt}
\eqline{D_{\star}=\lambda -v(B+u+\rho _{+})-(1+v)^{2} C_{K}.}\par
\end{center}
Check at $u=0,V$ that

\begin{center}\setlength{\parskip}{2pt}
\eqline{K f_{K} D_{\star} > 2\qquad \;\text{for}\; a \;\text{singleton}\;,}\par
\eqline{K c D_{\star} > 2-3/G\qquad \;\text{for}\; a \;\text{pair}\;.}\par
\end{center}
The left side for pairs is concave in $u$ by the nonnegative price slope. This proves payment since $kY_{k-1}<2/(k+1)$ for $k\ge 3$ by $M$ \S\,4, and $kP_{k}/f_{k}=(2-3/H_{k+1})/[c(k-1)]$. At $j=n-2$ the initial price for a pair satisfies $(n-1)f_{j}/H=c$ exactly. Hence $K$ (3) supplies the bounds of $J$ \S\,5 by taking

\begin{center}\setlength{\parskip}{2pt}
\eqline{m [1+s(T-\lambda )/(2l(n_{-}-s))] \cdot  (2f_{K} \;\text{for}\; a \;\text{singleton}\; \;\text{or}\; c \;\text{for}\; a \;\text{pair}\;).}\par
\end{center}
The first bound is constant and the second affine in $u$. The program checks (7) of $J$ \S\,5, concluding the argument for the finite prices. No strict deficit is used in this calculation.

\clearpage\section{The infinite continuation}\label{app:M}
\subsection{Hypotheses and coarse cap}
Suppose a connected conductance network of order $n$ minimizes the common-column charge and has cost $\gamma $ with $H-1/d<\gamma \le H$, where $d=n-1$ and $H$ is the sum of the first $d$ reciprocal integers. Its Laplacian $L$ has trace $d$, degrees $a_{i}$ and ratios $b_{i}=(L^{2})_{ii}/a_{i}$. Assume the predecessor bound $E$ (1). Write $\mu $ for the minimizing column invariant for taking the last discovery, $h=\gamma /d$, $z=\mu /h$ and $M$ for the inverse of $L$ on contrasts (columns summing to zero), extended by zero on constants. We prove that \textbf{$H\ge 9$ forces $L=\Pi $}, where $\Pi $ is the orthogonal projection onto contrasts.

Since $H\ge 9$ we have $n\ge 149$ by $H\le 1+\log d$. By $L$ \S\,2,

\begin{center}\setlength{\parskip}{2pt}
\eqline{n>\exp(H-.58)>4500,\quad n<\exp(H-.57),\quad h<h_{+}(H)=H/(\exp(H-.58)-1).}\par
\end{center}
The logarithmic derivative of $h_{+}$ is below $-8/9$. Set $A=10/9$. We have $b_{i}\le 1+1/H\le A$, $z_{i}\le .53 a_{i} b_{i}<.66$ and resistances at least $2\cdot .865/A>2l$ with $l=.775$. Indeed $2\mu _{i}(1-\mu _{i})\le h a_{i} b_{i}$ and $\mu _{i}\le 1/2$ give $\mu _{i}\le hA^{2}<.0025$. This implies the stated $z_{i}$ estimate and $2h z_{i}^{2}\le .067 A^{2}$, so the resistance test of $E$ \S\,1 applies. Write $\one$ for the all-ones column and $e_{i}$ for a coordinate column. With $K_{ij}=(e_{i}-\mu )^{\mathsf{T}}M(e_{j}-\mu )$ put

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sigma =2Ah<.0045,\qquad R=K+\sigma \one\one\trans,\qquad S=R_{ii}=\max_{j} R_{jj},\qquad p_{j}=R_{ij}/S.}\par
\end{center}
The Poisson construction of $B$ \S\S\,4--5 gives $R$ entrywise nonnegative and $R\mu =\sigma 1$. Here $g_{j}$ denotes the mean completion time multiplied inside the expectation by the indicator that $j$ was last. For any $t\ge 0$, by the first-arrival estimate,

\begin{center}\setlength{\parskip}{2pt}
\eqline{1/S \le  a_{j} \le  g_{j}/h \le  \min(1.115, R_{jj} [z_{j} t+\exp(-t)/h]).\qquad (1)}\par
\end{center}
Indeed $R_{jj}\ge (1-\mu _{j})^{2}/a_{j}+\sigma \ge 1/a_{j}$ and $2A\ge a_{j}$. Thus $a_{j}\le a_{j}-(L\mu )_{j}+2A\mu _{j}$. For the upper moment use truncation at $t R_{jj}$ as well as $g_{j}/h=a_{j}-(L\mu )_{j}+\sigma  z_{j}\le A+\sigma \cdot .66<1.115$, using the bound of $G$ \S\,3 at shift fraction one. Some $a_{j}<1$, so $S>1$.

Given a cutoff $\sigma /S<\eta <1$, let $X$ be the time to cover all labels with $p_{j}\le \eta $ by draws avoiding $i$, divided by $S$. The set is nonempty by the $\mu$-average. The thinning comparison gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{E X \le  (H+\sigma )/(S(1-\eta )^{2}).}\par
\end{center}
If these labels finish before the first arrival at $i$, then the last label has $p_{j}>\eta $. By Jensen and independence, this forces $\exp(-(H+\sigma )/(S(1-\eta )^{2}))\le \sigma /(S\eta )$. At $\eta =.11$ and $S\ge 2.75$ this is impossible. Indeed

\begin{center}\setlength{\parskip}{2pt}
\eqline{.0045 \exp((9+.0045)/(2.75\cdot .89^{2})) < 2.75\cdot .11.}\par
\end{center}
For $H\ge 9$ replace $\sigma $ outside the exponential by $2Ah_{+}(H)$ and inside by .0045. The comparison improves because $1/(2.75\cdot .89^{2})<8/9$. Thus $S<2.75$.

\subsection{A linear budget for the product}
For $X_{0}\ge S$, $Y>0$ and $c\ge 0$ use (1) at $t=H+c$. If any $z_{j}<1/(Y H S^{2})$, then

\begin{center}\setlength{\parskip}{2pt}
\eqline{1 \le  (1+c/H)/Y + X_{0}^{2} \exp(-c-.57)/(H-.007).}\par
\end{center}
This uses $d<\exp(H-.57)$. Take $(X_{0},Y,c)=(2.75,1.33,2)$ to contradict the inequality at 9 and hence above it. Set $r=1/(1.33 H S^{2})$. We have $nh>H-.007>.999H$.

Assume $S\ge 1.16$. We use $w=.006$ and the inverse bound of $B$ \S\,5, taking $b=.66$, $\beta =brnh$ and $Q=(L^{2}+\mu \mu ^{\mathsf{T}}/h)^{-1/2}$. Since $r\le 1/(nh)$ it gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{K_{ij} \le  Q_{ij}+hJ,\qquad J=(b-\beta )/(\sqrt{r}+\sqrt{\beta })-\sqrt{r} \le  b/\sqrt{\beta } < S.}\par
\end{center}
For the last inequality use $b\cdot 1.33<.999$. Since $(2A/S+1)h<w$, nonnegativity and the row bound $Q\one\le \one/\sqrt{r}$ give

\begin{center}\setlength{\parskip}{2pt}
\eqline{\sum _{j\ne i}(p_{j}-w)_{+} \le  \sqrt{(1.33 H)}-1+w = B(H).}\par
\end{center}
In particular $B(9)<2.47$. For a band $L_{0}\le S\le U$ take $P=1-l/U$. Then $p_{j}\le P$ off $i$ by resistance. For $t>0$ put

\begin{center}\setlength{\parskip}{2pt}
\eqline{D(t) = \prod _{j\ne i, p_{j}>\eta } [1-\exp(-t(1-p_{j})/(1+p_{j}))]^{1/(1+p_{j})}.}\par
\end{center}
By the Poisson prefix comparison of Appendix $G$ \S\,3 at $\rho =1$ and the endpoint lemma $D$ \S\,1, for $w<\eta <P$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{g_{i}/S \ge  E \int _{X}^{\infty } t \exp(-t) D(t) dt,}\par
\eqline{-\log D(t) \le  B(H) \max_{p=\eta ,P} 1/[(p-w)(1+p)(\exp(t(1-p)/(1+p))-1)].}\par
\end{center}
Here we bounded $-\log(1-u)$ by $u/(1-u)$ \emph{after} taking the endpoints.

\textbf{A supporting line with a capped product.} Use the following parameters with $y=\alpha H$ and $Z=\delta H$.

\begin{center}\begin{tabular}{@{}lcccccc@{}}\toprule
$L_{0}$ & $U$ & $\eta $ & $\alpha $ & $\delta $ & a & $b'$\\
\midrule
1.16 & 1.5 & .030 & .560 & .917 & .876 & .22\\
1.5 & 2.75 & .035 & .445 & .720 & 2.18 & 2.02\\
\bottomrule\end{tabular}\end{center}
For each row, at $H=9$ check $9+.0045<L_{0}(1-\eta )^{2}Z$, and for $p$ equal to $\eta $ or $P$ and $(t,c)$ equal to $(y,a)$ or (Z,b'), check

\begin{center}\setlength{\parskip}{2pt}
\eqline{2.47 < c(p-w)(1+p)[\exp(t(1-p)/(1+p))-1].}\par
\end{center}
It follows for every $H\ge 9$ that

\begin{center}\setlength{\parskip}{2pt}
\eqline{E X \le  Z,\qquad D(y)\ge \exp(-a),\qquad D(Z)\ge \exp(-b').\qquad (2)}\par
\end{center}
Indeed $\sigma /S<w<\eta <P$. The first comparison improves as $H$ grows by division by $H$. In the product estimate $B(H)/H$ decreases since $\sqrt{(1.33 H)}>2(1-w)$, and $(\exp(cH)-1)/H$ increases for $c>0$.

Set $c=\exp(-b')$, $F(t)=(1+t)\exp(-t)$ and

\begin{center}\setlength{\parskip}{2pt}
\eqline{f(t)=t \exp(-t) \min(c,D(t)),\qquad I(x)=\int _{x}^{\infty } f(t)dt.}\par
\end{center}
The function $f$ is log-concave on the positive half-line since $\log(1-\exp(-a t))$ is concave and the minimum of concave functions is concave. From $Z$ onwards $f(t)=ct \exp(-t)$ is decreasing. Thus

\begin{center}\setlength{\parskip}{2pt}
\eqline{I(x) \ge  c F(Z)+f(Z)(Z-x)\qquad \;\text{for}\; x\ge 0.\qquad (3)}\par
\end{center}
In detail the difference has derivative $f(Z)-f(x)$, which is nonnegative on $[Z,\infty )$. On [0,Z] the superlevel set $f(x)\ge f(Z)$ is an interval containing $Z$, so the minimum difference occurs at 0 or $Z$. At $Z$ there is equality. At zero use $a>b'$, the monotonicity of $D$, $I(0)\ge \exp(-a)F(y)$ and

\begin{center}\setlength{\parskip}{2pt}
\eqline{(1+y)\exp(Z-y+b'-a)>1+Z+Z^{2}.}\par
\end{center}
This holds at $H=9$ and persists since $\delta -\alpha >2/H$. Taking expectations in (3) and using (2) gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{g_{i}/h \ge  L_{0} c F(Z)/h_{+}(H) > 1.115.}\par
\end{center}
Check the second comparison at 9 with $h_{+}$ replaced by $9/4499$. The logarithmic derivative of $L_{0} c F(Z)/h_{+}(H)$ exceeds $1-\delta -1/[H(1+\delta H)]>0$. Both bands contradict (1), proving $S<1.16$.

\subsection{Explicit prices}
Now repeat the beginning of \S\,2 with $(X_{0},Y,c)=(1.16,1.14,0)$. Thus $z_{j}\ge r=1/(1.14 H S^{2})$. The closing edge of $B$ \S\,2 gives $\Vert M\Vert \le 1/\sqrt{r}\le m=1.25\sqrt{H}$ as in $B$ \S\,5. With $T=1.875\sqrt{H}$, the uncentered bound of $B$ \S\,5 gives $M_{ij}\ge -3/(2n\sqrt{r})\ge -T/n$. Use the proof of $J$ \S\,2 with the actual value $J=nh$. Then the two centering constants satisfy

\begin{center}\setlength{\parskip}{2pt}
\eqline{a_{0}=\sqrt{(b/(rnh))}\le 1.02,\qquad c_{0}\le \sqrt{b}<.82.}\par
\end{center}
Here $b=.66$. Indeed $nh>.999H$ and $S<1.16$. Thus for $x\ne i$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{M_{ii}-M_{xi} \le  K_{ii}+h(a_{0}+c_{0}) \le  S}\par
\end{center}
by $a_{0}+c_{0}\le 2A$. Averaging over all $x$, including $x=i$ where the bound is trivial, gives $M_{ii}\le S$. Consequently, with $Z=M+(T/n)\one\one\trans$ and $\lambda =1/A=.9$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{Z\ge 0 \;\text{entrywise}\;,\quad Z_{ii} \le  1.162,\quad 0\le (T-\lambda )/n\le T/n\le .00125.}\par
\end{center}
For the last inequality use $n>\exp(H-.58)$, since $\sqrt{H} \exp(.58-H)$ is decreasing for $H\ge 9$.

Use the rewards and drop lemma of $J$ \S\S\,3--4 and $K$ \S\,2 with $\varepsilon =.258$. Write $s=1$ or 2 for the forbidden size, $k$ for the remaining exterior count, $r_{k}$ for its discovery reward and $f_{k}$ for the price of the potential. Keep $\lambda =.9$ and $l=.775$. In $K$ \S\,2 set $B=b_{\star}$, where $b_{\star}$ is the minimum of the quadratic form of $Z$ over probability columns on the forbidden set. Discard the terminal credit. Since $Z$ is entrywise nonnegative and $Z_{jj}\ge \lambda +(T-\lambda )/n$, testing the uniform column on the forbidden set gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{\lambda /s \le  b_{\star} \le  1.162-l(1-1/s).}\par
\end{center}
Indeed every resistance between distinct vertices is at least $2l$. The lower bound uses the diagonal and Cauchy--Schwarz. With $\theta =0$ and $m_{1}\le m$ in $J$ \S\,4 take

\begin{center}\setlength{\parskip}{2pt}
\eqline{C_{k}=\min((.387+.325/(k-1))/4, m/(4(k-1)))\qquad \;\text{for}\; k\ge 2.}\par
\end{center}
For $\tau =k(1-f_{k-1}/f_{k})$ the drop multiplied by $k/f_{k}$, called the scaled drop, is at least

\begin{center}\setlength{\parskip}{2pt}
\eqline{.9+\tau  b_{1}-(1-\tau )^{2} C_{k}\qquad \;\text{for}\; \tau \le 0,\qquad b_{1}\ge b_{\star}+(T-\lambda )/n,}\par
\eqline{.9-C_{k}\qquad \;\text{for}\; \tau \ge 0.}\par
\end{center}
At $\tau =1$ it is at least $\lambda +7\lambda /(8s)$ by the bound $d_{1}$ in $K$ \S\,2. For $k=1$ this lower bound applies directly to the drop divided by $f_{1}$. For any prices paying these rewards we have, before terminal credit,

\begin{center}\setlength{\parskip}{2pt}
\eqline{Q(F) \le  f_{n-s}[1+s A T/(n-s)] \le  1.003 f_{n-s}.\qquad (4)}\par
\end{center}
Indeed the initial payment of $K$ \S\,2 has this bound since $a_{i}\le A$ and $Z$ is nonnegative with row sums $T$. The term $2AT/(n-2)$ is at most $2\cdot (10/9)\cdot 1.875\cdot 3/4498<.003$ by the exponential lower bound on $n$ and the decrease of $\sqrt{H}/(\exp(H-.58)-2)$.

\subsection{Paying the rewards}
Write $H_{j}$ for the harmonic sum through $j$. For $j\ge 2$ the pair reward $P_{j}$ and singleton reward $Y_{j}$ of $J$ \S\,3 satisfy

\begin{center}\setlength{\parskip}{2pt}
\eqline{jP_{j}=(2H_{j+1}-3)/(j^{2}-1),\qquad 0<(j+1)Y_{j}<2/(j+2).}\par
\end{center}
Indeed $H_{j+1}-3/2\ge (j-1)/(j+1)$ by counting the terms. Since $H_{j+2}-1>1$, the subtracted fraction of the denominator of $Y_{j}$ is

\begin{center}\setlength{\parskip}{2pt}
\eqline{(j-1)/[2(j+2)(H_{j+2}-1)(H_{j+1}-3/2)] < 1/2.}\par
\end{center}
Write $x=\sqrt{(H/9)}\ge 1$, so $m=3.75x$. Use $f_{1}=.2$ in both cases. This covers the zero singleton reward and the pair reward $1.258/5$ by the lower bound $\lambda \cdot 23/16$ at one.

\textbf{Singletons.} Take $f_{k}=5/\sqrt{(k+6)}$ for $k\ge 2$. At 2 we have $f_{2}>1.7$ and $\tau >1$. Since the scaled drop increases with $\tau $ by $K$ (1), the bound $\lambda \cdot 15/8$ at one pays $2(1+1/\varepsilon )/5$ after multiplication by $f_{2}$. For $k\ge 3$, concavity gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{0\le -\tau \le u=k/[2(k+5)].}\par
\end{center}
Use $b_{1}=1.164$ and $C_{k}\le .1+.082/(k-1)$ in \S\,3. Since $(1+u)^{2}\le 1+2.5u\le 2.25$, the scaled drop is at least

\begin{center}\setlength{\parskip}{2pt}
\eqline{.8-1.414u-.185/(k-1) \ge  .09+2.7/(k+5) > .98/\sqrt{(k+5)}.}\par
\end{center}
Here $(k+5)/(k-1)\le 4$ and the last bound uses the arithmetic and geometric mean inequality. Multiplying by $(k+1) f_{k}$ gives at least $4.9\cdot 4/\sqrt{72}>2$, since $(k+1)/\sqrt{[(k+5)(k+6)]}$ increases. This covers $kY_{k-1}$ after division by $k+1$. By (4), $2m Q(F)\le 1.003\cdot 2\cdot 3.75\cdot 5 x/\sqrt{n}<1$ since $x \exp((.58-H)/2)$ decreases and $\exp(9-.58)>4500$.

\textbf{Pairs.} Put $p=19/8$ and, for $k\ge 2$,

\begin{center}\setlength{\parskip}{2pt}
\eqline{d(k)=k-1.5+130/(k+12),\qquad f_{k}=p x/[d(k)+9(x-1)].}\par
\end{center}
Here $d(k)$ is a function of $k$, distinct from $d=n-1$. The correction to the denominator slows the decrease in price when the norm bound grows. The extra drop will cover the larger loss $C_{k}$. Every price is nondecreasing in $x$ since $d(2)>9$ and $d(k)$ increases. Indeed $d(k)-d(k-1)=1-130/[(k+11)(k+12)]$ for $k\ge 3$.

First take $x=1$ and write $F_{k}$ for the resulting price. For $k\ge 2$ write $u=k(F_{k-1}/F_{k}-1)$. At $k=2$ check $-1<u<0$, and let $D_{2}$ be the linear interpolation of $\lambda -(.387+.325)/4$ and $\lambda \cdot 23/16$ at $-u$ in [0,1]. For $k\ge 3$ put

\begin{center}\setlength{\parskip}{2pt}
\eqline{C(k)=(.387+.325/(k-1))/4,\qquad C_{0}=3.75/[4(k-1)],}\par
\eqline{D_{k}=\lambda -.776u-(1+u)^{2} (C(k) \;\text{if}\; k\le 12, C_{0} \;\text{otherwise}\;).}\par
\end{center}
Through $k=80$ the program checks

\begin{center}\setlength{\parskip}{2pt}
\eqline{F_{k} D_{k} (k^{2}-1) > 2H_{k+1}-3,\qquad (5)}\par
\end{center}
with $0<u<1.04$ from $k=3$ and $u>.5$ from $k=13$. Thus $D_{k}$ is a lower bound on the scaled drop at $x=1$ and (5) pays $kP_{k}$. For $k\ge 80$ use

\begin{center}\setlength{\parskip}{2pt}
\eqline{u=k[1-130/((k+11)(k+12))]/d(k-1).}\par
\end{center}
Since $k-2.5\le d(k-1)\le k$ and $k/(k-2.5)<1.04$, these bounds on $u$ persist. Hence $D_{k}>.043$. Also $F_{k}\ge p/(k+1)$, and

\begin{center}\setlength{\parskip}{2pt}
\eqline{.043 p(k-1)>2H_{k+1}-3}\par
\end{center}
holds at 80 and persists by $.043p>2/82$. This proves (5) throughout.

For $x\ge 1$ the payment at $k=2$ follows since $f_{2}$ and $\tau $ increase and the same bound on $C_{2}$ applies. Here one can evaluate the affine drop at the old parameter and only then use the interpolation at that parameter. For $k\ge 3$ set

\begin{center}\setlength{\parskip}{2pt}
\eqline{q=9(x-1)/[d(k-1)+9(x-1)].}\par
\end{center}
Then $-\tau =(1-q)u$. Through $k=12$ the same bound $C(k)$ applies. For $k>12$ we have $C_{k}\le \min(C(k),x C_{0})$ and $C(k)\le C(13)<.104$. Convexity of the square gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{(1-\tau )^{2} C_{k} \le  (1-q)(1+u)^{2} x C_{0} + q\cdot .104}\par
\eqline{= (1+u)^{2} C_{0} + q[.104+(1+u)^{2} C_{0}(d(k-1)/9-1)].}\par
\end{center}
The bracket is bounded by $.104+(1+u)^{2}\cdot 3.75/36$ since $d(k-1)-9\le k-1$. This is less than $.776u$, by checking the convex difference at $u=.5$ and 1.04. The gain $.776qu$ in the linear part covers this loss. Thus the scaled drop is at least $D_{k}$ and $f_{k}\ge F_{k}$, proving payment for all $x$.

At $j=n-2$ the initial price is at most $p x/(n-3.5)$. Since $x^{2}=H/9$, (4) gives

\begin{center}\setlength{\parskip}{2pt}
\eqline{(d/H)m Q(F) \le  1.003\cdot 3.75 p (n-1)/[9(n-3.5)] < 1}\par
\end{center}
by checking $n=4500$ and monotonicity.

Return to the notation $y=M\mu $ and $u=\mu ^{\mathsf{T}}M\mu $ of $J$. Set $B_{il}=2(M-\Pi )_{il}^{2}$ in $J$ (4). By $\operatorname{tr}(M-\Pi )^{2}\le m(\operatorname{tr} M-d)$ and $\Vert M\mu \Vert ^{2}\le m \mu ^{\mathsf{T}}M\mu $, the two subtracted terms consume strictly less than the respective positive terms whenever the latter are positive. Hence $\gamma \le H$ implies $\operatorname{tr} M=d$ and $L=\Pi $. This contradicts the choice of $L\ne \Pi $.

\subsection{Arithmetic}
The rational checks are implemented in \texttt{infinite43.py}. For arguments from 0 to 12, the degree-32 Taylor series of the exponential and the same series plus one further copy of the last term give a bracket by geometric comparison. The price tests use rational comparisons, including (5) for $2\le k\le 80$ and the tail estimate at $k=80$. The optimization and the probabilistic identities are mathematical inputs. These checks use the mathematical bounds established above.
%
%
% From data.tex
\clearpage\section{Integer witnesses and check results}\label{app:N}
\subsection{Data for the two matrix templates}
The numbers below specify the templates in Appendix~I.6 completely.
For each of the forms $D,K,F$ we list the endpoint coefficients, the local coefficients and the diagonal, in this order. The empty list has length zero. All lists are read across, then down. The local entries in template 0 are multipliers as specified in I.6. The diagonal offsets follow the two templates.
\subsubsection*{Template 0}
\noindent\textit{$D$ endpoints}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{1140467\quad 1742330\quad 536085\quad 180913}}\par\noindent
}

\noindent\textit{$D$ local coefficients}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{10075124}}\par\noindent
}

\noindent\textit{$D$ diagonal}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{15207372\quad 10226614\quad 8459977\quad 6157903\quad 5137299\quad 4514348\quad 4079205\quad 3753218\quad 3498723}}\par\noindent
\eqline{\mathtt{3294191\quad 3126128\quad 2985531\quad 2866150\quad 2763587\quad 2674427\quad 2596237\quad 2527146\quad 2465686}}\par\noindent
\eqline{\mathtt{2410697\quad 2361246\quad 2316753\quad 2276902\quad 2241631\quad 2213323\quad 2201789\quad 2193493\quad 2205704}}\par\noindent
\eqline{\mathtt{2201196\quad 2212171\quad 2218936\quad 11342659}}\par\noindent
}

\noindent\textit{$K$ endpoints}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{49857\quad 255015\quad -204038\quad -372972\quad 241654}}\par\noindent
}

\noindent\textit{$K$ local coefficients}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{516995}}\par\noindent
}

\noindent\textit{$K$ diagonal}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{310540\quad 490565\quad 1096841\quad 967511\quad 1055871\quad 1134841\quad 1194300\quad 1239733\quad 1275428}}\par\noindent
\eqline{\mathtt{1304194\quad 1327885\quad 1347739\quad 1364624\quad 1379242\quad 1391917\quad 1403064\quad 1412963\quad 1421832}}\par\noindent
\eqline{\mathtt{1429849\quad 1437160\quad 1443942\quad 1450400\quad 1456816\quad 1464324\quad 1479641\quad 1489548\quad 1508395}}\par\noindent
\eqline{\mathtt{1521859\quad 1551927\quad 1562986\quad 542850}}\par\noindent
}

\noindent\textit{$F$ endpoints}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{199756\quad -192053\quad -213947}}\par\noindent
}

\noindent\textit{$F$ local coefficients}\par\nopagebreak
\noindent $\varnothing$\par
\noindent\textit{$F$ diagonal}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{1103326\quad 1129139\quad 674302\quad 889972\quad 1014290\quad 1073129\quad 1105321\quad 1126522\quad 1141832}}\par\noindent
\eqline{\mathtt{1153502\quad 1162727\quad 1170211\quad 1176417\quad 1181729\quad 1186211\quad 1190102\quad 1193514\quad 1196534}}\par\noindent
\eqline{\mathtt{1199240\quad 1201697\quad 1203909\quad 1205844\quad 1207502\quad 1208355\quad 1211805\quad 1204592\quad 1198020}}\par\noindent
\eqline{\mathtt{1198850\quad 1219304\quad 1208789\quad 1034121}}\par\noindent
}

\subsubsection*{Template 1}
\noindent\textit{$D$ endpoints}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{768514\quad 1575822\quad 375443\quad 208518}}\par\noindent
}

\noindent\textit{$D$ local coefficients}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{4479928\quad 3760103\quad 3224942\quad 2820550\quad 2504445\quad 2258884\quad 2062369\quad 1904629\quad 1779834}}\par\noindent
\eqline{\mathtt{1677499\quad 1590432\quad 1517975\quad 1454363\quad 1395274\quad 1342954\quad 1295590\quad 1252120\quad 1211265}}\par\noindent
\eqline{\mathtt{1174128\quad 1138834\quad 1107796\quad 1076935\quad 1048274\quad 1021975\quad 996824\quad 973550\quad 952263}}\par\noindent
\eqline{\mathtt{932382\quad 913052\quad 895212\quad 877872\quad 858896\quad 842179\quad 826114\quad 811195\quad 797192}}\par\noindent
\eqline{\mathtt{783977\quad 772026\quad 761026\quad 750326\quad 739577\quad 728497\quad 718069\quad 707651\quad 697924}}\par\noindent
\eqline{\mathtt{688109\quad 679978\quad 670321\quad 662112\quad 654137\quad 646317\quad 638542\quad 630255\quad 621835}}\par\noindent
\eqline{\mathtt{612126\quad 602238\quad -4410616}}\par\noindent
}

\noindent\textit{$D$ diagonal}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{28078289\quad 17117927\quad 12484922\quad 9784616\quad 8231279\quad 7168883\quad 6398479\quad 5811998\quad 5359518}}\par\noindent
\eqline{\mathtt{5014937\quad 4738803\quad 4511604\quad 4321802\quad 4160134\quad 4017570\quad 3891845\quad 3782933\quad 3686453}}\par\noindent
\eqline{\mathtt{3599093\quad 3525100\quad 3448940\quad 3384905\quad 3324571\quad 3270583\quad 3220976\quad 3176829\quad 3135473}}\par\noindent
\eqline{\mathtt{3099298\quad 3064604\quad 3037559\quad 3020897\quad 2982355\quad 3006774\quad 2993719\quad 3002762\quad 2996580}}\par\noindent
\eqline{\mathtt{2996489\quad 2994530\quad 2993526\quad 2995946\quad 2993376\quad 2994536\quad 2994648\quad 2991867\quad 2993749}}\par\noindent
\eqline{\mathtt{2993558\quad 2983317\quad 2993297\quad 3001943\quad 3002482\quad 3002610\quad 3002656\quad 3002450\quad 3001213}}\par\noindent
\eqline{\mathtt{2999330\quad 2994856\quad 2991400\quad 19407038}}\par\noindent
}

\noindent\textit{$K$ endpoints}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{107888\quad 442244\quad -187446\quad -444382\quad 108749}}\par\noindent
}

\noindent\textit{$K$ local coefficients}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{483025\quad 385338\quad 321541\quad 279378\quad 251377\quad 230329\quad 213637\quad 199608\quad 186990}}\par\noindent
\eqline{\mathtt{175621\quad 165563\quad 156342\quad 148330\quad 141730\quad 135720\quad 130230\quad 125329\quad 121093}}\par\noindent
\eqline{\mathtt{117083\quad 113697\quad 110052\quad 107121\quad 104364\quad 101620\quad 99147\quad 96672\quad 94180}}\par\noindent
\eqline{\mathtt{91675\quad 89484\quad 87157\quad 85060\quad 82885\quad 80926\quad 78825\quad 77028\quad 75202}}\par\noindent
\eqline{\mathtt{73410\quad 71489\quad 69475\quad 67581\quad 65907\quad 64522\quad 63137\quad 61899\quad 60599}}\par\noindent
\eqline{\mathtt{59549\quad 57950\quad 56615\quad 55394\quad 54231\quad 53134\quad 52130\quad 51382\quad 50772}}\par\noindent
\eqline{\mathtt{50651\quad 50649\quad -242380}}\par\noindent
}

\noindent\textit{$K$ diagonal}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{1453456\quad 2303340\quad 1682964\quad 1505509\quad 1589295\quad 1742456\quad 1875287\quad 1989877\quad 2069794}}\par\noindent
\eqline{\mathtt{2105968\quad 2122873\quad 2129413\quad 2125410\quad 2116930\quad 2113414\quad 2107195\quad 2103562\quad 2098819}}\par\noindent
\eqline{\mathtt{2095642\quad 2089822\quad 2085668\quad 2078492\quad 2077194\quad 2074575\quad 2070470\quad 2067405\quad 2064724}}\par\noindent
\eqline{\mathtt{2057877\quad 2053533\quad 2046331\quad 2038754\quad 2040542\quad 2064569\quad 2075443\quad 2090235\quad 2094758}}\par\noindent
\eqline{\mathtt{2097603\quad 2099676\quad 2099018\quad 2097195\quad 2097019\quad 2096422\quad 2097633\quad 2098243\quad 2098954}}\par\noindent
\eqline{\mathtt{2099502\quad 2101186\quad 2099788\quad 2116470\quad 2116210\quad 2115686\quad 2115357\quad 2115545\quad 2117915}}\par\noindent
\eqline{\mathtt{2121368\quad 2129203\quad 2139626\quad 2847076}}\par\noindent
}

\noindent\textit{$F$ endpoints}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{261558\quad -180461\quad -183823}}\par\noindent
}

\noindent\textit{$F$ local coefficients}\par\nopagebreak
\noindent $\varnothing$\par
\noindent\textit{$F$ diagonal}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{2295133\quad 1264323\quad 1161245\quad 1219665\quad 1388789\quad 1556581\quad 1670129\quad 1754685\quad 1796893}}\par\noindent
\eqline{\mathtt{1795590\quad 1789488\quad 1778799\quad 1776945\quad 1771476\quad 1762965\quad 1758214\quad 1759113\quad 1756376}}\par\noindent
\eqline{\mathtt{1750500\quad 1740196\quad 1733684\quad 1731755\quad 1727466\quad 1721006\quad 1716716\quad 1709632\quad 1707858}}\par\noindent
\eqline{\mathtt{1701640\quad 1704263\quad 1692038\quad 1677267\quad 1698154\quad 1696096\quad 1709742\quad 1714616\quad 1714461}}\par\noindent
\eqline{\mathtt{1709405\quad 1707007\quad 1705502\quad 1703849\quad 1709174\quad 1706794\quad 1702858\quad 1702788\quad 1696219}}\par\noindent
\eqline{\mathtt{1694584\quad 1699899\quad 1695619\quad 1715420\quad 1715591\quad 1715545\quad 1715363\quad 1714919\quad 1713274}}\par\noindent
\eqline{\mathtt{1711243\quad 1706668\quad 1702875\quad 2132496}}\par\noindent
}

\noindent\textit{Offsets of template 0, in increasing order from $n=3$ to $59$}\par\nopagebreak
{\small\ttfamily\noindent
\eqline{\mathtt{0\quad 504081\quad 209145\quad 35260\quad 10697\quad 0\quad 0\quad 0\quad 0}}\par\noindent
\eqline{\mathtt{0\quad 0\quad 0\quad 0\quad 0\quad 0\quad 0\quad 0\quad 0}}\par\noindent
\eqline{\mathtt{0\quad 0\quad 0\quad 0\quad 0\quad 0\quad 0\quad 0\quad 0}}\par\noindent
\eqline{\mathtt{0\quad 0\quad 0\quad 9953\quad 22734\quad 37623\quad 54398\quad 72939\quad 93165}}\par\noindent
\eqline{\mathtt{115004\quad 138393\quad 163268\quad 189568\quad 217233\quad 246001\quad 276215\quad 307614\quad 340142}}\par\noindent
\eqline{\mathtt{373744\quad 408367\quad 443960\quad 480474\quad 517862\quad 556080\quad 595085\quad 634837\quad 675298}}\par\noindent
\eqline{\mathtt{716431\quad 758203\quad 800582}}\par\noindent
}

\subsection{Scalar interpolation data}
Each row below gives the right endpoint, template index, the five parameters $u,\beta,\eta,t_0,P$ and the five ordinates in I.5. The first column is in units of $10^{-4}$ and the last ten in units of $10^{-5}$.
\paragraph{Orders 3--42.}\mbox{}\par\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule
End & Index & $u$ & $\beta$ & $\eta$ & $t_0$ & $P$ & $z_1$ & $z_2$ & $z_3$ & $z_4$ & $z_5$ \\ \midrule
4147 & 0 & 3087 & 15391 & 15258 & 103275 & 0 & 129853 & 28475 & -6534 & -22321 & 65006\\
5312 & 1 & 2742 & 13950 & 13987 & 101513 & 0 & 85741 & 13674 & -6161 & -12931 & 65000\\
7938 & 1 & 8869 & 16510 & 16115 & 112190 & 6434 & 32298 & 1472 & -12259 & -19586 & 43101\\
8640 & 1 & 10342 & 17485 & 17496 & 108107 & 4931 & 21838 & -3438 & -12875 & -20687 & 29823\\
9580 & 1 & 7507 & 19982 & 22821 & 107991 & 1611 & 8908 & -6536 & -10262 & -12884 & 25694\\
9945 & 1 & 5863 & 33535 & 40000 & 112487 & 360 & 543 & -5009 & -7599 & -9765 & 15803\\
\bottomrule\end{tabular}}
\paragraph{Orders 43--59.}\mbox{}\par\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule
End & Index & $u$ & $\beta$ & $\eta$ & $t_0$ & $P$ & $z_1$ & $z_2$ & $z_3$ & $z_4$ & $z_5$ \\ \midrule
3436 & 0 & 2175 & 10877 & 9769 & 105261 & 0 & 124338 & 24231 & -4903 & -12198 & 76080\\
3719 & 1 & 325 & 2778 & 2073 & 111485 & 0 & 116419 & 10208 & -3468 & 10 & 170945\\
5322 & 1 & 2104 & 10287 & 10094 & 120711 & 9771 & 69203 & 10922 & -5410 & -8712 & 113246\\
7000 & 1 & 7158 & 13377 & 12896 & 128969 & 12644 & 36802 & 3016 & -10293 & -15478 & 71425\\
7315 & 1 & 8106 & 13680 & 13313 & 127616 & 12130 & 32989 & 966 & -10604 & -16547 & 68040\\
7360 & 1 & 8173 & 13629 & 13422 & 127421 & 12332 & 32339 & 684 & -10655 & -16538 & 67578\\
\bottomrule\end{tabular}}
\subsection{Outcomes for the price comparison}
The first two columns specify the inclusive range of orders.
The third gives the total number of explicit stages for the two sizes of forbidden set.
The last column reports the integer upper comparison in units of $10^{-9}$. Each entry must be strictly less than $10^9$.
\begin{center}\begin{tabular}{@{}rrrr@{}}\toprule
First & Last & Stages & Comparison \\ \midrule
60 & 61 & 117 & 998639614\\
62 & 64 & 121 & 997491596\\
65 & 68 & 127 & 992611203\\
69 & 73 & 135 & 984241687\\
74 & 79 & 145 & 972745631\\
80 & 88 & 157 & 980560817\\
89 & 100 & 175 & 986131691\\
101 & 116 & 199 & 991628282\\
117 & 134 & 200 & 993028427\\
135 & 148 & 200 & 985570606\\
149 & 166 & 200 & 853148525\\
167 & 200 & 200 & 803378498\\
201 & 270 & 200 & 822967872\\
271 & 440 & 200 & 923024792\\
441 & 700 & 200 & 915326836\\
701 & 1400 & 200 & 949945514\\
1401 & 4000 & 200 & 999004648\\
4001 & 4599 & 200 & 938150931\\
\bottomrule\end{tabular}\end{center}
\clearpage
\subsection{Reproducing the numerical bounds}\label{sec:recheck}

\paragraph{A sample calculation.}
Take $n=42$. In Appendix~\ref{app:I}.5, the first two rows of the first table in N.2 are used directly. The four remaining gaps contribute $8,12,91,10$ intervals, respectively. Thus we get $2+8+12+91+10=123$ intervals. The first starts at $T=0.30$ and the last ends at $T=0.9945$, where $T$ is one minus the smallest eigenvalue of $L$ on contrasts. The change of variable $T\mapsto T/(1-T)$ takes the first endpoint to $3/7$ and the last to $9945/55$.
The coefficient comparison in I.5 gives a lower bound of $42363/10^8$ for the left side of I~(9) over these 123 intervals. For $T\le0.30$ we instead use the cubic test in I.4.

\paragraph{Cross-checks for the scalar tests.}
For each group of orders the second column below counts the intervals per order after interpolation. The third column is a lower bound on the smallest cubic Bernstein coefficient in the first test. The last column is a lower bound on the expression in I~(9) in the second test. The last two columns give integers in units of $10^{-8}$, rounded down.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Orders & Intervals per order & Cubic coefficient & Bound in I~(9)\\
\midrule
3--20  & 17  & 36603437 & 402099\\
21--35 & 25  & 37705941 & 80161\\
36--40 & 40  & 31312592 & 79610\\
41     & 54  & 29878970 & 68449\\
42     & 123 & 28430402 & 42363\\
43--56 & 15  & 6539290  & 169672\\
57--59 & 25  & 927753   & 115902\\
\bottomrule
\end{tabular}
\end{center}
Multiplying by the number of orders in each group and adding gives the 1,343 intervals reported in Section~\ref{sec:checks}.

\paragraph{Cross-checks for the excursion estimates.}
In N.3 the largest upper bound occurs for orders 1,401 through 4,000. It gives $q\le999004648/10^9$ in the comparison of J.5. In particular the factor $1-q$ there is at least $995352/10^9$. The verification of the prices by continuation and the separate evaluation of the continued steps agree on all eighteen rows.

\paragraph{Identification of the arithmetic files.}
The following SHA-256 digests identify the data and the three primary computations in Section~\ref{sec:checks}. From \texttt{anc/}, run each of the three main scripts with Python 3.11 or later and assertions enabled. Only the standard library is needed. The input data appear in N.1 and N.2.

\begin{flushleft}\small\ttfamily
audit/small45core.json\par\nopagebreak 8b7ea7809186dd5cc6fd1d88782d501f9f49530d4d6885e9317eaa9af7a08a7b\par\medskip
audit/small45core.py\par\nopagebreak c711086919f818d41044a0c263fbad18f16826380689f3f5dc528da31449b848\par\medskip
audit/small33/sparse.py\par\nopagebreak 4ab461c85e9ceb152e93cb9e67bb30ed534304706be592c96729a5387ce0f785\par\medskip
audit/unified45.py\par\nopagebreak f4104fede9b57e7cfa67ed186a7f5994dd963badc68fe2d35a4e5048430d73ec\par\medskip
audit/infinite43.py\par\nopagebreak 3cbc1ee4526b982177d6a85ced5069a3a58f4c3b87116c26032f48d6d5585666\par\medskip
\end{flushleft}
%
%
% From formal.tex
\clearpage
\addtocontents{toc}{\protect\nextcontents{Guide to the formal proof}{Appendix O starts from the finite equations for hitting times. Sections O.1--O.6 derive the optimality conditions. The last subsection records which conclusions have been formalized.}}
\section{The proof in Lean}\label{app:O}
The formal proof starts with the probability that a walk has failed to cover by time $t$. What can we do with these probabilities without constructing a measure on infinite paths? We first sum them by solving a finite system of linear equations. We can then recover the two discovery orders of Appendix~B by cancellation in finite sums. In Sections~O.1--O.6 we use this approach to derive the variational conditions and the deletion bound. Later sections explain the estimates and the arithmetic checks that exclude a first failure of~(II). Section~\ref{sec:verification} identifies the main Lean declarations and links to the public proofs.

\subsection{The unknowns of the finite problem}
Fix $n\ge2$. Throughout this appendix $c$ is symmetric, entrywise nonnegative and zero on the diagonal. Write $a_i=\sum_j c_{ij}$, $d=n-1$ and $D=\sum_i a_i$. Until we normalize the graph, $D$ may differ from $d$. For a probability column $p$ and each nonempty target $A$ consider the equations
\[
 g_A(i)=0\quad(i\in A),\qquad
 (Lg_A)(i)=p_i\quad(i\notin A),\qquad
 (Lf)(i)=\sum_j c_{ij}(f(i)-f(j)).
\]
On a connected graph these equations have a unique solution, by the maximum principle and finite dimensionality. We also use the equations for signed right hand sides. For probability columns every $g_A$ is nonnegative. Put
\[
 s_A=(-1)^{|A|+1},\qquad
 Gp=\sum_{A\ne\varnothing}s_Ag_A,\qquad
 \gamma=p\trans Gp .
\]
Here $G$ is a linear operator since solving the equations is linear in $p$. Each summand is symmetric by the identity $f\trans Lg=g\trans Lf$ applied to two solutions for the same target. In particular $G$ is symmetric.

For the original chain take $c_{ij}=\pi_iP_{ij}$ off the diagonal and $p=\pi$, giving $D=W$.
The partial sum over nonempty targets disjoint from a visited set $S$, evaluated at the current vertex $i\in S$, solves the first-step equations of Appendix~A. Indeed, inserting the next vertex $j$ in $S$ eliminates only summands that vanish at $j$. For $S\ne V$, the sum of the signs on the remaining nonempty subsets of $V\setminus S$ is one. Thus $\gamma=\E_\pi C$. In this scale the deterministic target is $D\gamma\ge dH_d$.
The formal proof of summability uses an equivalent maximum principle. At a positive maximum of a subsolution of the homogeneous first-step equations, every possible successor also maximizes. Among maximizers take one with largest visited set. Irreducibility forces the walk to reach a vertex outside that set, a contradiction. The finite system is therefore invertible. Its solution for unit charges bounds the finite partial sums from above, by applying the same principle to their difference. This proves summability before any interchange of infinite sums.

\subsection{Alternating sums}
For $T\ne\varnothing$, a set $X$ and a function $f$ of the target write
\[
 \mathcal A_X f(T)=\sum_{B\subseteq X}(-1)^{|B|} f(T\cup B).
\]
We use the operator componentwise on vector functions.
Suppose $\mathcal A_Y f(T)\ge0$ for every $Y\subseteq X$.
Then $\mathcal A_X(fg)(T)\ge0$ in every coordinate, where $(fg)(A)=f(A)g_A$.
To see this, induct on $|X|$. On $T$ the alternating sum vanishes. At $j\in X$ the half of the sum containing $j$ vanishes there, and induction gives nonnegativity. Off $T\cup X$ its Laplacian is $p_j\mathcal A_X f(T)\ge0$. The minimum principle finishes the argument, including the base case.

Taking $f=1$ gives $\mathcal A_Xg(T)\ge0$. Consequently the partial sum of signed potentials over nonempty subsets of $S$ is increasing with $S$, since adjoining a new vertex $i$ adds $\mathcal A_Sg(\{i\})$. In particular $g_{\{i\}}\le Gp$ componentwise.

\subsection{Attainment in a box}
Write $g_i$ for $g_{\{i\}}$ and $e_i$ for the $i$th coordinate column. Summing the equations outside $i$ gives $Lg_i=p-e_i$. Thus the existence of solutions for all singleton targets already forces connectivity. Indeed, if $Lf=0$ then $f(i)=f\trans p$ for every $i$ by symmetry. A nontrivial component would give a nonconstant such $f$.

We have $p\trans g_i\le\gamma$. The nonnegative energy of $g_i+g_j$ gives
\[
 g_i(j)+g_j(i)\le2p\trans g_i+2p\trans g_j\le4\gamma.
\]
For $i\in A$, comparison gives $0\le g_A\le g_i$. Fix the mass $D$ and any feasible cost $b$. To seek a smaller cost, it suffices to keep the entries of $c$ in $[0,D]$, those of $p$ in $[0,1]$ and those of all potentials in $[0,4b]$. Their defining equations and inequalities are closed, so a minimum exists. This also handles vanishing starting probabilities and graph limits with zero edge weights. Scaling the conductances multiplies the cost by the reciprocal factor. A fixed-mass minimum therefore minimizes $D\gamma$ over all positive masses.

\subsection{Varying the law and one edge}
Write $u_A=p-Lg_A$. It vanishes off $A$, and on $A$ its $i$th entry is $p_i+\sum_j c_{ij}g_A(j)$. At a minimizing law $p$, varying towards each point mass gives $Gp\ge\gamma\one$. For $f=Gp-\gamma\one$ we have $p\trans f=0$. Moreover,
\[
 (p-LGp)_i=\sum_{A\ne\varnothing}s_Au_A(i)
   =\mathcal A_{V\setminus\{i\}} u_{\cdot}(i)(\{i\})\ge0
\]
by the preceding alternating sum argument. Hence $0\le f\trans Lf\le f\trans p=0$. Connectivity gives $f=0$. This recovers the stationary last-discovery law in Appendix~B.

Here is an exact way to vary an edge. Add $t\ge0$ to the weight on $xy$. For each $A$ let $v_A$ solve the same equations with source $e_x-e_y$ in place of $p$, and write $\Delta w=w(x)-w(y)$ for a column $w$. The new potential is
\[
       g_A-\frac{t\Delta g_A}{1+t\Delta v_A}v_A.
\]
Direct substitution proves this formula, and $\Delta v_A=v_A\trans Lv_A\ge0$.
Reciprocity gives $p\trans v_A=\Delta g_A$. The new cost is therefore
\[
 \gamma-t\sum_{A\ne\varnothing}s_A
           \frac{(\Delta g_A)^2}{1+t\Delta v_A}.
\]
Multiplying by the new mass $D+2t$, comparing with $D\gamma$, dividing by $t>0$ and taking the limit at zero bounds the edge sensitivity by $2\gamma/D$. Its conductance-weighted mean equals this upper bound. This proves equality on the support, as needed for the sum of squares in Appendix~B.2.

\subsection{The signs and the diagonal}
For $T$ containing $i$, multiplication by the function $A\mapsto u_A(i)$ preserves nonnegativity of the alternating sums at $T$. This follows from the formula on $A$ for $u_A(i)$ and the multiplication argument of O.2.
For $i\ne j$ only targets containing both contribute to $J_{ij}$ of Appendix~B.2. The sign of the base set $\{i,j\}$ is negative. Applying this observation twice gives $J_{ij}\le0$. Expanding $Lg_A=p-u_A$ gives $LBL=J-pp\trans$ for $B=\sum_A s_Ag_Ag_A\trans$. Appendix~B.2 now applies, giving completeness and $LBL=(\gamma/D)L^2$.

For the diagonal fix $T=\{i\}$, $X=V\setminus T$ and write $u(A)=u_A(i)$. We have $u(T)=1$ and $\mathcal A_X u(T)=p_i$. Alternating sums $\mathcal A_Y u(T)$ decrease as $Y\subseteq X$ grows, since adjoining $j$ subtracts the nonnegative sum with base $T\cup\{j\}$. This gives $p_i\le 1-u_{\{i,j\}}(i)\le 1-p_i$ for any $j\ne i$. Subtract $p_i$ from $u(T)$ alone, calling the modified function $w$. Then $\mathcal A_Yw(U)\ge0$ for every $U\supseteq T$ and $Y\subseteq X$.

This last property is closed under products. Induct on the size of the differencing set, expanding a difference $\Delta_j f(U)=f(U)-f(U\cup\{j\})$ of a product as
\[
 \Delta_j(fk)(U)=f(U)\Delta_j k(U)+\Delta_j f(U)\, k(U\cup\{j\}).
\]
Differences and shifts preserve the required property on the remaining indices. Thus $0\le\mathcal A_X(w^2)(T)=J_{ii}-2p_i+p_i^2$, which proves $2p_i(1-p_i)\le (LBL)_{ii}$. In the normalization $D=d$ this is (IV).

\subsection{What is lost on deleting a vertex?}
Fix $i$ and write $X=V\setminus\{i\}$. Set $r=\mathcal A_Xg(\{i\})$. We have $r(i)=0$ and $(Lr)(i)=-p_i$, the latter by the alternating sum formula for the last law. For $j\ne i$, splitting the sum according to membership of $j$ gives
\[
 (Lr)(j)=\mathcal A_{X\setminus\{j\}}u_{\cdot}(j)(\{i,j\})\ge0 .
\]
Thus the mass of $Lr$ outside $i$ is $p_i$. For any lower bound $t_i$ on $g_i(j)$ at $j\ne i$,
\[
 p\trans r=g_i\trans Lr\ge p_i t_i .
\]
Eliminating $i$ from each system with target $\varnothing\ne A\subseteq X$ changes the weights and law exactly as in B.3. Denote the reduced law by $p'$ and the reduced cost by $\gamma'$. The potentials restrict to $X$, and the eliminated equation gives
\[
 p\trans g_A=(p')\trans(g_A|_X)+\frac{p_i^2}{a_i}.
\]
The signs over these targets sum to one. Hence $\gamma=\gamma'+p_i^2/a_i+p\trans r$. This is the deterministic version of the trace accounting.

%
% From four.tex
\subsection{A direct calculation on four vertices}\label{sec:four}
We include a separate proof for four vertices. It proves (II) for every law $p$, including laws with zero entries. This proof uses neither the minimum equations nor the numerical tests. The idea is to approximate the cost of hitting a single target by the costs of hitting pairs. We choose the approximation so that all remaining errors can be paid for one vertex at a time.

Use the notation of O.1, with $D=3$. For a set $S$ write $S^c=V\setminus S$. Set
\[
 r_i=g_{\{i\}^c}(i)-1/3,\qquad
 x_{ij}=g_{\{i,j\}^c}(i)-1/2\quad (i\ne j),\qquad x_{ii}=0,
 \qquad s_i=\sum_j x_{ij},\quad t_i=\sum_j x_{ij}^2.
\]
Here $s_i,t_i$ are local to this subsection. The subtracted constants are the values on the uniform clique. The equations for these potentials read
\begin{equation}\label{eq:four-row}
 a_i(r_i+1/3)=p_i,\qquad
 a_i(x_{ij}+1/2)-c_{ij}(x_{ji}+1/2)=p_i\qquad (j\ne i).
\end{equation}
For target $k$ use the trial potential $f_k(k)=0$ and $f_k(i)=1+(s_i-x_{ik})/2$ for $i\ne k$.
For example, if the other two vertices are $j,\ell$, the correction to the clique value at $i$ is $(x_{ij}+x_{i\ell})/2$. Expanding the nonnegative energy of $g_{\{k\}}-f_k$ gives
\[
 p\trans g_{\{k\}}\ge 2p\trans f_k-f_k\trans L f_k.
\]
Now $\sum_k f_k(i)=3+s_i$. In the inclusion--exclusion formula the terms for two and three targets at $i$ are $-(3/2+s_i)$ and $1/3+r_i$, respectively. Consequently
\[
 \gamma\ge 11/6+3+\sum_i p_i(s_i+r_i)-\sum_k f_k\trans L f_k.
\]
We will show that the last three terms sum to a nonnegative number.

For a directed edge $ij$, abbreviate $x=x_{ij}$ and $u=x_{ji}$. Define
\[
 B_{ij}=2+2(s_i-x)+(s_i-u)^2/2+(t_i-x^2)-(u^2-x^2)-(u-x).
\]
The last two differences cancel between directions. Expanding the remaining terms, for $i\ne j$ we get
\[
 B_{ij}+B_{ji}-2\sum_k(f_k(i)-f_k(j))^2
       =\tfrac12\sum_{k\ne i,j}(x_{ik}+x_{jk})^2\ge0.
\]
Thus $2\sum_k f_k\trans Lf_k\le\sum_{i,j} c_{ij}B_{ij}$. It will suffice to prove
\begin{equation}\label{eq:four-budget}
 \sum_j c_{ij}B_{ij}\le 2a_i+\tfrac73(p_i-a_i/3)+2p_i(s_i+r_i).
\end{equation}
Indeed, summing over $i$ cancels the middle term.

Fix $i$ and sample $j\ne i$ with probability $c_{ij}/a_i$. Keep $x,u$ as above and let $y,z$ be the two remaining off-diagonal entries in row $i$ of the array $(x_{ij})$. By~\eqref{eq:four-row}, $\E u=s_i-3r_i$. Substitution of~\eqref{eq:four-row} shows that twice the difference between the right and left sides of~\eqref{eq:four-budget}, divided by $a_i$, equals
\[
 \E\big[(x-u-y-z)^2-4yz+4r_i^2\big].
\]
For clarity, the substitution uses $p_i s_i=\sum_{j\ne i}x_{ij}[a_i(x_{ij}+1/2)-c_{ij}(x_{ji}+1/2)]$ and $p_i r_i=a_i r_i(r_i+1/3)$.

Put $m=\E(y+z)$. We claim that $4\E(yz)\le m^2$. Name the three entries in decreasing order $X\ge Y\ge Z$, with selection probabilities $a,b,c$. Put $A=a(Y-Z)$, $B=b(Z-X)$, $C=c(X-Y)$. Then
\[
 m^2-4\E(yz)=(A-C)^2+B^2-2B(A+C)\ge0.
\]
Finally $\E(x-u-y-z)=3r_i-2m$. Bounding the mean square below by the square of the mean gives
\[
 \E\big[(x-u-y-z)^2-4yz+4r_i^2\big]
 \ge(3r_i-2m)^2-m^2+4r_i^2=3(m-2r_i)^2+r_i^2\ge0.
\]
This proves~\eqref{eq:four-budget} and completes the calculation.
%
%
% From discovery.tex
\subsection{A finite substitute for the law of the discovery order}\label{sec:finiteorder}
Here is another way to derive the order estimates used in Appendix~I. What we need from an order is the sequence of sets obtained as vertices are removed. A flow on subsets suffices to find one order with cost at most the mean. This observation lets us check the argument in Lean using only finite sums.

Take the minimizing pair of O.4, normalized to $D=d$, with $Gp=\gamma\mathbf 1$. For $T\ne\varnothing$ define
\[
 F_i(T)=\mathcal A_{V\setminus T}u_{\cdot}(i)(T),\qquad u_A=p-Lg_A.
\]
Think of $F_i(T)$ for $i\in T$ as the mass that leaves $T$ by deleting $i$. It is nonnegative by O.5. If $i\notin T$, then $F_i(T)=-F_i(T\cup\{i\})$ by pairing terms, since $u_A(i)=0$ off $A$. Summing over $i$ gives one at $V$ and zero at every other nonempty $T$, since every $u_A$ sums to one. Hence the masses give a unit flow from $V$ to $\varnothing$. The first and last removed vertices both have law $p$, by $u_V=p$ and O.4.

Write $\Pi=I-\mathbf 1\mathbf 1\trans/n$ and let $M$ be the symmetric inverse of $L$ on the space of columns summing to zero, extended by zero on constants. For each nonempty proper $T$ choose any real column $b_T$ supported on $T$ and summing to one. We allow negative entries. Choose any fixed column $\phi$ and put
\[
 Y_T=M b_T-\phi,\qquad Y_V=Y_{\varnothing}=0.
\]
Give the edge deleting $i$ from $T$ cost $Y_T(i)-Y_{T\setminus\{i\}}(i)$. Its contribution is weighted by the flow on that edge. The total weighted cost is exactly
\begin{equation}\label{eq:finiteorder}
 \sum_{\varnothing\ne T\subseteq V}\sum_i F_i(T)Y_T(i)=\gamma.
\end{equation}
Indeed, $\phi$ cancels between the two endpoints. For $A\supseteq T$,
$b_T\trans M u_A=b_T\trans M p+\bar g_A$, where $\bar g_A$ is the arithmetic mean of $g_A$ over all vertices. This follows from $ML=\Pi$ and $g_A=0$ on $T$. The constant term cancels under differencing for proper $T$. Thus we are left with $\sum_{T\ne\varnothing}\mathcal A_{V\setminus T}\bar g(T)$, since $\bar g_V=0$. The coefficient of $\bar g_A$ in the sum is $s_A$. This proves~\eqref{eq:finiteorder} by averaging $Gp$.

In particular, there is a path of cost at most $\gamma$. For a direct proof let $v(T)$ be the minimum cost from $T$ to $\varnothing$. The difference $v(T)-v(T\setminus\{i\})$ is at most the edge cost. Summing with flow weights proves $v(V)\le\gamma$. We use this conclusion twice with different choices of $Y$. The two paths may be different.

\subsection{A short certificate for five to seven vertices}\label{sec:shortcert}
Suppose $n\in\{5,6,7\}$ and $\gamma<H_d$. Label vertices in reverse deletion order as in Appendix~I.3. We write $T_k=\{1,\ldots,k\}$ in this order. The cost of this path is
\[
 S=\sum_{k=1}^d (Y_{T_k}(k)-Y_{T_k}(k+1)).
\]
Every choice below is defined on the original named vertices before the order is chosen. We use $Z=M-\Pi$ and write $\|Z\|_F^2=\sum_{ij} Z_{ij}^2$.

\paragraph{First path.}
Take $b_T$ uniform on $T$ and $\phi(i)=M_{ii}/2$. Write $v_j$ for the unit Helmert columns of I.3, which form an orthonormal basis of the space perpendicular to constants. Let
\[
 W_j=\frac12\left(\frac1j+\frac1{j-1}\right)\quad(2\le j<n),\qquad
 W_n=\frac{n}{2d}.
\]
The summation by parts of I.3 gives $S=\sum_{j=2}^n W_j v_j\trans M v_j$, since the endpoint correction replaces $M_{11}/2$ by $M_{nn}/2$. Choose a path with $S\le\gamma$. We will bound $\operatorname{tr}M$ by $B$ using the following rational parameters. All terminating decimals in the table are exact.
\[
\begin{array}{c|c|c|c|c}
 n& b & r & (r_j)_{j=2}^n & B \\ \hline
 5 & 1/5 & .55 & (.74,1.18,1.81,.84) & 19/4\\
 6 & 7/40 & .5 & (.659,1.017,1.463,2.236,.766)&153/25\\
 7 & 3/20 & .46 & (.593,.890,1.222,1.679,2.519,.698)&39/5
\end{array}
\]
For each $j$ the nonnegative energy of $M v_j-r_jv_j$ gives
$v_j\trans M v_j\ge 2r_j-r_j^2 v_j\trans L v_j$.
The table satisfies $W_j\ge b$ and $(W_j-b)r_j^2\le r^2$. Therefore
\[
 H_d>S\ge b\operatorname{tr}M+2\sum_j (W_j-b)r_j-r^2d,
\]
which gives $\operatorname{tr}M\le B$ by substitution.

For $n=5,6$ put $R=B-(d-1)^2/d$, so $R=5/2$ or $73/25$, respectively. For any column $x$ of sum zero and any real $t$, Cauchy--Schwarz in the energy form gives
\[
 \sum_i (x_i-t(Lx)_i)^2
 \le (\operatorname{tr}M-2td+t^2d)\, x\trans L x.
\]
In fact the $i$th term on the left is the square of the energy pairing of $x$ with $Me_i-te_i$. Expand the left side, drop $t^2\|Lx\|^2$ and take $t=(d-1)/d$. This proves $\|x\|^2\le R x\trans L x$. Applying it to the columns of $Z$ gives
\begin{equation}\label{eq:shortnorm}
 \|Z\|_F^2 \le R\operatorname{tr}(Z L Z)=R(\operatorname{tr}M-d).
\end{equation}

\paragraph{Changing scale.}
For $n=7$ we make a small change of scale. For uniformity put $s=1$ at $n=5,6$ and $s=\operatorname{tr}M/6$ at $n=7$. Set $N=M/s$ and $X=N-\Pi$. We claim that in all three cases
\begin{equation}\label{eq:shortscale}
 \|X\|_F^2\le R(\operatorname{tr}M-d)/s,
 \qquad R=100/39\text{ at }n=7 .
\end{equation}
Only $n=7$ needs proof. Write $u=\operatorname{tr}M-6\ge0$, using $\operatorname{tr}(ZLZ)=u$. The same energy argument as above gives $\|Z\|_F^2\le (\operatorname{tr}M-25/6)u$. Since $sX=Z-(u/6)\Pi$,
\[
 s^2\|X\|_F^2=\|Z\|_F^2-u^2/6\le(11/6+5u/6)u\le (100/39)su.
\]
The last step uses $0\le u\le9/5$.

\paragraph{Second path.}
Use $N$ in place of $M$ in the definition of $Y$. The minimum path cost is then at most $\gamma/s$ by~\eqref{eq:finiteorder} applied with endpoint column $s\phi$ and division by $s$. For a set $T$ of size $k$ choose $b_T(i)=1/k+z_T(i)-\sum_{j\in T}z_T(j)/k$ on $T$ and zero elsewhere. Here $z_T=0$ for $k=1$, and otherwise
\[
 z_T(i)=\left(t_k+\frac{l}{k-1}\right) N_{ii}
            -\frac{2t_k}{k}\sum_{j\in T} N_{ij},
 \qquad (t_2,t_3,t_4,t_5,t_6)=(0,1/2,7/18,47/144,57/200).
\]
We take $l=5/36$ for $n=5$, $l=43/240$ for $n=6$ and $l=21/100$ for $n=7$. The endpoint column is
\[
 \phi(i)=(1/2-l) N_{ii}
       +\frac{\mathbf 1_{\{n=6\}}}{4}\sum_j X_{ij}(X_{jj}-X_{ij})
       -\frac{3\mathbf 1_{\{n=7\}}}{20}\sum_j X_{ij}^2.
\]
With $a=H_d/d$, the inequality we need for every path is
\begin{equation}\label{eq:smallsquare}
 S-H_d-a(\operatorname{tr}N-d)+(a/R)\|X\|_F^2\ge0.
\end{equation}
It is just a quadratic form in the $\binom n2$ off-diagonal entries of $X$. Here are complete instructions for checking its sign with small rational matrices. Substitute $N=\Pi+X$, $X_{ii}=-\sum_{j\ne i}X_{ij}$ and $X_{ji}=X_{ij}$. The constant and linear coefficients vanish. Form the symmetric matrix of the remaining polynomial in lexicographic order of pairs, splitting each mixed coefficient equally between the two corresponding entries. Eliminate the first row and column of the matrix $Q$ by replacing $Q_{ij}$ with $Q_{ij}-Q_{i1}Q_{1j}/Q_{11}$ for $i,j>1$. Record $Q_{11}$ before each elimination and repeat. The integer parts of $1000$ times the successive pivots are
\[\begin{array}{c|l}
5 & 833,877,990,779,257,291,297,390,511,530 \\
6 & 1125,1168,1289,1314,792,203,208,373,38,206,291,20,281,15,16 \\
7 & 937,1031,1101,1066,1020,412,211,181,389,462,122,\\
  & 215,287,343,153,279,333,169,322,175,176\\
\end{array}\]
Thus each pivot is positive. Completing the square at each step proves~\eqref{eq:smallsquare}. The files \texttt{FiveCertificate.lean}, \texttt{SixCertificate.lean} and \texttt{SevenCertificate.lean} give the corresponding exact identities as sums of squares and verify them by polynomial normalization. For the second path chosen by~\eqref{eq:finiteorder}, equations~\eqref{eq:shortscale} and~\eqref{eq:smallsquare} imply
\[
 \gamma/s\ge S\ge H_d+a(\operatorname{tr}N-d)-a(\operatorname{tr}M-d)/s=H_d/s.
\]
This is the desired contradiction.
%
%
% From highcert.tex
\subsection{Combining the two path costs at eight and nine vertices}\label{sec:highcert}
We continue with $M,\Pi,Z,H_d$ and $a=H_d/d$ from the preceding subsection. Write $u=\operatorname{tr}M-d$. As before, $u=\operatorname{tr}(ZLZ)\ge0$. The energy argument giving~\eqref{eq:shortnorm}, now with the actual value of the trace in place of its upper bound, gives
\begin{equation}\label{eq:largequad}
 \|Z\|_F^2\le (2-1/d+u)u.
\end{equation}
For $n=9$ we also use $u\le13$. Indeed the first path of Section~\ref{sec:shortcert} has cost at least $.13\operatorname{tr}M$, since each $W_j\ge.13$ and $M$ is positive semidefinite. Thus $\operatorname{tr}M\le H_8/.13<21$.

The idea is to add a multiple of the first path cost to the second, choosing the multiple to be proportional to the excess trace $u$. This is allowed because~\eqref{eq:finiteorder} holds for both choices of the costs on the same flow. Take the following parameters, all exact.
\[
\begin{array}{c|ccccc}
 n & k_0 & \alpha & \beta & l & \delta \\ \hline
 8& .7 & .19 & .19 & 197/840 & 0\\
 9& .6 & .147 & .14225 & 499/1960 & 1/4
\end{array}
\]
Set $s=1+k_0 u$. Use the coefficients $t_k$ of Section~\ref{sec:shortcert}, extended by $t_7=51/200$ and $t_8=341/1470$. In general they are given for $3\le k<n$ by
\[
 t_k=\frac{k}{k-1}\left(\frac1{k-2}\sum_{j=2}^{k-1}W_j-W_k\right).
\]
Use the formula for $z_T$ there with $N=M$ and this value of $l$. Use the following column on $T$ of size $k$, extended by zero off $T$, and the following endpoint correction.
\[
 b_T(i)=\frac{s}{k}+z_T(i)-\frac1k\sum_{j\in T}z_T(j),
 \qquad \phi(i)=(s/2-l)M_{ii}+\delta\sum_j Z_{ij}(Z_{jj}-Z_{ij}).
\]
The column sums to $s$. By~\eqref{eq:finiteorder} applied to $b_T/s$ and $\phi/s$, there is a path of cost $S\le s\gamma$. The certificate for every path is
\begin{equation}\label{eq:largecert}
 S-s H_d-au+\alpha\|Z\|_F^2-\beta u^2\ge0.
\end{equation}
For reproducibility, the elimination in Section~\ref{sec:shortcert} with variables $Z_{ij}$ for $i<j$ gives the following integer parts of $1000$ times the pivots.
\[\begin{array}{c|l}
8 & 2100,1246,1005,901,840,797,557,127,149,359,407,412, \\
  & 414,350,373,395,404,458,393,407,416,403,407,416, \\
  & 347,411,281,163 \\
9 & 2319,1671,1450,1344,1281,1237,1204,802,180,154,297,334, \\
  & 343,339,56,201,240,278,293,297,34,247,275,287, \\
  & 292,26,269,278,282,23,271,273,19,262,14,5 \\
\end{array}\]
In both cases the constant and linear terms vanish. The files \texttt{EightCertificate.lean} and \texttt{NineCertificate.lean} contain the exact square identities. Combining~\eqref{eq:largequad} and~\eqref{eq:largecert} yields
\[
 s(\gamma-H_d)\ge \big[a-\alpha(2-1/d)-(\alpha-\beta)u\big]u\ge0.
\]
The last comparison uses $u\le13$ only at order nine. This excludes a strict violation.
%
%
% From tencert.tex
\subsection{A weighted energy bound at ten vertices}\label{sec:tencert}
At $n=10$ the coefficient of $u^2$ in~\eqref{eq:largequad} is too large for the next certificate. A useful way to improve it is to keep track of the energy of the individual Helmert columns. We use $d=9$, $H_d=7129/2520$ and $u=\operatorname{tr}M-9$ throughout this subsection.

\paragraph{A first path and an inequality for every contrast.}
Take the uniform choice of the first path of Section~\ref{sec:shortcert}. As there, label the vertices by the resulting order and let $v_j$ be the unit Helmert columns. Then
$\sum_j W_j v_j\trans M v_j\le H_d$.
Write $E(x)=x\trans L x$ and set $A=.745$, $r=1.12$. For $2\le j\le10$ let $w_j=1+2.5(W_j-17/144)$. Choose $q_j$ in order as follows
\[
 (q_2,\ldots,q_{10})
  =(1.6061,1.3215,1.1975,1.1257,1.0785,1.0448,1.0196,1,1.4469).
\]
They satisfy $1\le q_j$ and $q_j^2\le w_j$.

For a column $f$ perpendicular to constants, put $x_j=v_j\trans f$, $y_j=v_j\trans Lf$ and $z_j=q_j Mv_j-rv_j$. By Cauchy--Schwarz,
\[
  (2A-A^2)x_j^2-2Arx_jy_j
  \le (q_j x_j-r y_j)^2
  \le E(f) E(z_j).
\]
The first inequality follows by expanding $(q_j x_j-r y_j-Ax_j)^2$ and using $q_j\ge1$. Since
$E(z_j)\le w_j v_j\trans Mv_j-2q_jr+r^2 E(v_j)$, summation gives
\[
 (2A-A^2)\|f\|^2\le
 \left(2Ar+(1-2.5\cdot17/144)(9+u)+2.5H_d-2r\sum_j q_j+9r^2\right)E(f).
\]
Substituting the parameters and comparing the constant and linear coefficients gives
$\|f\|^2\le (2.24+.754u)E(f)$.

\paragraph{Shifting the center.}
For $u\ge1$ apply the last bound to each column of $M-.94\Pi$. Adding gives
\[
 \|Z\|_F^2+.12u+9\cdot .06^2\le (2.24+.754u)(u+9\cdot .06^2).
\]
For $0\le u\le1$ use~\eqref{eq:largequad}. In either case
\begin{equation}\label{eq:tennorm}
 .143\|Z\|_F^2\le (7129/22680)u+.108u^2 .
\end{equation}

\paragraph{The second path.}
Use the construction of Section~\ref{sec:highcert} with $k_0=.48$, $l=5471/20160$, $\alpha=.143$ and $\beta=.108$. Use the same general formula for $t_k$ through $k=9$. For this order the endpoint column is
\[
 \phi(i)=(s/2-l)M_{ii}
   +\sum_j Z_{ij}(.26 Z_{jj}-.248 Z_{ij})-.006uZ_{ii}.
\]
The constant and linear parts on the left of~\eqref{eq:largecert} vanish. The integer parts of $1000$ times the successive pivots of the quadratic part, calculated as in Section~\ref{sec:shortcert}, are
\[\begin{array}{l}
2088,1643,1460,1362,1301,1257,1225,1200,800,166,123,278, \\
325,341,344,340,50,182,224,267,286,294,295,25, \\
234,267,280,287,289,20,259,268,272,272,18,260, \\
260,256,17,249,240,15,226,14,14 \\
\end{array}\]
Thus~\eqref{eq:largecert} holds. Combining it with~\eqref{eq:tennorm} gives $s\gamma\ge S\ge s H_d$, which completes this case.
%
%
% From elevencert.tex
\subsection{One order for both costs at eleven vertices}\label{sec:elevencert}
At $n=11$ we keep the weights of the individual columns in the quadratic certificate itself. The price is that we need the two costs on the same path. As in Section~\ref{sec:highcert}, we choose a linear combination before selecting a path.

Write $d=10$, $H_d=7381/2520$, $a=H_d/d$, $u=\operatorname{tr}M-d$ and $Z=M-\Pi$. For any order use the columns $v_j$ and coefficients $W_j$ from Section~\ref{sec:shortcert}. Put
\[
 S_0=\sum_{j=2}^{11} W_j v_j\trans M v_j,\qquad
 b_j=.072+.143 W_j,\qquad B=\sum_{j=2}^{11} b_j\|Z v_j\|^2 .
\]
Here $S_0$ is the cost for uniform columns and the endpoint correction $M_{ii}/2$. Set $\ell=0$ if $u\le .32$ and $\ell=.143(u+.88)$ otherwise. We claim
\begin{equation}\label{eq:elevenbound}
 B\le au+.072u^2+\ell(S_0-H_d).
\end{equation}

\paragraph{Small excess trace.}
In the proof of~\eqref{eq:shortnorm} take $t=1$. In place of dropping a square, bound the left side from below by the sum of
$2c x_i(x_i-(Lx)_i)-c^2x_i^2$ with $c=.43$. Thus
$(2c-c^2)\|x\|^2\le(u+2c)x\trans L x$.
Apply this to each column of $Z$ to get
\[
 B\le .17925\|Z\|_F^2\le
 \frac{.17925}{2c-c^2}(u+2c)u\le au+.072u^2
 \qquad(0\le u\le .32).
\]
The first factor is the largest of the $b_j$.

\paragraph{Large excess trace.}
Write $K=u+1.9$, $p=.327$ and $q=.98$. The energy argument of Section~\ref{sec:shortcert} with $t=.9$ gives $\|x\|^2\le K x\trans L x$ on contrasts. For each $j$ choose
\[
 r_j=\frac{\lfloor 10^7 p\sqrt{b_j}\rfloor}{10^7b_j},
 \qquad c_j=\frac{\lceil 10^7 b_j(1-r_j^2)\rceil}{10^7}.
\]
Applying the energy bound to $Mv_j-r_jv_j$ and expanding gives
\[
 \|Zv_j\|^2\le (K-2+2r_j)v_j\trans M v_j+
       1-2Kr_j-r_j^2+K r_j^2 v_j\trans L v_j .
\]
Use $b_jr_j^2\le p^2$ and $2b_jr_j\le qb_j+p^2/q$. On multiplying by $b_j$ and summing, we get
\[
 B\le [ .072(K-2+q)+p^2/q](10+u)
       +.143(K-2+q)S_0+\sum_j(c_j-2K b_jr_j)+10Kp^2.
\]
Since $.143(K-2+q)=\ell$, the coefficient of $S_0$ agrees with~\eqref{eq:elevenbound}. Both coefficients of $u^2$ are $.072$. The remaining affine comparison follows by substitution at $u=.32$ and checking the slope.

\paragraph{The path certificate.}
Take $s=1+.342u$ and $l=6479/22680$ in the definition of $b_T$ from Section~\ref{sec:highcert}, with $t_k$ given there. The endpoint correction is now
\[
 \phi(i)=(s/2-l)M_{ii}+
    \sum_j Z_{ij}(.248Z_{jj}-.214Z_{ij})-.010u Z_{ii}-.020Z_{ii}^2 .
\]
Let $S$ be the resulting path cost. For every path we have
\begin{equation}\label{eq:elevencert}
 S-s H_d-au+B-.072u^2\ge0 .
\end{equation}
Indeed, the constant and linear terms vanish. With the convention of Section~\ref{sec:shortcert}, the integer parts of $1000$ times the pivots are
\[\begin{array}{l}
1923,1537,1360,1252,1180,1129,1091,1060,1036,796,191,130,\\
265,302,313,314,310,304,144,108,136,187,208,217,\\
219,218,73,135,166,182,189,193,194,41,152,166,\\
173,177,178,25,156,163,167,169,16,157,161,163,\\
11,157,159,7,157,4,2.
\end{array}\]
Now add $\ell$ times the uniform choice to the adjusted columns and endpoint corrections. Their combined column mass is $s+\ell>0$. By~\eqref{eq:finiteorder}, after division by this mass, there is an order with
$S+\ell S_0\le(s+\ell)\gamma$. For that order, \eqref{eq:elevenbound} and~\eqref{eq:elevencert} imply $S+\ell S_0\ge(s+\ell)H_d$, excluding a strict violation.
%
%
% From finiteestimates.tex
\subsection{Two further estimates by finite differences}
Here we indicate how to recover two probabilistic inequalities in the main proof by the same method. The corresponding Lean files are \texttt{Survival.lean} and \texttt{Prefixes.lean}.

\paragraph{A bound on the time of the last discovery.}
Keep $D=d$ and put $h=\gamma/d$. Fix a shift $\sigma>0$ with $p_ip_j\le\sigma c_{ij}$ for $i\ne j$. Write $S_A=\sigma+p\trans g_A$ and $y_A=g_A/S_A$. Off the boundary $A$, $y_A$ solves
\[
 (L+pp\trans/\sigma)y_A=p/\sigma .
\]
The matrix has nonpositive off-diagonal entries and positive row sums. The minimum principle as in O.2 gives nonnegative alternating sums for $y_A$. The same holds for $\exp(-t/S_A)$ at $t\ge0$, by writing it as $\exp(-t/\sigma)\exp((t/\sigma)p\trans y_A)$ and using closure under products and limits. On sets containing $i$, the ratio $u_A(i)/S_A$ has the same property by the $i$th row equation with $y_A(i)=0$.

Apply $\mathcal A_{V\setminus\{i\}}$ at $\{i\}$ to $u_A(i)S_A\exp(-t/S_A)$, and call the result $F(t)$. Twice differentiating shows that $F$ is convex. Its derivative at zero is $-p_i$. Alternating sums decrease on enlarging the differencing set, so $F(t)\le S_{\{i\}}\exp(-t/S_{\{i\}})$. By the mixed moment identity of B.5, $F(0)=h(a_i-(Lp)_i)+\sigma p_i$. Taking $t=-S_{\{i\}}\log p_i$ now yields
\[
 h(a_i-(Lp)_i)+\sigma p_i\le S_{\{i\}}p_i(1-\log p_i).
\]

\paragraph{The two-prefix bound of C.1.}
Fix distinct $i,j$, put $X=V\setminus\{i,j\}$, and write $u(A)=u_A(i)$ and $v(A)=u_{A\cup\{j\}}(i)$. For $f=u,v$ set
\[
 D_k(f)=\mathcal A_X\big[f(A)(u_{A\cup\{j\}}(k)-u_A(k))\big](\{i\}).
\]
We have $\sum_k D_k(f)=0$. For $k\in X$, pairing terms according to membership of $k$ reduces $D_k(f)$ to the alternating sum on $X\setminus\{k\}$ of the product of $f$ with the difference $u_A(k)-u_{A\cup\{j\}}(k)$ at $\{i,k\}$. This is nonnegative by O.5. Let $z=g_i-g_j+g_j(i)\mathbf 1$. Its Laplacian is $e_j-e_i$, so $0=z_i\le z_k\le z_j=r_{ij}$ by the maximum principle. Pairing with the change in the entrance law gives $z\trans (u_{A\cup\{j\}}-u_A)=g_A(j)$ for $i\in A$. Consequently the mixed moment $h(a_i+c_{ij})$ equals $z\trans D(u)$ and is at most $-r_{ij}D_i(u)$. Splitting the defining sums for $J$ from O.5 at $j$ gives $J_{ii}=-D_i(u)-D_i(v)$ and $J_{ij}=-D_j(v)$. Hence $-D_i(u)\le J_{ii}+J_{ij}$, as required.
%
%
% From globalspectral.tex
\subsection{An elementary spectral bound from the last law}\label{sec:globalspectral}
Here is an estimate valid simultaneously at all remaining orders $n\ge12$. We give the details because it uses only the finite reduction above and removes the need for the first rough spectral cutoff in Appendix~I. It does not give the stronger input needed at orders 43 to 59.

Write $d=n-1$, $H=H_d$ and $h=\gamma/d$, with $H-1/d<\gamma<H$ as in (III). Then
\begin{equation}\label{eq:coarsemin}
 p_i\ge\frac{h}{4H^3}\quad\text{for all }i,\qquad
 \frac{\|x\|^2}{4H^3}\le\|Lx\|^2\le3.4848\|x\|^2\quad\text{when }\sum_i x_i=0.
\end{equation}

\paragraph{The time needed to hit one vertex.}
By (III) we have $b_i\le A=1.32$, since $1+(d-1)/(dH)$ decreases for $d\ge11$ by $H_{d+1}=H_d+1/(d+1)$. In particular $a_i\le A$. Take $\sigma=2Ah$, which is allowed by the off-diagonal bound in (IV), since $-(L^2)_{ij}\le(a_i+a_j)c_{ij}$ for $i\ne j$. Write $K_i=p\trans g_{\{i\}}$ and $S_i=K_i+\sigma$. The time to hit $i$ is at most the time to cover, so $S_i\le H(1+2A/d)\le5H/4$. The energy pairing of $e_i$ with $g_{\{i\}}$ gives $(1-p_i)^2\le a_iK_i$. By (IV) and $p_i\le1/2$ we have $p_i\le hAa_i$, so $1\le a_iS_i$.

\paragraph{Testing a small probability.}
The last-discovery bound in the previous subsection gives
\[
 ha_i\le h(a_i-(Lp)_i)+\sigma p_i\le S_i p_i(1-\log p_i),
\]
where the first inequality follows from $(Lp)_i\le a_i p_i$. Put $v=h/(4H^3)$. We have $H\ge3$ and $\gamma\ge4H/5$, so $1/(5dH^2)\le v\le1$. The bound $\log(d+1)+1/2\le H$ holds at $d=11$ and follows by induction using $\log(1+t)\le t$. Also $\log H\le H/3+.1$ by the tangent at 3. Thus
\[
 1-\log v\le 1+\log5+\log d+2\log H\le5H/2 .
\]
The function $p\mapsto p(1-\log p)$ increases on $(0,1]$. If $p_i<v$, we get
$h\le S_i^2 v(1-\log v)\le(125/128)h$, a contradiction.

\paragraph{From probabilities to the squared Laplacian.}
The off-diagonal inequality in (IV) and the zero row sums of $L^2$ give
\[
 h\|Lx\|^2=\tfrac12\sum_{ij}-h(L^2)_{ij}(x_i-x_j)^2
 \ge \sum_i p_i(x_i-p\trans x)^2\ge v\|x\|^2
\]
for a contrast $x$. Finally $a_i\le db_i/(d+1)$ by Cauchy--Schwarz on the $d$ edge weights at $i$. Bounding $(x_i-x_j)^2$ by $2x_i^2+2x_j^2$ gives $\|Lx\|^2\le2A^2\|x\|^2$, proving~\eqref{eq:coarsemin}.
%
%
% From omission.tex
\subsection{Comparing the two completion times directly}\label{sec:omit}
We now prove the coarse thinning inequality of Appendix~G.3 by comparing the two endpoints of the thinning procedure. This gives a finite proof of the estimate used in Appendix~M.1. We still need the refined estimate in Appendix~G.3 for the finite ranges.

Keep the shift $\sigma$ from the last-discovery bound and the notation $S_A=\sigma+p\trans g_A$. Fix a vertex $i$, and put
\[
 R_{jk}=S_{\{j\}}-g_{\{j\}}(k),\qquad S=S_{\{i\}},\qquad q_j=R_{ij}/S.
\]
Thus $q_i=1$ and $0\le q_j\le1$ by the minimum principle applied to the shifted system. Let $F$ be any set of labels with $q_j\le\eta<1$ on $F$. For a function $Z$ of nonempty subsets define
\[
 {\cal C}_F(Z)=\sum_{\varnothing\ne A\subseteq F}(-1)^{|A|+1} Z_A .
\]
When $1/Z_A$ is the rate of hitting $A$ in a Poisson model, this is the mean time to complete $F$. Throughout this subsection $B=A\cup\{i\}$ for $A\subseteq F$. The reciprocal rates before and after removing draws hitting $i$ are
\[
 X_A=S_A,\qquad
 Y_A=\frac1{1/S_B-1/S}=\frac{S_B}{1-S_B/S}\qquad(A\ne\varnothing).
\]
Our goal is
\begin{equation}\label{eq:finiteomit}
 (1-\eta)^2{\cal C}_F(Y)\le {\cal C}_F(X)\le \gamma+\sigma .
\end{equation}
The second inequality follows by adding labels one at a time. Adding $j$ contributes the nonnegative quantity $\mathcal A_F X(\{j\})$. For all labels the mean is $\gamma+\sigma$ by the definition of $\gamma$.

\paragraph{The two entrance laws.}
In addition to $u_A=p-Lg_A$ define
\[
 v_A(j)=\frac{(1-q_j)u_B(j)}{1-S_B/S}.
\]
Indeed $R u_A=S_A\mathbf 1-g_A$ by the equations for the two potentials. This implies $q\trans u_B=S_B/S$. The denominator is positive since $g_B\le g_{\{i\}}$, with strict inequality on $A$ by the positivity of $p$. Thus $v_A$ sums to one and is supported on $A$.

For $j\in F$, consider alternating sums at any base containing $j$, with differencing set contained in $F$. As in O.5 these are nonnegative for $u_A(j)$, $u_B(j)$ and $S_B$. The same follows for $1/(1-S_B/S)$ by expanding the geometric series and using closure under products and limits. Consequently the alternating sums are nonnegative for $X_A$, $Y_A$, $v_A(j)$ and their products with $u_A(j)$. In particular $\mathcal C_F(u_{\cdot}(j)Y_{\cdot})\ge0$, by restricting the sum to sets containing $j$. The same argument applies to $v_{\cdot}(j)X_{\cdot}$.

\paragraph{A mixed term.}
Write $N_{jk}=\mathcal C_F(u_{\cdot}(j)v_{\cdot}(k))$, indexed by $F$. Its row and column sums are nonnegative because they equal $\mathcal C_F(u_{\cdot}(j))$ and $\mathcal C_F(v_{\cdot}(k))$. Also $N_{jk}\le0$ for $j\ne k$ by restricting the sum to sets containing both labels. The following comparison works even when $N$ is asymmetric. Put $b(x)=x/(1-x)$, $l(x)=-\log(1-x)-x$ and $r(x)=b(x)+\log(1-x)$ for $0\le x<1$. Then
\[
 x b(y)\le l(x)+r(y)
\]
with equality at $x=y$, by $\log z\le z-1$ applied to $z=(1-x)/(1-y)$. Taking $x=0$ or $y=0$ also shows $l,r\ge0$. Since the off-diagonal entries are nonpositive,
\[
 \sum_{j,k\in F} N_{jk}q_j b(q_k)
 \ge \sum_{j,k\in F}N_{jk}(l(q_j)+r(q_k))\ge0 .
\]

\paragraph{The comparison.}
Write $a_A=\sum_j q_j u_A(j)$ and $b_A=\sum_{j\in F}b(q_j)v_A(j)$. We have
\[
 S_B=X_A-u_B(i)g_A(i),\quad S a_A=X_A-g_A(i),
 \qquad b_A=\frac{S_B/S-u_B(i)}{1-S_B/S}.
\]
The first formula follows by pairing $g_A$ with $Lg_B$ and $g_B$ with $Lg_A$ and using symmetry. The second and third follow from the entrance laws above. Substitution gives the exact identity
\[
 (1-a_A)Y_A=(1+b_A)X_A-Sa_A b_A.
\]
Apply $\mathcal C_F$. The last term has nonpositive contribution by the mixed comparison. Moreover $\mathcal C_F(aY)\le\eta\mathcal C_F(Y)$ by summing the bounds for $u_A(j)Y_A$, and $\mathcal C_F(bX)\le \eta\mathcal C_F(X)/(1-\eta)$ by the corresponding argument for $v_A(j)X_A$. This proves~\eqref{eq:finiteomit}.

\subsection{A finite proof of the coarse cap in Appendix M}\label{sec:finitecap}
Take $F=\{j:q_j\le\eta\}$, where $0\le\eta<1$. We will prove
\begin{equation}\label{eq:finitecap}
 \exp\left(-\frac{\sigma+\gamma}{S(1-\eta)^2}\right)\eta S\le\sigma.
\end{equation}
Set $r=1/S$ and $\lambda_A=1/S_{A\cup\{i\}}-r$ for all $A\subseteq F$, so $\lambda_\varnothing=0$. Define
\[
 \begin{aligned}
 C(t)&=1-\mathcal C_F(e^{-t\lambda}),&
 M(t)&=\mathcal C_F(e^{-t\lambda}/\lambda),\\
 J(t)&=e^{-tr}-\mathcal C_F(e^{-t(\lambda+r)}r/(\lambda+r)),&
 m&=M(0)=\mathcal C_F(Y).
 \end{aligned}
\]
The functions in $\mathcal C_F$ act entrywise at nonempty $A$. Here $M(t)$ is a scalar. We have $m\ge0$ and $C(t)\ge0$ for $t\ge0$. Indeed $C(t)$ is $e^{tr}$ times the alternating sum at $\{i\}$ of $\exp(-t/S_A)$ with differencing set $F$. Also
\[
 J(t)+re^{-tr}M(t)-e^{-tr}
   =r^2e^{-tr}\mathcal C_F\left(\frac{e^{-t\lambda}}{\lambda(\lambda+r)}\right)\ge0
\]
by closure under products. For the last sign, build $F$ one label at a time as in Section~\ref{sec:omit}. We have $J'(t)=-re^{-tr}C(t)$ and $M'(t)=C(t)-1$. Hence $J(t)+re^{-mr}(t+M(t))$ decreases between 0 and $m$, giving
\[
 J(0)\ge J(m)+re^{-mr}M(m)\ge e^{-mr}.
\]
This is the Jensen step of Appendix~M.1 in finite form.

On the other hand, $J(0)=\mathcal A_F S_{\cdot}(\{i\})/S$. Using $S_B/S=q\trans u_B$ gives
\[
 J(0)\le \mathcal A_F u_{\cdot}(i)(\{i\})\le\sum_{j\notin F}p_j .
\]
For the first inequality each $j\in F$ contributes $-q_j\mathcal C_F(u_{B}(j))\le0$, where $B=A\cup\{i\}$. For the second, the last law on $F\cup\{i\}$ assigns to each $j\in F$ at least its full-set mass $p_j$ by monotonicity of the alternating sums. The last law on any nonempty set $T$ has entries $\mathcal C_T(u_{\cdot}(j))$ and sums to one. Finally $S\sum_j p_jq_j=\sigma$. Together with~\eqref{eq:finiteomit} these comparisons give~\eqref{eq:finitecap}.

\paragraph{Numerical bounds for the whole range.}
Suppose $H=H_d\ge9$ and take $h=\gamma/d$, $A=10/9$, $\sigma=2Ah$. By (III) $b_i\le A$. We have $d\ge64$ and $H\le\log d+.59$ by comparison at 64 and induction. Since $e^{8.41}>4445$, this gives $d\ge4445 e^{H-9}$ and $\sigma e^{(H-9)/2}\le.0045$ by $1+x\le e^x$. With $\eta=.11$,
\[
 \frac{\sigma+\gamma}{2.75(1-\eta)^2}\le (H-9)/2+4.15,
 \qquad .0045e^{4.15}<.0045\cdot65<2.75\eta .
\]
Thus~\eqref{eq:finitecap} forces $S<2.75$ for every $i$.

For any $S\le U\le2.75$ put $v=h/(1.33HU^2)$. We still have $1\le a_iS$, so $U\ge .9$. Also $v\ge1/(11d)$ since $\gamma>H-1/d$. Thus $1-\log v\le1+\log11+\log d<1.33H$ by $\log11<2.4$ and $\log d\le H-.5$. As in Section~\ref{sec:globalspectral}, this implies $p_i\ge v$. In particular on contrasts we have
$\|Lx\|^2\ge\|x\|^2/(1.33H\cdot2.75^2)$.
%
%
% From sharpcap.tex
\subsection{A bound on sums over a row}\label{sec:rowbudget}
We give an alternative proof of the budget in Appendix~M.2. We keep $p$ for the common law. The quantities called $p_j$ in Appendix~M are denoted by $q_j$ here. We will not need to estimate each entry of the inverse separately.

Let $H\ge9$ and take $h,\sigma$ as above. Put $z=p/h$ and suppose $r\le z_j\le b$ for all $j$, where $r>0$. Put $\beta=hnrb$. We claim that for any subset $F$ of vertices,
\begin{equation}\label{eq:rowsubset}
 \sum_{j\in F}\big(p\trans g_{\{i\}}-g_{\{i\}}(j)\big)
 \le \frac1{\sqrt r}+|F|\frac{hb}{\sqrt\beta}.
\end{equation}
By (IV), $L^2+zp\trans$ has nonpositive entries off the diagonal. Its row sums are $z$. Consequently, for $x\ge0$,
\[
 D_x=L^2+zp\trans+xI=L'+\operatorname{diag}(z+x\one)
\]
for a Laplacian $L'$ with nonnegative conductances. The equation $D_xv=f$ has a unique solution, nonnegative whenever $f$ is nonnegative, by the minimum principle.

Take $v$ for $f=\one$. We have $v_j\le1/(x+r)$ by comparison with the constant column. Also
\[
 \sum_j v_j\le\sum_j\frac{1}{x+z_j}.
\]
Indeed, sum $2v_j-(x+z_j)v_j^2\le1/(x+z_j)$ and use $v\trans L'v\ge0$. Summing the equations for $v$ now gives
\[
 p\trans v=h\Big(n-x\sum_j v_j\Big)\ge h\sum_j\frac{z_j}{x+z_j}
 \ge\frac{x+\beta}{(x+r)(x+b)} .
\]
For the last inequality multiply through in the $j$th term and use $x(z_j-r)(b-z_j)\ge0$.

Let $W$ be the solution of $(L^2+xI)W=e_i-p$ with zero sum. Set $y=-p\trans W$ and $U=W+y\one$. Then $D_x U=e_i-p+xy\one$. Pairing with $v$ gives $y p\trans v=h(v_i-p\trans v)$, so $y\le hb/(x+\beta)$. Comparing $U$ with $D_x^{-1}e_i+(hb/(x+\beta))\one$ gives
\[
 \sum_{j\in F}U_j\le v_i+|F|\frac{hb}{x+\beta}
 \le \frac1{x+r}+|F|\frac{hb}{x+\beta}.
\]
Here symmetry gives $\one\trans D_x^{-1}e_i=v_i$ and all entries of $D_x^{-1}e_i$ are nonnegative.

Put $x=s^2$ and integrate with respect to $ds/\pi$ over the real line. To identify the left side, decompose $-g_{\{i\}}$ into eigenvectors of $L$. Its Laplacian is $e_i-p$. A component $v'$ of positive eigenvalue $\lambda$ contributes $\lambda v'/(s^2+\lambda^2)$ to $W$, whose integral is $v'$. The constant component cancels when we subtract the $p$-average. Integrating the right side proves~\eqref{eq:rowsubset}.

Choose $i$ maximizing $S=\sigma+p\trans g_{\{i\}}$, and suppose $S\ge1.16$. Take $r=1/(1.33HS^2)$ and $b=.66$ as in Appendix~M.1. In fact $hn\ge H$, since $\gamma>H-1/d$ and $\gamma>1$. Thus $b/\sqrt\beta\le S$ and $\sigma+hb/\sqrt\beta\le.006S$, using $h\le.002025$. Write $q_j=1-g_{\{i\}}(j)/S$. Applying~\eqref{eq:rowsubset} to $X\cup\{i\}$ gives
\begin{equation}\label{eq:rowbudget}
 \sum_{j\in X}(q_j-.006)\le B(H)=\sqrt{1.33H}-1+.006
 \qquad(i\notin X).
\end{equation}

\subsection{The product comparison by finite differences}\label{sec:finiteproduct}
For a threshold $\eta<1$, partition the vertices other than $i$ into $F$ with $q_j\le\eta$ and $X$ with $q_j>\eta$. For $A\subseteq V$ put $T=A\cup\{i\}$ and define
\[
 v(A)=S u_T(i)/S_T,\qquad d(A)=S/S_T-1,\qquad f_t(A)=e^{-t d(A)} .
\]
We use $v$ for the probability of missing $A$ in the prefix before $i$, and $f_t$ for the probability of missing $A$ in the draws avoiding $i$ up to time $St$. All that follows can be verified from these formulas. For a function $f$ of sets abbreviate $[f]_Y=\mathcal A_Y f(\varnothing)$. Write
\[
 D(t)=[f_t]_F,\qquad E(t)=[v f_t]_{X\cup F}.
\]
We show that for $t>0$,
\begin{equation}\label{eq:finiteprod}
 E(t)\ge D(t)\exp\left(\sum_{j\in X}\frac{\log(1-e^{-t(1-q_j)/(1+q_j)})}{1+q_j}\right).
\end{equation}

Call a function positive under differencing on $Y$ if all its alternating differences in subsets of $Y$, starting at any base, are nonnegative. For $r,f$ with this property, $[rf]_Y\ge r(\varnothing)[f]_Y$. This follows by induction from $\Delta_j(rf)=r\Delta_j f+(\Delta_j r)f^j$, where $f^j(A)=f(A\cup\{j\})$ and $\Delta_j f=f-f^j$. The second term has nonnegative alternating sum over the remaining indices. By the killed inverse argument in O.13, $v$ and $f_t$ are positive under differencing for $t\ge0$. Moreover for $j\notin Y$ we can factor $f_t=k f_t^j$, where $k$ is positive under differencing on $Y$. Indeed $k=\exp(t(d^j-d))$, and
\[
 d^j-d=(S/\sigma)\Delta_j\big(p\trans g_{A\cup\{i\}}/S_{A\cup\{i\}}\big).
\]
This gives $[r\Delta_j f_t]_Y\ge(1-f_t(\{j\}))[rf_t]_Y$ by applying the product inequality to $k$ and $rf_t^j$.

Here is a version of the prefix averaging step that keeps track of an arbitrary tangent to the exponential. Write $c_j=1-f_t(\{j\})$ for $j\in X$. For any real $s$ and any $r$ positive under differencing on $X\cup F$,
\[
 [rf_t]_{X\cup F}\ge e^s D(t)\left((1-s)r(\varnothing)+\sum_{j\in X}r(\{j\})\log c_j\right).
\]
For $X=\varnothing$ use the product inequality and $e^s(1-s)\le1$. For $j\in X$ write $Y=(X\setminus\{j\})\cup F$. Expand $\Delta_j(r f_t)$ as $(\Delta_j r) f_t+r^j\Delta_j f_t$. The second term contributes at least $c_j[r^j f_t]_Y$. Apply induction at $s$ to $\Delta_j r$ and at $s-\log c_j$ to $r^j$. The terms combine to give the displayed inequality.

Finally take $r=v$, so $r(\varnothing)=1$, and $s=\sum_{j\in X}v(\{j\})\log c_j$. For $q=q_j$ put $u=v(\{j\})$, $w=S u_{\{i,j\}}(j)/S_{\{i,j\}}$ and $R=S_{\{j\}}$. The two entrance equations give $u+qw=1$ and $qu+(R/S)w=1$. Since $R\le S$ and $w\ge0$, we have $w\ge1/(1+q)$, $u\le1/(1+q)$ and $d(\{j\})=u+w-1\ge(1-q)/(1+q)$. This proves~\eqref{eq:finiteprod}.

\subsection{Two time thresholds for the sharper cap}\label{sec:sharpcap}
We now prove $S<1.16$. The numerical choices here differ slightly from those of Appendix~M.2. They let us use a step function as a lower bound for the product in~\eqref{eq:finiteprod}.

Write $G(t)=(1+t)e^{-t}$, $g(t)=te^{-t}$, so $G'=-g$. To distinguish this scalar $g$ from a hitting potential, the latter always carries a set subscript. For a varying subset $A$ put $T=A\cup\{i\}$ as before. Consider the functions
\[
 A_*(t)=\left[\frac{u_T(i)S_T}{S}G(tS/S_T)\right]_{X\cup F},
 \qquad B_*(t)=\mathcal C_F(f_t/d).
\]
Only nonempty subsets occur in $\mathcal C_F$ and their rates $d(A)$ are positive. Both functions tend to zero at infinity. Direct differentiation gives
\[
 A_*'(t)=-g(t)E(t),\qquad B_*'(t)=D(t)-1.
\]
Here $0\le D(t)\le1$ and $E(t)\ge0$ for $t\ge0$. Also $D$ increases by the product inequality and $f_{t+s}=f_tf_s$. By Section~\ref{sec:omit}, $B_*(0)\le(\gamma+\sigma)/(S(1-\eta)^2)$. The value $S A_*(0)$ is the moment $g_i$ in Appendix~M.1.

Suppose $1\le y\le w\le Z$, $B_*(0)\le Z$ and $0\le c\le C$. Assume $E(t)\ge cD(t)$ from $y$ onwards and $E(t)\ge C D(t)$ from $w$ onwards. We claim that $A_*(0)\ge C G(Z)$ provided
\begin{equation}\label{eq:twosteps}
 c g(w)\ge Cg(Z),\qquad c G(y)\ge C(G(Z)+Z g(Z)).
\end{equation}
Put $k=Cg(Z)$. Beyond $Z$, the function $A_*+kB_*-CG$ has derivative at most $(Cg-k)(1-D)\le0$. Thus $A_*(Z)+k B_*(Z)\ge C G(Z)$. Between $y$ and $Z$ consider
\[
 A_*(t)+k(t+B_*(t))-D(y)(cG(t)+kt).
\]
Its derivative is nonpositive. Up to $w$ the derivative is at most $(k-cg(t))(D(t)-D(y))$. From $w$ to $Z$ it is at most $(k-Cg(t))(D(t)-D(y))$. Finally, $A_*(0)\ge A_*(y)$ and $y+B_*(y)\le B_*(0)+yD(y)$ by integrating the derivatives from 0 to $y$. Combining these inequalities gives
\[
 A_*(0)\ge CG(Z)+k(Z-B_*(0))+D(y)\big(c(G(y)-G(Z))-kZ\big)\ge CG(Z),
\]
as claimed.

\paragraph{Checking the three intervals.}
Take $L_0\le S\le U$, $y=\alpha H$, $w=\omega H$, $Z=\delta H$, $c=e^{-a}$ and $C=e^{-b'}$ in the following table.
\[
\begin{array}{c|c|c|c|c|c|c|c}
 L_0&U&\eta&\alpha&\omega&\delta&a&b'\\ \hline
 1.16&1.30&.031&.573&.844&.919&.76&.192\\
 1.30&1.5 &.030&.56 &.78 &.83 &.88&.88\\
 1.5 &2.75&.035&.444&.68 &.718&2.187&2.018
\end{array}
\]
At $H=9$ the table satisfies $9+.0045\le ZL_0(1-\eta)^2$ and~\eqref{eq:twosteps}. For $q\in\{\eta,1-.775/U\}$ and $(t,r)\in\{(y,a),(w,b')\}$ it satisfies
\[
 2.47\le r(q-.006)(1+q)\left(\exp(t(1-q)/(1+q))-1\right).
\]
This suffices for the two product bounds by~\eqref{eq:rowbudget} and Appendix~D.1, because $q_j\le1-.775/U$ off $i$ by the resistance bound. For $H\ge9$ use $B(H)\le2.47H/9$, which follows by squaring $\sqrt{1.33H}\le1.73+.1923H$, and convexity of the exponential. The first comparison in~\eqref{eq:twosteps} persists by $\delta\ge\omega$. For the second, use $\exp((\delta-\alpha)(H-9))\ge (H/9)^2$ since $\delta-\alpha\ge2/9$.

Finally each row gives $1.115\cdot.002025\exp(9\delta+b')<L_0(1+9\delta)$. This implies $1.115h<L_0 C G(Z)$ throughout the range. Indeed $h\le.002025(H/9)e^{9-H}$, and $(1+9\delta)(1-\delta)\ge1/9$ gives $(1+9\delta)H/9\le(1+\delta H)e^{(1-\delta)(H-9)}$. The numerical comparisons are proved in \texttt{BandCheck.lean}. For an exponential of $x\in[0,16]$ the lower estimate uses the Taylor polynomial through degree five at $x/16$, raised to the sixteenth power. The upper estimate adds $7(x/16)^6/(720\cdot6)$ before taking that power. Thus $g_i>1.115h$, contradicting Appendix~M.1.

With $S<1.16$, the same argument as at the end of Section~\ref{sec:finitecap} gives $p_j\ge h/(1.14HS^2)$ for every $j$, using $h/(1.14HS^2)\ge1/(2d)$. Therefore $\|x\|^2\le (1.25\sqrt H)^2\|Lx\|^2$ on the space of contrasts.
%
%
% From finiteprice.tex
\subsection{Two estimates on the inverse Laplacian}\label{sec:finitegreen}
Keep the notation $D_x,v,z$ of Section~\ref{sec:rowbudget}. For the rest of this subsection set $r=1/(1.24^2 H)$ and $b=.66$, which are valid bounds by Section~\ref{sec:sharpcap}. Here $M$ is the inverse of $L$ on contrasts, with zero row sums. We first estimate $M$ from below.

Let $W$ solve $(L^2+xI)W=e_i-\one/n$ with zero sum and write $t=p\trans W$. Then
\[
 D_x W=e_i-\one/n+tz,\qquad t z\trans v=\bar v-v_i,\qquad
 z\trans v=n-x\sum_j v_j,
\]
where $\bar v$ is the arithmetic mean. As $xv_i\le1$, we have $nt\ge-v_i$. Since $D_x^{-1}z=\one-xv$, positivity gives $W_j\ge t-(1/n+xt)v_j$. Write $R=1/(x+r)$ and use $v_i,v_j\le R$ to get
\[
 -nW_j\le v_j+(1-xv_j)v_i\le R+rR^2.
\]
Take $r'=1/(1.25^2H)$. To reuse the same integral as before, majorize the last expression by
\[
 \frac1{x+r}+\frac r{r-r'}\left(\frac1{x+r'}-\frac1{x+r}\right).
\]
Integrating as in Section~\ref{sec:rowbudget} yields
\[
 -nM_{ij}\le\left(1.24+\frac{1.25^2}{1.24+1.25}\right)\sqrt H\le T,
 \qquad T=1.875\sqrt H .
\]
The comparison with the constant $1/(x+b)$ gives $v_i\ge1/(x+b)$. Also $(1/n+xt)p\trans v=h(1-xv_i)$. Using the lower bound on $p\trans v$ from Section~\ref{sec:rowbudget} gives $t-W_j\le hb/(x+hnrb)$. Integrating gives $p\trans M e_i-M_{ij}\le hb/\sqrt{hnrb}$. For the right side $e_i-p$ instead of $e_i-\one/n$, we have $t p\trans v=h(p\trans v-v_i)$, so $t\le hb/(x+b)$ by $xp\trans v\le1$. This gives $\bar g_{\{i\}}-p\trans g_{\{i\}}\le h\sqrt b$. Since $M_{ii}=p\trans M e_i+\bar g_{\{i\}}$, we conclude that
\[
 M_{ii}-M_{ij}\le p\trans g_{\{i\}}+h\left(\sqrt b+\frac b{\sqrt{hnrb}}\right)\le1.16 .
\]
Averaging over $j$ gives $M_{ii}\le1.16$. For the subsequent estimate it suffices to use $T\le.00127(d-1)$, by $d\ge4445e^{H-9}$.

\subsection{Paying for discoveries using finite sums}\label{sec:finiteprice}
Here is a way to formalize the payment in Appendix~M.3 without stopping times. Recall the entrance vector $u_A$ in O.4. For each vertex $i$ use the conductance row $(c_{ij})_j$ as the source in place of $p$. Its mass is the degree $a_i$. Denote the resulting entrance weight of $j$ by $C_A(i,j)$ and set
\[
 B_A(i,j)=\mathcal A_{V\setminus A}C_{\cdot}(i,j)(A).
\]
On $A\times A$ these matrices are symmetric. Indeed for $i,j\in A$, $C_A(i,j)$ is $c_{ij}$ plus the pairing of the $j$th conductance row with the potential of the $i$th row grounded on $A$. Reciprocity applies to this pairing. For $j\in A$, the weight $B_A(i,j)$ is nonnegative by the alternating sum argument. For $j\notin A$, $B_A(i,j)=-B_{A\cup\{j\}}(i,j)$, since $C_A(i,j)=0$ whenever $j\notin A$.

Fix a nonempty forbidden set $F$. A discovery of $j$ with unseen exterior set $A\setminus F$ just before discovery is assigned mass $B_A(i,j)$ for start $i\in F$ and $j\in A\setminus F$. For any $Y_A$ harmonic off $A$, grounding gives
\[
 \sum_j C_{A'}(i,j)Y_A(j)=\sum_j c_{ij}Y_A(j)\qquad(A'\supseteq A).
\]
Indeed the potential grounded on $A'$ pairs to zero with $LY_A$. Taking alternating differences gives
\[
 \sum_j B_A(i,j)Y_A(j)=\mathbf1_{\{A=V\}}\sum_j c_{ij}Y_A(j).
\]
Sum over $A\supseteq F$. The terms for $j\notin F$ pair into $B_A(i,j)(Y_A(j)-Y_{A\setminus\{j\}}(j))$ for $j\in A\setminus F$. If $Y_A$ is nonnegative on $F$, we can drop the remaining terms. Thus the sum of rewards is bounded by the initial payment as soon as these differences cover the individual rewards.

\paragraph{The choice of potential.}
Let $Z=M+(T/n)\one\one\trans$. For the column $w$ in Appendix~K.2 one can take the entrance law on $F$ from a uniform start. If $g_F^0$ is the potential for this uniform source, then $Zw=(T/n+\bar g_F^0)\one-g_F^0$. In particular $Zw$ is constant on $F$ and maximal there. Write $b_*$ for this maximum. Use $Y_F=0$ and, for $D=A\setminus F$ nonempty, use
\[
 Y_A=f_{|D|}(b_*\one+Zp_D-Zw),
\]
where $p_D$ is uniform on $D$. This is harmonic off $A$ because $LZ=\Pi$. The initial payment is at most $f_{n-|F|}(1+|F|(10/9)T/(n-|F|))$. For $|F|\le2$ this is at most $1.003 f_{n-|F|}$.

\paragraph{A quadratic estimate for the drop.}
There is a direct proof of the second bound in Appendix~J.4, equation (6). Write $\lambda=.9$ and $E(v)=v\trans L v$. For any contrast $v$, probability column $q$ and real $a$, set $w'=Mq-\lambda q/2$. Add the two inequalities
\[
 E(v-aw'/2)\ge0,\qquad \lambda\|Lv-aq/4\|^2\ge0.
\]
Using $\lambda E(q)\le\|q\|^2$ gives
\[
 a q\trans v\le E(v)+\lambda\|Lv\|^2+
 \tfrac{a^2}4\left(q\trans Mq+\lambda/n-(\lambda/2)\|q\|^2\right).
\]
Take $v=(M-\lambda\Pi)e_i$. Then $E(v)+\lambda\|Lv\|^2\le v_i$ by expansion and $\lambda(L^2)_{ii}\le a_i$. This proves the claimed bound by the averaging step of J.4. The first bound at $\theta=0$ follows separately from $\|v\|^2\le1.25\sqrt H E(v)$ by completing a square. These estimates give the drop conditions of M.3. For the price sequences in M.4, the formal proof uses the larger singleton reward $2/(k(k+1))$ for $k\ge3$. At $k=2$ it uses $(1+1/\varepsilon)/5$ as before. In the pair calculation \texttt{PairChecks.lean} verifies all steps from $3$ to $79$ by exact rational arithmetic and \texttt{PairTail.lean} handles the entire tail starting at $80$. The two final estimates in Lean are
\[
 2m Q(\{i\})\le1,\qquad mQ(\{i,j\})\le H/d\quad(i\ne j),\qquad m=1.25\sqrt H.
\]
Weak inequalities suffice here because we are excluding a strict violation.
%
%
% From finiteloss.tex
\subsection{From excursion rewards to the cover time}\label{sec:finiteloss}
We finish the argument for $H\ge9$ using finite differences. This also explains how we checked the counting in J.3. We write $p$ for the common law, $p_A$ for the uniform law on a nonempty target $A$, $y=Mp$ and $Z=M-\Pi$.

\paragraph{Signed moments.}
For a set $D$ of $k$ vertices and a function $f$ of its subsets let
$[f]_D=\sum_{J\subseteq D}(-1)^{|J|}f(J)$.
For $s>0$ put $r_s(J)=1/(s+|J|)$. We need the following four values
\[
\begin{aligned} [r_1]_D&=\frac1{k+1},\qquad [r_1^2]_D&=\frac{H_{k+1}}{k+1},\\
 [r_2]_D&=a_k,\qquad [r_2^2]_D&=b_k.\end{aligned}
\qquad\begin{aligned}a_k&=\frac1{(k+1)(k+2)},\\ b_k&=a_k(H_{k+2}-1).\end{aligned}
\]
Indeed, if $(s+|J|)f(J)=g(J)$ then
\[
 (s+k)[f]_D=[g]_D+\sum_{\ell\in D}[f]_{D\setminus\{\ell\}}.
\]
To see this, count each term once for every absent vertex. The four formulas now follow by induction, first with $g=1$ and then with $g=r_s$.
Write $\sigma_A=(-1)^{|A|+1}$. Summing over nonempty targets, we obtain
\[
 \sum_A\sigma_A p_A(i)=1/n,\qquad
 \sum_A \sigma_A p_A(i)p_A(j)=
 \frac{H_d}d\,\mathbf 1_{\{i=j\}}-\frac{H_n-1}{dn}.
\]
For the first identity fix $i$ and use $r_1$ on the other vertices. For the second, the diagonal uses $r_1^2$ and the remaining entries use $-r_2^2$ on the $n-2$ other vertices.

\paragraph{Boundary energy.}
Let $g_A$ be the grounded potential from O.1. Set $B_A=M(p-p_A)$ and $f=B_A-g_A$. Since $Lf$ vanishes outside $A$, we have $g_A\trans Lf=0$. Consequently
\[
 p\trans g_A=p\trans Mp+p_A\trans Mp_A-2p_A\trans y-f\trans Lf.
\]
With $C_A(i,j)$ from O.21, the first-step equations give
$\sum_j C_A(i,j)f_j=\sum_j c_{ij}f_j$, and likewise for the constant one. Also $C_A(i,j)=0$ for $j\notin A$. By symmetry on $A$,
\[
 2 f\trans Lf=\sum_{i,j\in A} C_A(i,j)(B_A(i)-B_A(j))^2.
\]
The signed moments and the zero row sums of $M$ give $p\trans Mp+(H_d/d)\operatorname{tr}M$ from the first three terms. For the remaining term fix $i\ne j$ and set $F=\{i,j\}$. With the notation for alternating sums from O.2, we use
\[
 \mathcal A_X(hv)(F)=\sum_{D\subseteq X}
 \mathcal A_{X\setminus D}h(F\cup D)\,\mathcal A_D v(F).
\]
This follows by induction on $|X|$, splitting subsets according to one vertex and expanding both differences. Apply it with $X=V\setminus F$, $h(A)=C_A(i,j)$ and $v(A)=(B_A(i)-B_A(j))^2$. The first factor is the nonnegative weight from O.21 at $T=F\cup D$. The second is exactly (3) in J.3, with $X_\ell=Z_{i\ell}-Z_{j\ell}$, $Y=y_i-y_j$ and $Z_0=M_{ii}-M_{jj}$. The minus sign of the boundary energy cancels $\sigma_F=-1$.

\paragraph{A bound for each missed set.}
If $D$ is empty the second factor is a square. Otherwise write $X$ for the mean of the $X_\ell$ on $D$, and put $w_\ell=X_\ell-X$. For $W(J)=\sum_{\ell\in J}w_\ell$ and $[f]_D=c_k$ depending only on the size of the set, we have
\[
 [Wf]_D=(c_k-c_{k-1})\sum_{\ell\in D}w_\ell=0.
\]
Indeed each $\ell$ contributes the difference of the sums for $D$ and $D\setminus\{\ell\}$. Applying this twice gives
$[W^2r_2^2]_D=(b_{k-1}-b_{k-2})\sum_\ell w_\ell^2=-P_k\sum_\ell w_\ell^2$ for $k\ge2$.
For $k=1$ all centered terms vanish. With $z=Z_0-2X$, (3) is therefore
\[
 b_k z^2+2a_k z(X-Y)-P_k\sum_{\ell\in D} w_\ell^2 .
\]
For $k\ge2$ we have $b_k\ge a_k$ and $kP_k\ge2a_k$. The latter follows from
$(H_{k+1}-3/2)(k+2)\ge k-1$ by induction. Adding $kP_k X^2+2a_kY^2$ to the first two terms gives at least $a_k((z+X-Y)^2+(X+Y)^2)$. At $k=1$ use the two rewards from J.3 and complete the square as there.

\paragraph{Summing the charges.}
Use $(Z_{i\ell}-Z_{j\ell})^2\le2(Z_{i\ell}^2+Z_{j\ell}^2)$ and the same inequality for $Y$. By symmetry of the weights we may charge both endpoints equally. For a fixed start $i$ the first charge uses the forbidden set $\{i,\ell\}$ with $\ell\in D$. The other uses $\{i\}$. The number of vertices of $T$ outside the forbidden set is respectively $k$ and $k+1$. Grouping the two possible starts for each pair gives
\[
 p\trans Mp+\frac{H_d}{d}\operatorname{tr}M
 \le\gamma+2\sum_i y_i^2 Q(\{i\})+\sum_{i\ne\ell}Z_{i\ell}^2 Q(\{i,\ell\}),
\]
where the last sum is ordered. By O.21 and the energy estimate $\|v\|^2\le m v\trans Lv$ for contrasts, the two charges together are at most
\[
 p\trans Mp+\frac{H_d}d\sum_i (Ze_i)\trans L(Ze_i)
 =p\trans Mp+\frac{H_d}d(\operatorname{tr}M-d).
\]
Thus $\gamma\ge H_d$. Finally $H_{4550}\ge9$ follows by summing $\lfloor10^8/j\rfloor$ for $1\le j\le4550$ and comparing the resulting integer with $9\cdot10^8$.
%
%
% From morepaths.tex
\subsection{Path estimates on intervals of the excess trace}\label{sec:morepaths}
We can get a few more orders by changing the quadratic inequality as the trace varies. We give all parameters here so the small-order argument is independent of the larger templates of Appendix~I.

Keep $M,Z,\Pi,u,a,S_0,W_j,v_j$ from Section~\ref{sec:elevencert}. The first set of parameters specifies a cost $S$ and a quadratic form $B$. Each row has a name in the first column and all numerical entries in the other columns are in units of $1/1000$.
\[
\begin{array}{c|rrrrrrrr}
 &k_0&\alpha&\beta&b&c_1&c_2&c_3&c_4\\ \hline
12a&320&140&68&0&233&254&-24&4\\
12b&267&54&54&178&226&203&29&11\\
13a&210&87&45&104&202&224&-25&6\\
13b&222&43&43&202&215&196&8&7\\
14a&178&90&38&96&194&228&-31&4\\
14b&187&50&36&185&200&200&-8&5\\
14c&203&37&37&221&212&195&-7&3\\
15a&152&100&33&74&190&236&-37&2\\
15b&156&65&31&147&184&211&-30&4\\
15c&154&54&30&172&184&203&-24&4\\
15d&155&38&29&209&187&192&-14&4\\
15e&161&29&29&234&194&188&-2&4
\end{array}
\]
Put $s=1+k_0 u$, $l=(n/2-H_d)/(d-1)$ and use $b_T$ from Section~\ref{sec:highcert} with endpoint correction
\[
 \phi(i)=(s/2-l)M_{ii}+\sum_j Z_{ij}(c_1Z_{jj}-c_2Z_{ij})-c_3Z_{ii}^2-c_4u Z_{ii}.
\]
Define $b_j=\alpha+bW_j$ and $B=\sum_j b_j\|Zv_j\|^2$. The certificate for every path is
\begin{equation}\label{eq:splitmargin}
 S-s H_d-au+B-\beta u^2\ge0.
\end{equation}
For $12a$ we simply use $B=\alpha\|Z\|_F^2$. In every row substitute $Z_{ii}=-\sum_{j\ne i}Z_{ij}$ and $M=Z+\Pi$ into the left hand side. As in Section~\ref{sec:shortcert} it suffices to do this in one order. The constant and linear terms vanish. We give an integer algorithm to verify the quadratic part below.

\paragraph{The interval estimate.}
We again use a coefficient $\ell\ge0$ of the first cost. The inequality needed on every path is
\[
 B\le au+\beta u^2+\ell(S_0-H_d).
\]
For the rows in the next table take $\ell=0$ and use the small excess trace argument from Section~\ref{sec:elevencert}. With the indicated $c$ we have
\[
 B\le (\alpha+3b/4)\frac{u+2c}{2c-c^2}u\le au+\beta u^2.
\]
The second inequality after dividing by $u>0$ is affine, so it suffices to check both endpoints.
\[
\begin{array}{c|c|c}
 &\text{range of }u& c\\ \hline
12a &[0,.62]&.5\\
13a &[0,.20]&.36\\
14a &[0,.18]&.33\\
15a &[0,.14]&.30
\end{array}
\]
For the remaining ranges choose $K,p,q$ according to the next table. Here $P_r=(u+2r)/(2r-r^2)$ and $D_r=u+d-2r(d-1)+r^2d$. Both bounds $\|x\|^2\le P_r\,x\trans L x$ and $\|x\|^2\le D_r\,x\trans L x$ for contrasts follow from the energy argument in Sections~\ref{sec:shortcert} and~\ref{sec:elevencert}.
For $n=15$ we need to improve $P_r$ slightly. Keep both parameters in the energy estimate from Section~\ref{sec:shortcert}. For a contrast $x$ and real $t,r$,
\[
 (2r-r^2)\|x\|^2-2rt\,x\trans Lx
 \le \|x-tLx\|^2
 \le (\operatorname{tr}M-2td+t^2d)\,x\trans Lx .
\]
The first inequality is the nonnegativity of $\|(1-r)x-tLx\|^2$. Choosing $t=1-r/d$ gives $\|x\|^2\le J_r x\trans Lx$ for $0<r<2$, where
\[
 J_r=\frac{u+2r-r^2/d}{2r-r^2}.
\]
\[
\begin{array}{c|c|c|c|c}
 &\text{range of }u & K &p&q\\ \hline
12b &[.62,\infty)&u+1.91&.305&.962\\
13a &[.20,1.20]&P_{.5}&.322&.96\\
13b &[1.20,\infty)&D_{.917}&.292&.96\\
14a &[.18,.85]&P_{.46}&.324&.964\\
14b &[.85,1.75]&P_{.62}&.290&.955\\
14c &[1.75,\infty)&D_{.923}&.281&.967\\
15a &[.14,.69]&J_{.512}&.3295&.965\\
15b &[.69,1.15]&J_{.631}&.2985&.9592\\
15c &[1.15,1.50]&J_{.681}&.2886&.9598\\
15d &[1.50,3]&J_{.698}&.2739&.9575\\
15e &[3,\infty)&D_{.929}&.267&1.0835
\end{array}
\]
In the first row $D_{.91}\le u+1.91$. Set $\ell=b(K-2+q)$, nonnegative throughout each interval. Use $r_j$ and the rounded coefficient $c_j$ of Section~\ref{sec:elevencert}, calling the latter $e_j$ here to avoid confusion with the endpoint parameters. Its column argument gives
\[
 B\le[(K-2+q)\alpha+p^2/q](d+u)+\ell S_0+
   \sum_j(e_j-2K b_jr_j)+dKp^2 .
\]
Subtract $au+\beta u^2+\ell(S_0-H_d)$. On a bounded interval the result is convex in $u$, since $\alpha/(2r-r^2)\ge\beta$ for $K=P_r$ or $J_r$. On an unbounded interval it is affine since $\alpha=\beta$. Substitution gives nonpositive values at each finite endpoint and a negative slope on each unbounded interval. Combining the two costs as in Section~\ref{sec:elevencert} proves the assertion.

\paragraph{An integer certificate for the quadratic forms.}
Write the quadratic part of~\eqref{eq:splitmargin} in lexicographic order of the pairs $i<j$. Multiply its symmetric matrix by the least common multiple of the denominators of the entries. While this multiplier is smaller than $10^{17}$ multiply it by $100$. Let $A$ be the resulting integer matrix.

At each step let $a'$ be the first diagonal entry in the remaining matrix and let $b'=\lfloor\sqrt{a'}\rfloor-1$, $c'=\lfloor\sqrt{b'+1}\rfloor$. Check $b'>0$ and $a'-(b')^2-(c')^2-1\ge0$. Subtract this last nonnegative value from the first diagonal entry. For each of $k=b',c',1$ in this order form the column $v$ with $v_1=k$ and $v_j=\lfloor(A_{1j}+\lfloor k/2\rfloor)/k\rfloor$ for $j>1$. Replace $A$ by $A-vv\trans$ after each column. The first row and column now vanish and may be deleted. In each of the rows of the first table the procedure reaches the empty matrix, giving four nonnegative squares per variable.

To check the resulting identity in Lean, encode a linear combination of $m$ variables, including a constant variable, by its evaluations on $(B^i)_{0\le i<m}$ and $(B^{mi})_{0\le i<m}$ for a positive integer $B$. Here $B$ denotes a base, unrelated to the quadratic form above. For each product of linear forms multiply the first evaluation of one by the second of the other, then add the reverse product. After clearing denominators the exponents are $i+mj$, all distinct for ordered pairs. The checker bounds the sum of absolute coefficients by the triangle inequality and requires it to be strictly below $B$. A vanishing integer now forces every coefficient to vanish. Indeed the coefficient of lowest nonzero degree would be divisible by $B$. This checks the polynomial identity even with negative coefficients.
%
%
% From penultimate.tex
\subsection{Averaging the exact deletion formula}\label{sec:penultimate}
The following variant of the deletion argument keeps the exact cost of the last discovery. We include it because it may lead to a proof with fewer cases. The formal proof of the bound does not require this variant.

As in Section~O.6, put $a_i=\sum_j c_{ij}$ and $b_i=a_i+\sum_j c_{ij}^2/a_i$. Recall $d=n-1$ and the normalization $\sum_i a_i=d$. For $i\ne j$ put $R_{ij}=F_j(\{i,j\})$ using the flow of Section~\ref{sec:finiteorder}, and put $R_{ii}=0$. Thus $R_{ij}$ is the probability that the last two discoveries are $j$ followed by $i$. We will use the three nonnegative quantities
\[
 E_p=\sum_i\frac{(p_i-a_i/d)^2}{a_i},\qquad
 E_c=\sum_i\sum_{j\ne i}\frac{(c_{ij}-a_i/d)^2}{a_i},\qquad
 E_b=\sum_i\frac{(b_i-1)^2}{d-b_i}.
\]
All denominators are positive for a minimizing counterexample at $n\ge3$, since $d-b_i$ is the mass of its connected trace graph. Let $D$ be the mean cost between the penultimate discovery and the last one. We claim that at the first strict failure of the stronger inequality,
\begin{equation}\label{eq:aggregate}
 D+E_p+\frac{H_{d-1}}{d-1}(E_c+E_b)<1,\qquad
 D=\sum_{i,j}R_{ij}g_{\{i\}}(j).
\end{equation}

To see this directly, let $r_i$ denote the remainder in O.6 for vertex $i$. The finite differences there give $(Lr_i)_j=R_{ij}-p_i\mathbf1_{i=j}$. In particular $\sum_jR_{ij}=p_i$. Since $r_i(i)=g_{\{i\}}(i)=0$, pairing with $g_{\{i\}}$ and using symmetry gives $p\trans r_i=\sum_jR_{ij}g_{\{i\}}(j)$. The exact deletion formula and the bound at order $d$ give
\[
 \gamma\ge\frac{(d-1)H_{d-1}}{d-b_i}+\frac{p_i^2}{a_i}+p\trans r_i.
\]
Sum over $i$. The identity
\[
 \frac{d-1}{d-b_i}=1+\frac{1}{d-1}
 \left(b_i-1+\frac{(b_i-1)^2}{d-b_i}\right)
\]
keeps the quadratic remainder. Expanding the other two squares gives $\sum_i p_i^2/a_i=1/d+E_p$ and $\sum_i(b_i-1)=E_c$. Now use $\gamma<H_d=H_{d-1}+1/d$ to obtain~\eqref{eq:aggregate}.

For each pair one can also strengthen (IV). Write $T=\{i,j\}$ for distinct $i,j$ and $u_T=p-Lg_T$ as in Section~\ref{sec:finiteorder}. Then
\[
 R_{ji}u_T(j)+R_{ij}u_T(i)-R_{ji}R_{ij}
 \le -p_i p_j-(\gamma/d)(L^2)_{ij}.
\]
Indeed, restrict each of the two entrance probabilities $u_A(i),u_A(j)$ to $A\supseteq T$. Subtract $R_{ji}$ from the first and $R_{ij}$ from the second at $A=T$ only. The alternating differences remain nonnegative by the same reasoning as for the diagonal bound in O.5. Their product has nonnegative alternating difference as well. Expanding this last inequality gives the displayed formula by the matrix identity in (IV). The subtraction of $R_{ji}R_{ij}$ accounts for both orders witnessing the same adjacency.
%
%
% From trail.tex
\subsection{Two identities along an arbitrary deletion order}\label{sec:trail}
Here we derive the two identities of Appendix~I.3 directly from Section~\ref{sec:finiteorder}. This also gives a bound for the trace without choosing rational parameters separately at each order.

For a symmetric matrix $C$ with zero row sums and a nonempty set $T$ of size $k$ put
\[
 m_T(C)=k^{-2}\sum_{i,j\in T}C_{ij},\qquad
 R_T(C)=\sum_{i\in T}C_{ii}-k m_T(C).
\]
Set both quantities to zero on the empty set. When the path deletes $i$ write $\Delta f=f(T)-f(T\setminus\{i\})$. For $k\ge2$ set $v_k=(k e_i-\one_T)/\sqrt{k(k-1)}$, the unit contrast of Appendix~I.3. Expanding the quadratic form gives
\[
 \Delta R(C)=v_k\trans C v_k .
\]
This difference vanishes at the singleton. In particular these differences sum to $\operatorname{tr}C$. Write $S(w,C)=\sum_{k=2}^n w_k \Delta R(C)$ for a list of weights $w$.

Take the first ticket of Section~\ref{sec:shortcert}, meaning the cost rule $Y$ from Section~\ref{sec:finiteorder} with uniform $b_T$ and $\phi(i)=M_{ii}/2$. Write $W_k$ for the weights of Section~\ref{sec:shortcert} and $W_1=0$. Direct subtraction gives, including at the first deletion,
\[
 Y_T(i)-Y_{T\setminus\{i\}}(i)=W_k\Delta R(M)+\Delta m(M)/2 .
\]
The two endpoint values of $m(M)$ vanish. Hence the path costs $S(W,M)$, and one path has this cost at most $\gamma$. For any $0\le b\le1/d$, let $r_k=\sqrt{W_k-b}$ for $2\le k\le n$. Nonnegativity of the energy of $r_k Mv_k-t v_k$ gives
\[
 (W_k-b)\Delta R(M)\ge 2t r_k-t^2\Delta R(L).
\]
Sum on this path and use $\operatorname{tr}L=d$. Taking $t=\sum_k r_k/d$ yields
\[
 \gamma\ \ge\ b\operatorname{tr}M+
 \frac1d\left(\sum_{k=2}^n\sqrt{W_k-b}\right)^2 .
\]

\paragraph{The second identity.}
Let $\bar c_T$ be the average of $C_{ii}$ over $i\in T$. For a list $t$ of real numbers indexed from $3$ to $n$ set $t_1=t_2=0$ and $l=(d/n)t_n$. For $k\ge2$ and $i\in T$ put
\[
 z_T(i)= C_{ii}-\frac2k\sum_{j\in T} C_{ji}+m_T(C)-R_T(C)/k,
 \qquad b_T(i)=t_k z_T(i)-l(C_{ii}-\bar c_T)/(k-1).
\]
Extend $b_T$ by zero off $T$ and on singletons. Both terms have sum zero. For any matrix $U$ and fixed column $\phi$, use $Y_T=U b_T-\phi$ on proper nonempty sets, and zero otherwise. Call the resulting path cost $A(U,C,t,\phi)$. With $U=M$ the mean cost is zero, by the calculation in Section~\ref{sec:finiteorder} with the sum of $b_T$ changed to zero.

To compute the cost for $U=\Pi$, let $\phi_i=lC_{ii}$. Define $B_k=\sum_{j>k} t_j/j$ and $q_k=B_k-(k-2)t_k/k$, so that $q=hQ(t)$ in Appendix~I.3. We claim the path costs $-S(q,C)$. Indeed, take $D_T=l\bar c_T$ on nonempty proper sets and zero at the two ends. On a deletion from a proper set of size $k\ge2$ we have
\[
 z_T(i)=\frac{(k-1)\Delta R(C)-R_T(C)}{k},\qquad
 \frac{C_{ii}-\bar c_T}{k-1}=\Delta\bar c.
\]
Thus the edge cost is $t_k z_T(i)-\Delta D$. The same formula holds on the first deletion since $z_V(i)=C_{ii}-\bar c_V$ and the cost is $l C_{ii}$. On the last deletion the cost is $-l C_{ii}$. Since $B_{k-1}=B_k+t_k/k$, the cost in all cases equals
\[
 -q_k\Delta R(C)+\Delta\bigl(B_{|T|}R_T(C)-D_T\bigr).
\]
The term in parentheses vanishes at both ends, as claimed.

Consequently, for $U=aM-f\Pi$ and any $\phi$, the quantity
\[
 A(U,C,t,\phi)-f S(q,C)
\]
has zero mean. In fact it is the cost with matrix $M$, column $a b_T$ and endpoint column $\phi+f l\operatorname{diag}(C)$. The proof in Lean uses this last representation. Any linear combination of these zero-mean costs, added to $bS(W,M)$ for a real number $b$, admits a single path on which the sum is at most $b\gamma$. This is precisely the selection needed to use several identities at once.
%
%
% From window.tex
\subsection{Separating the two checks of Appendix~I}\label{sec:windows}
We describe the interface between the two checks in the formal proof. Doing so makes it possible to review the calculation with the eigenvalues separately from the quadratic forms. Keep $S$, $A$, $W$ and $q$ from Section~\ref{sec:trail}. To match Appendix~I.4, write $h=H_d/d$. We absorb $h$ into each of the three diagonal coefficient lists and into the last-column correction $P$.

Take a positive number $a$ and a real number $f$ and put $U=aM-f\Pi$. For symmetric matrices $U,C$ killing constants let $U\circ C=(UC+CU)/2$. For lists $t,s,b,p',a'$ define
\[
 B=S(b,U^2)-2S(p',U\circ C)+S(a',C^2).
\]
Here $p'$ is the list for the mixed product. The first check asks for an endpoint column $\phi$, chosen before the order, such that for every order
\[
 A(U,U,t,\phi)-2A(U,C,s,0)+B\ \ge\ 0 .
\]
This is the predicate \texttt{MatrixTest} in Lean. All the endpoint terms in Appendix~I.4 can be collected into $\phi$.

To describe the second check fix an orthonormal eigenbasis of $L$ on contrasts. Give $C$ eigenvalues $z_i$ in that basis. For a contrast eigenvalue $\lambda_i$ of $L$ put $x_i=1/\lambda_i-1$. Write $q_j(t)$ for the coefficient $q_j$ of Section~\ref{sec:trail}, using list $t$. Define $A_0=1+(d-1)/(dH_d)$ and take constants $w>0$, $R\in\R$ and $P\ge0$. For a row $j$ and real numbers $x>-1,z$, put $u=ax+a-f$ and define
\[
\begin{aligned}
 F_j(x,z)={}&(w W_j-fa q_j(t))x-b_j u^2
       +2z(fq_j(s)+p'_j u)-a'_jz^2-\frac{Rx}{1+x}\\
 &+\mathbf1_{\{j=n\}}P\left(\frac1{A_0(1+x)^2}-\frac1{1+x}\right).
\end{aligned}
\]
Suppose $x_k$ is the largest of the $x_i$ and belongs to $[l,r]$. Given numbers $L_j$ and $b_*$, require $\sum_j L_j+b_*\ge0$. For every $x\in[-1/2,r]$ require a single $z$ with $F_j(x,z)\ge L_j$ for every $j$. For $x\in[l,r]$ require a possibly different $z$ with $F_j(x,z)\ge L_j+b_*$ for every $j$. These are the conditions of \texttt{ScalarWindow}.

Indeed, choose the second witness only at index $k$. Multiply the inequalities by the squared overlaps from Appendix~I.4. Every row and column sums to one, so the weighted sum is nonnegative. The $R$ term sums to zero by $\operatorname{tr}L=d$. The $P$ term is nonpositive by the diagonal bound in Appendix~I.2. The sum of each $q$ list vanishes. After dropping the $P$ term and adding the first check, we obtain a sum of the two zero-mean expressions of Section~\ref{sec:trail} with coefficients $1,-2$, plus $w(S(W,M)-H_d)$. Some common order makes this at most $w(\gamma-H_d)$. This contradicts strict failure. The argument only requires nonnegativity in the first check.

For $16\le n\le59$ the estimates of Section~\ref{sec:globalspectral} imply $0.045<\lambda_i<2$, using $H_{58}<4.7$. Thus it suffices to cover $0\le x_k\le191/9$ through order $42$. With $\lambda_i\ge.264$ it suffices to cover $0\le x_k\le92/33$ at orders $43$ through $59$. The latter spectral hypothesis is separate from the scalar check.

On the first interval rescale the lists as in Appendix~I.6. Use $a=f=w=1$, $R=h$, $P=0$, $L_j=b_*=0$ and $z=(57/20)x^2$. The scalar function factors as $x^2/(1+x)$ times a cubic. On later intervals take $a=1/r$, $f=a+u_0$, $w=a(f+\eta)$ and $R=ha(\beta+f)$, where $u_0$ is the tabulated shift. For linear interpolation of $z$, multiplying $F_j$ minus the requested lower bound by $(1+x)^2$ gives a quartic. In Lean we verify the coefficients after subtracting the bound, allowing repeated bisection. The checks use integer arithmetic throughout. The translation back to real inequalities includes the positive factors used for clearing denominators.
%
%
% From blockproof.tex
\subsection{Checking the quadratic forms one row at a time}\label{sec:blockproof}

The proof in Lean uses the two templates from Appendix~I at each order from $16$ to $59$. We give the details of the first check in Section~\ref{sec:windows}. Here we can reuse the same small array of integers for many successive rows. We explain why this is valid even when some steps of the elimination have negative pivots.

Take the Helmert columns $H_i$ of Appendix~I.6, with $g_i=H_i\trans H_i=i(i-1)$. Write $X$ for the symmetric coefficient matrix of $U$ on these columns, and $Y$ for that of $C$. Thus $U=\sum_{i,j=2}^n X_{ij}H_iH_j\trans$. For one such matrix put
\[
 D_i=g_iX_{ii},\qquad z_i=\sum_{j=2}^i D_j,\qquad
 T_i=\sum_{j=2}^n X_{ij},\qquad B_X=\sum_{i=2}^n T_i.
\]
Here $z_1=0$. We use $z_i$ only as a partial trace in this subsection. In row $i$ we store the entries $g_iX_{ij}$ for $j>i$, the two partial traces $z_i,z_{i-1}$, the sum $T_i$ and the scalar $B_X$. The same coordinates suffice for $Y$. For instance the local diagonal from Appendix~I.6 is
\[
 (i-2)(z_i-z_{i-1})-z_{i-1}-2\sum_{j=i+1}^k g_i X_{ij}.
\]
In particular, this coordinate system does not need the suffix sums of Appendix~I.6. Symmetry allows us to charge both occurrences of a product $X_{ij}Y_{ij}$ to its smaller index.

\paragraph{Enforcing the row sums.}
Use $n$ auxiliary variables $r_2,\ldots,r_n,s$ for $X$ and a separate copy for $Y$. To the part of the quadratic form evaluated in row $i$ add
\[
 (r_i-s)T_i-r_iX_{ii}-\sum_{j=i+1}^n(r_i+r_j)X_{ij}
 +\mathbf 1_{\{i=n\}}s B_X.
\]
The sum of these expressions is zero for every choice of the auxiliary variables. This lets us keep $T_i$ and $B_X$ as individual coordinates throughout the calculation.

\paragraph{Directed rounding.}
Let $S=2^{60}$. We work at scale $2S$. For a term $c(a\trans x)(b\trans x)$, with integer columns $a,b$ and rational $c$, add
$\lfloor Sc\rfloor(ab\trans+ba\trans)$ to the matrix. The error in the value of the form is at most $2\|a\|_1\|b\|_1\|x\|^2$, where $\|a\|_1=\sum_j|a_j|$ and $\|x\|$ denotes Euclidean length. Subtract the sum of these error coefficients, increased by one, from every diagonal entry. Thus each stage understates the scaled form by at least the squared length of its input.

Let $A$ be the resulting integer matrix, $m=4n+4$ its size, $v\ne0$ the diagonal entry to eliminate and $u$ the corresponding column. Set $R=2^{126}$ and $q=\lceil R/v\rceil$. With the eliminated coordinate set to zero, use the new matrix
\[
 A-mI+\left(\left\lfloor -q u_j u_k/R\right\rfloor\right)_{jk}.
\]
Rounding the entries costs at most $(\sum_j |x_j|)^2\le m\|x\|^2$, and $q/R\ge1/v$. Completing the square now proves that the new value is a lower bound for the old one if $v>0$. When $v<0$ the same conclusion holds on the homogeneous linear equation $u\trans x=0$, with $x$ taken before zeroing the coordinate.

We eliminate the entries of row $i$ strictly above the diagonal, the two copies of $T_i,r_i$, and the two copies of $z_{i-1}$ if $i>2$. At the last row we also eliminate $z_n,B_X,s$ and their counterparts. The two slots for partial traces alternate. Initially the unused slot contains $z_3$ and the actual $z_1$ is supplied as zero. After erasing the eliminated coordinates, the surviving coordinates agree with those of the next row. Lean verifies these identities for every index.

\paragraph{Why the number of signs suffices.}
Fix $X,Y$. Multiply both by a free scalar $t$ and leave the $2n$ auxiliary variables free. All coordinates in all rows depend linearly on these $2n+1$ parameters. At most $2n$ pivots are negative in each verified calculation. The associated linear equations therefore admit a nonzero common solution. Denote by $x_i$ the vector used in row $i$ for that solution and by $F(X,Y)$ the original quadratic form of the first check. The final vector is zero. Summing the inequalities gives
\[
 0\le 2St^2 F(X,Y)-\sum_{i=2}^n\|x_i\|^2.
\]
If $t=0$, the first vector must vanish, and it includes all auxiliary variables. This contradicts the choice of a nonzero solution. Hence $F(X,Y)\ge0$.

For the computation, the entries of a matrix are represented by digits of a single integer, with 280 bits per digit and a fixed offset for signed entries. The formal proof checks that the digits stay in the allowed range and that the operations on the packed integer implement the displayed entrywise operations. Every pivot and range test is checked by reduction in the Lean kernel.
%
%
% From splitproof.tex
\subsection{Splitting the flow by the last vertex}\label{sec:splitproof}

In Appendix~B.5 we used the open part of the list to improve the bound on the smallest nonzero eigenvalue. Here is a finite proof of this step. We need the last vertex of each of the two orders, but can sum out the rest of each order before pairing them.

Return to the flow $F_i(T)$ of Section~\ref{sec:finiteorder}. Color the flow ending at the singleton $\{k\}$ by $k$. More precisely, start at singletons and process sets in increasing order of size. If a set has positive outgoing mass, assign its incoming edges the same proportions of colors as its outgoing mass. For a set of zero mass the choice of proportions has no effect. Write $F^k_i(T)$ for the resulting flow, with the same negative sign as before if $i\notin T$. Define
\[
 u_A^k(i)=\sum_{T\supseteq A} F^k_i(T)\qquad(A\ne\varnothing).
\]
We have $\sum_k u_A^k=u_A$ by inversion of the alternating sum. If $i\notin A$, pairing each $T$ missing $i$ with $T\cup\{i\}$ shows that $u_A^k(i)=0$. If $i\in A$, taking a difference on $Y\subseteq V\setminus A$ simply restricts the sum to $T$ disjoint from $Y$. Hence all these differences are nonnegative. Flow conservation gives $\sum_i u_A^k(i)=p_k$ since the source emits as much of color $k$ as reaches $\{k\}$. Finally
\[
 \sum_{A\ne\varnothing}s_A u_A^k(i)=F_i^k(\{i\})=p_k\mathbf 1_{\{i=k\}}.
\]

For two colors $k,l$ set $J^{kl}_{ij}=\sum_A s_Au_A^k(i)u_A^l(j)$, summing over nonempty targets. Its row sums form $p_kp_l e_k$ and its column sums form $p_kp_l e_l$. The product argument in O.5 shows that the off-diagonal entries are nonpositive. Write $w^{kl}_{ij}=-J^{kl}_{ij}$ off the diagonal and $w^{kl}_{ii}=0$. Then for every column $f$,
\begin{equation}\label{eq:diffflow}
 \sum_{ij}w^{kl}_{ij}(f_i-f_j)=p_kp_l(f_l-f_k).
\end{equation}
In particular the total weight $N_{kl}=\sum_{ij}w^{kl}_{ij}$ is at least $p_kp_l$ when $k\ne l$, by taking $f=e_l$. Also $N_{kl}=N_{lk}$.

Put $K_{ij}=p\trans g_{\{i\}}-g_{\{i\}}(j)$, as in Appendix~E. For $i\in A$, grounding gives $\sum_jK_{ij}u_A(j)=p\trans g_A$. The resistance $R_{ij}=K_{ii}+K_{jj}-2K_{ij}$ vanishes on the diagonal. Summing first over $l$ in the term with $K_{ij}$ and using the margins in the other two terms gives
\[
 \sum_{l,i,j} w^{kl}_{ij}R_{ij}
   =p_k\left(2\gamma-K_{kk}-\sum_l p_l K_{ll}\right).
\]
Thus, if $K_{ii}\ge b$ and $R_{ij}\ge2\ell>0$ for $i\ne j$, we have $\sum_l N_{kl}\le p_k(\gamma-b)/\ell$.

Center $f$ under $p$ and write $V_f=\sum_i p_i f_i^2$. Suppose $p_i\le\nu$. The symmetric weights $E_{kl}=N_{kl}-p_kp_l+\mathbf1_{\{k=l\}}p_k^2$ are nonnegative. Applying $(f_k-f_l)^2\le2(f_k^2+f_l^2)$ to these weights gives
\[
 \sum_{k,l}N_{kl}(f_k-f_l)^2
 \le 2V_f+4\sum_k f_k^2\sum_l E_{kl}
 \le \bigl(4(\gamma-b)/\ell-2+4\nu\bigr)V_f .
\]
Take any $\alpha\ge0$ with $\alpha(2(\gamma-b)-(1-2\nu)\ell)\le\ell$. Sum
$w^{kl}_{ij}(f_i-f_j-\alpha(f_l-f_k))^2\ge0$ over all four indices. The mixed term equals $-4\alpha V_f$ by \eqref{eq:diffflow}. Since $\sum_{kl}J^{kl}=pp\trans+hL^2$, the first term equals $2h\|Lf\|^2-2V_f$. The last term is at most $2\alpha V_f$. We obtain $h\|Lf\|^2\ge(1+\alpha)V_f$. In particular, if $p_i\ge hr$ then on contrasts we get $\|Lf\|^2\ge(1+\alpha)r\|f\|^2$, by minimizing the squared distance to constant columns. This is the estimate used in Appendix~J.2.
%
%
% From returned.tex
\subsection{Accounting for the vertices missed on return}\label{sec:returned}
For the finite intervals of Appendix~L.4 we need a smaller initial payment than the one in Section~\ref{sec:finiteprice}. We describe how Lean implements the reduction. Keep $F,Z,w,b_*,p_D$ and $C_A(i,j)$ from that section. Let $j_0=n-|F|$. The price at $k$ unseen vertices is $f_k$. Thus $f_{j_0}$ is the initial price.

For each $y\notin F$, take the column $u^y$ that equals $Z_{yi}$ at $i\in F$, vanishes at $y$, and is harmonic elsewhere. When the exterior set of unseen vertices is $D=A\setminus F$, subtract
\[
 \frac{f_{j_0}}{j_0}\sum_{y\in D}u^y
\]
from the payment $Y_A$ of Section~\ref{sec:finiteprice}. This changes no discovery payment. Indeed, the term which disappears when we discover $y$ vanishes at $y$. At $i\in F$ the original payment is $(f_k/k)\sum_{y\in D} Z_{yi}$ for $k=|D|>0$. Thus the remaining payment is nonnegative whenever $f_k/k\ge f_{j_0}/j_0$.

To compute the saving, use the harmonic identity of Section~\ref{sec:finiteprice} and symmetry of the entrance weights on $F\cup\{y\}$. They give
\[
 \sum_{i\in F}\sum_x c_{ix}u^y(x)
 =\sum_{i\in F}\bigl(a_i-C_{F\cup\{y\}}(i,y)\bigr)Z_{yi}.
\]
The remaining entrance weight is at most $1/(2\ell)$, where $2\ell$ is a lower bound on the resistance between distinct vertices. To see this, send one unit of current from $y$ to $i$ and ground $i$. The resulting voltage is nonnegative and harmonic off $\{i,y\}$, and equals the resistance at $y$. The entrance-weighted sum of voltages from $i$ equals one by the equation at $i$. Keeping only the term at $y$ proves the claim. Since each row of $Z$ sums to $T$ and its diagonal is at least $\lambda$, this gives the initial bound
\[
 f_{j_0}\left(1+\frac{|F|(T-\lambda)}{2\ell j_0}\right).
\]

There is one more adjustment. For the cap $B$ of Appendix~K.2 let $\Delta=\max(B,b_*)-b_*$. Add $(f_k-r_k)\Delta$ at $k>0$, with $r_1=f_1/4$ and $r_k=f_{j_0}$ for $k\ge2$. The addition is nonnegative, vanishes initially, and replaces $b_*$ in the payment by $\max(B,b_*)$ while reserving $r_k\Delta$. This accounts for the difference $k(r_k-r_{k-1})\Delta$ in the drop test for $k\ge2$.

The eighteen groups of Appendix~L.4 are checked over rational numbers in Lean. For each group the proof also checks the passage from the rational bounds to the real inequalities of Appendix~J.2. The hypotheses used by \texttt{MassInputs} are the loss bound $b_i\le A$, the diagonal bound $K_{ii}+2Ah\le U$, and the two bounds $r h\le p_i\le b h$. The spectral bound then follows from Section~\ref{sec:splitproof}. These checks are conditional on the stated hypotheses.
%
%
% From mixture.tex
\subsection{Two consequences of alternating differences}\label{sec:mixfinite}
Here is another way to see the two estimates that use the mixture in Appendices~F.1 and~G.2. The same polynomial gives the weights in one estimate and a derivative of the distribution function in the other.

Use $\mathcal A_X$ from Appendix~O.2, now also at the empty target. Call a set function $f$ positive in alternating differences if $\mathcal A_X f(T)\ge0$ for every $T,X$, including $X=\varnothing$. Such functions are closed under products. Indeed the difference of a product at a new label is a sum of two products, with one difference taken in each and one factor evaluated after adjoining the label. Both adjoining a fixed label and taking one difference preserve the property.

Let $a$ be a set function with $a(\varnothing)=0$. Suppose that each increment
$\Delta_i a(T)=a(T\cup\{i\})-a(T)$ is at most one and is positive in alternating differences. For example, take $a(T)$ to be the rate of draws meeting $T$ when each label has rate at most one. For a fixed draw, its contribution to the increment is its rate times the indicator that it contains $i$ and misses $T$. Inclusion--exclusion gives the assertion.

\paragraph{The polynomial.}
Put $P_k(u)=\prod_{j=0}^{k-1}(j-u)$ for integers $k\ge0$. If $f$ is positive in alternating differences and $a(T)\le b$, then
\[
 \mathcal A_X\bigl(f P_k(a-b)\bigr)(T)\ge0.
\]
We prove this by induction on $k$. The case $k=0$ is our hypothesis on $f$. Suppose $k>0$ and $X$ is disjoint from $T$, as otherwise the sum vanishes. Order $X$ arbitrarily. In the summand indexed by $B\subseteq X$ write the first factor as
\[
 b-a(T\cup B)=b-a(T)-\sum_{i\in B}\Delta_i a(T\cup(B\cap X_{<i})),
\]
where $X_{<i}$ consists of the labels before $i$. The constant part contributes a nonnegative amount by induction with $b+1$. For a term indexed by $i$, moving $i$ from $B$ to the base $T$ cancels the minus sign. Apply induction with $X\setminus\{i\}$, base $T\cup\{i\}$ and $b+1$. This works since $a(T\cup\{i\})\le b+1$. The extra factor is positive in alternating differences, since intersecting the argument with a fixed set makes differences in the other labels vanish.

\paragraph{The last label.}
Suppose $a(B)>0$ on nonempty subsets of $X$ and $f(\varnothing)=1$. The numbers
\[
 w_k=\frac{\mathcal A_X(fP_k(a))(\varnothing)}{k!}
\]
are nonnegative. They sum to one since $\sum_{j=0}^k P_j(u)/j!=\prod_{j=1}^k(1-u/j)$, which tends to zero for every fixed $u>0$ and equals one at zero. For $\theta>0$ put
\[
 R_k(u)=\prod_{j=1}^k\frac{j-u}{j+\theta},\qquad
 M_k=\sum_{j=1}^k\frac{\theta}{j+\theta},\qquad r(u)=\frac{\theta}{\theta+u}.
\]
Successive differences in $k$ verify the identities
\begin{align*}
 \sum_{j=0}^k \frac{P_j(u)}{j!}R_j(0)
   &= r(u)+(1-r(u))R_k(u),\\
 \sum_{j=0}^k \frac{P_j(u)}{j!}R_j(0)(1+M_j)
   &=r(u)^2+\bigl(1-r(u)^2+(1-r(u))M_k\bigr)R_k(u).
\end{align*}
The remainders vanish for $u\ge0$. After a fixed number of factors, each factor in $R_k(u)$ is between zero and $\exp(-\theta/(j+\theta))$. Thus the product decays at least as fast as a constant times $\exp(-M_k)$, and $M_k$ diverges.

For the application fix label $i$, write $d_B=\sigma+p\trans g_B$ for nonempty $B$, and let $u_B(i)$ be the entrance probability at $i$. With $X$ the other labels and $0<v\le\min_j d_{\{j\}}$, take
\[
 \theta=\frac{v}{d_{\{i\}}},\qquad
 a(B)=\frac{v}{d_{B\cup\{i\}}}-\theta,\qquad
 f(B)=\frac{d_{\{i\}}u_{B\cup\{i\}}(i)}{d_{B\cup\{i\}}}.
\]
These are the scaled rate of draws missing $i$ and meeting $B$, and the probability that the first draw containing $i$ misses $B$ up to its first $i$, respectively. Positivity on nonempty sets follows from the positive probability of an immediate termination at each label. The formal proof checks the alternating differences using the grounded equations. Applying $\mathcal A_X$ at the empty set to the two identities, with weight $f$, gives the two averages of Appendix~G.2. Indeed $fr(a)$ is the entrance probability and $fr(a)^2$ is that probability times $d_{B\cup\{i\}}/d_{\{i\}}$. The ten-term correction of Appendix~E.2 now follows from the scalar tangent inequality there.

\paragraph{The last waiting time.}
For a nonempty low set $X$ as in Appendix~G.3 let $D(t)$ denote its completion probability at time $t$ in the scaled clock, with draws containing $i$ discarded. Write $\lambda(B)$ for the rate of the remaining draws meeting $B$. Suppose each label has positive rate at most $1/v$. Then $a=v\lambda$ satisfies our hypotheses. We have
\[
 D(t)=\mathcal A_X(e^{-t\lambda})(\varnothing),\qquad
 v\bigl(D'(t)+vD''(t)\bigr)
   =\mathcal A_X\bigl(e^{-t\lambda}P_2(a)\bigr)(\varnothing)\ge0.
\]
Here the exponential is positive in alternating differences by inclusion--exclusion for missed labels. Thus $Y=D+vD'$ is nondecreasing. It is nonnegative at zero, and it tends to one. This is the only property of the last waiting time we need.

To see this directly, take $g,I,A,F$ from Appendix~F.1, so $F=I-vA$, $F'=-A$ and $vA'=A-g$. Take a passing point $x$ and put $k=A(x)>0$. Let $B(t)$ be the integral of $1-D$ from $t$ onwards. Suppose $L(t)$ is the remaining payment from time $t$ onwards, with $L'(t)\le-g(t)D(t)$ and limit zero. In our application it counts either the last-label probability or its time moment divided by the time scale $d_{\{i\}}$. Set
\[
 J=L-vAD+k\bigl(B+v(D-1)\bigr).
\]
Differentiation gives $J'\le(k-A)Y-k$. To the right of $x$ we have $A\le k$, so $(J-F)'\le0$ and $J(x)\ge F(x)$. On $[0,x]$ the points where $A<k$ precede those where $A>k$, by Appendix~F.1. Choose $c$ to be the supremum of zero and the values of $Y$ at the former points. Then
\[
 \bigl(J(t)+kt-c(F(t)+kt)\bigr)'\le (k-A(t))(Y(t)-c)\le0.
\]
Since $F(0)>F(x)+kx$, this gives $J(0)\ge F(x)+kx$. Substitution of $D(0)=0$ yields $L(0)\ge I(x)+(x-B(0))k$, as desired.
%
%
% From thinning.tex
\subsection{Thinning by changing one diagonal entry}\label{sec:finite-thin}
We give a finite proof of the estimate on the mean in Appendix~G.3. The point that needs care there is the last draw. Adding back erased draws can change both the completion time and the identity of the last label. We will compare the contributions of a fixed label by taking alternating differences.

\paragraph{The linear systems.}
We use the notation of Appendix~G.3, writing $\mu$ for the probability column in Appendix~O.1 and $p_j$ for a hitting probability. Take $\sigma>0$ with $\mu_j\mu_k\le\sigma c_{jk}$ for distinct $j,k$, and assume $\mu_j>0$ for all $j$. Set
\[
 M=L+\mu\mu\trans/\sigma,\quad b=\mu/\sigma,\quad
 R=M^{-1},\quad S=R_{ii},\quad p_j=R_{ij}/S.
\]
The row sums of $M$ are strictly positive and the off-diagonal entries are nonpositive. Thus the maximum principle applies also when we prescribe values on a target $A$. Write $X_A,Z_A$ for the solutions vanishing on $A$ of the equations $MX_A=b$ and $MZ_A=e_i$ outside $A$, where $e_i$ is the $i$th unit vector. Then $X_\varnothing=\mathbf1$, $Z_\varnothing=Re_i$ and for nonempty $A$ we have $X_A=g_A/D_A$ with $D_A=\sigma+\mu\trans g_A$, by substitution in the equations of Appendix~O.1.

At $0\le u<1$ put $\lambda=u/((1-u)S)$ and $M_u=M+\lambda e_ie_i\trans$. Let $E_A$ solve $M_u E_A=b$ off $A$, vanishing on $A$. Direct substitution gives
\[
 B_A=(1-u)S+uZ_A(i),\qquad E_A=X_A-\frac{uX_A(i)}{B_A} Z_A,\qquad
 q=E_\varnothing=\mathbf1-up.
\]
For $i\notin A$, $Z_A(i)>0$ by positive definiteness of the principal submatrix. Hence the formula extends to $u=1$, where $E_A=X_{A\cup\{i\}}$.

Define the boundary flux $f^u(A)=b-M_u E_A$ and the rate $r_u(A)=b\trans(q-E_A)$. Symmetry gives
\[
 r_u(A)=q\trans f^u(A)=r_0(A)-\frac uS+\frac{uX_A(i)^2}{B_A}.
\]
Indeed $b\trans Z_A=X_A(i)$ by the two equations off $A$. For $A\ne\varnothing$ we have $r_0(A)=1/D_A$, and for $i\notin A$ we have $r_1(A)=1/D_{A\cup\{i\}}-1/S$. These are the two rates we want to compare. For every $j$ the flux vanishes off the target, while for $j\in A$ it equals
\[
 f_j^u(A)= b_j+\sum_{k\ne j}(c_{jk}-\mu_j\mu_k/\sigma)E_A(k).
\]
In particular the rates on nonempty targets in $F=\{j:p_j\le\eta\}$, $\eta<1$, stay positive up to $u=1$, since $q_j\ge1-\eta$ there.

\paragraph{Signs and differentiation.}
Use positivity in alternating differences as defined in Section~\ref{sec:mixfinite}. Each coordinate of $E_A$ has this property as a function of $A$. To check the difference $\mathcal A_X E(T)$ apply the maximum principle off $T\cup X$. There the right hand side is $b$ if $X=\varnothing$ and zero otherwise. On $T$ the value vanishes, and at $k\in X\setminus T$ the terms with $k$ in the target vanish, leaving the difference over $X\setminus\{k\}$. This proves the assertion by induction. The same proof with $M$ and right hand side $\lambda E_A(i)e_i$ applies to $X_A-E_A$. Consequently $f_j^u$ and $f_j^0-f_j^u$ have the property on targets containing $j$.

For $x\ge0$, both $\exp(-xr_u)$ and $\exp(-x(r_0-r_u))$ have the property. Indeed the exponents are constants plus $x b\trans E_A$ and $x\lambda X_A(i)E_A(i)$, respectively. Use the exponential series and closure under products. On nonempty targets the same argument with the geometric series gives the property for $Y_A=1/r_u(A)$ since $0\le b\trans E_A<b\trans q$. Put
\[
 a_j(A)=q_j f_j^u(A)Y_A,\qquad v_j=p_j/q_j.
\]
Thus $a(A)$ is a probability vector supported on $A$, and its $j$th coordinate is positive in alternating differences on targets containing $j$. Multiplying the flux equation by $Z_\varnothing\trans$ and differentiating the rate formula give
\[
 v\trans a(A)=\frac{Y_A}{S}\left(1-\frac{S X_A(i)}{B_A}\right),\qquad
 r'_u(A)=-\frac1S+S\left(\frac{X_A(i)}{B_A}\right)^2.
\]
It follows that $Y'_A=2Y_A v\trans a(A)-S(v\trans a(A))^2$.

Write $[h]_F=\sum_{\varnothing\ne A\subseteq F}(-1)^{|A|+1}h(A)$. The matrix $[aa\trans]_F$ is positive semidefinite. Its off-diagonal entries are nonpositive by taking differences of $a_j a_k$ based at $\{j,k\}$, and its row sums $[a_j]_F$ are nonnegative by taking differences based at $\{j\}$. Thus the last term of the derivative can be dropped in an upper bound on $[Y']_F$. Writing $m_j^u=[a_j Y]_F\ge0$ and $W_j=\max(p_j-w,0)$, we obtain
\[
 \frac{d}{du}\bigl((1-uw)^2[Y]_F\bigr)
 \le 2(1-uw)\sum_{j\in F} W_j m_j^u/q_j
\]
for $0\le w\le\eta$, using $\sum_j m_j^u=[Y]_F$.

\paragraph{Keeping the last label fixed.}
For $j\in F$ let $C_j^u(x)=\mathcal A_{F\setminus\{j\}}(f_j^u\exp(-xr_u))(\{j\})$. This is nonnegative, and integration of the finite sum gives $\int_0^\infty x C_j^u(x)\,dx=m_j^u/q_j$. For any two functions $h,k$ positive in alternating differences we have
\[
 \mathcal A_X(hk)(T)\ge h(T)\mathcal A_X k(T).
\]
In the product rule of Section~\ref{sec:mixfinite}, keep the term in which the first factor is unchanged at each step. All other terms are nonnegative. Apply this inequality with $h=\exp(-x(r_0-r_u))$ and $k=f_j^u\exp(-xr_u)$. Since $f_j^0-f_j^u$ is positive in alternating differences on these targets, we obtain
\[
 e^{-xd_j}C_j^u(x)\le C_j^0(x)\le e^{-x/R_{jj}}/R_{jj},
 \qquad d_j=r_0(\{j\})-r_u(\{j\}).
\]
For the last inequality, dropping one difference increases the result, and $f_j^0(\{j\})=1/R_{jj}$. This proves the retention estimate of Appendix~G.3 after division by the survival probability $q_j$.

Here is how to finish using only integrals of exponentials. With the dilation $a=a(u)\ge1$ of Appendix~G.3 we have $R_{jj}d_j\le1-1/a$. Set $K=\exp(z-z/a)$. Bound $C_j^u(x)$ by $K C_j^0(x)$ up to $x=zR_{jj}$. After this point, bound the excess over $K C_j^0(x)$ by
$(\exp((1-1/a)x/R_{jj})-K)e^{-x/R_{jj}}/R_{jj}$. Integrating with weight $x$ gives
\[
 m_j^u/q_j\le K m_j^0+R_{jj}(1+z)e^{-z}(\Phi(u)-K),
 \qquad \Phi(u)=a(z+a)K/(1+z).
\]
For the first term, the clipped comparison of Appendix~G.3 also follows by differences. Write $m_j^0(F)$ to show the target explicitly. For $j\in F$ we have $m_j^0(F)\ge m_j^0(V)$ by dropping differences, while the sum over labels increases when the target grows by monotonicity of the completion mean. Apply the first inequality with weights $\eta-w-W_j\ge0$ on $F$ and the second with weight $\eta-w$, then subtract. This gives
$\sum_{j\in F}W_jm_j^0(F)\le\sum_{j\in V}\min(W_j,\eta-w)m_j^0(V)$.
For the second term we use $\sum_{j\in F}W_jR_{jj}\le U'(B-l)$ as in Appendix~G.3. The two bounds there give $Km+(\Phi(u)-K)m=m\Phi(u)$ for the weighted sum of $m_j^u/q_j$. The chord estimate now applies unchanged.
%
%
% From slope.tex
\subsection{The slope estimate by alternating differences}\label{sec:finite-slope}

We give a second proof of (4) in Appendix~K.4. The useful observation is that the difference in just one label already contains the term for two adjacent labels. Keeping eight terms of an exponential suffices to get the same constant.

\paragraph{One marked label.}
Use the notation of Section~\ref{sec:finite-thin}. Write $u_A=\mu-Lg_A$, as in Appendix~O.4 with common law $\mu$. Fix distinct labels $i,j$, set $X=V\setminus\{i,j\}$ and write $iA$ for $\{i\}\cup A$. In units of $S=D_{\{i\}}$, define
\[
 u(A)=S\,\frac{u_{iA}(i)}{D_{iA}},\quad
 v(A)=S\,\frac{u_{ijA}(j)}{D_{ijA}},\quad
 q(A)=\frac{g_{iA}(j)}{D_{iA}},\quad
 w_t(A)=\exp\bigl(-t(S/D_{iA}-1)\bigr).
\]
For $t\ge0$ all four functions are positive in alternating differences in the sense of Section~\ref{sec:mixfinite}. For $u,v$ use the boundary flux at parameter zero in Section~\ref{sec:finite-thin}, and for $q$ use $X_{iA}$. For $w_t$ use the representation of $1/D_{iA}$ as the rate of draws meeting $iA$ from Appendix~C. The exponential gives the probability that none of the draws missing $i$ meet $A$ by time $St$.

Write $\mathcal D_Y f=\mathcal A_Y f(\varnothing)$ and $f^j(A)=f(jA)$. Put
\[
 B(t)=\mathcal D_{X\cup\{j\}}(uw_t),\qquad
 C(t)=\mathcal D_X(u^j v w_t^j).
\]
In particular $0\le B(t)\le u(\varnothing)w_t(\varnothing)=1$. Symmetry of $L$, applied to $g_{iA}$ and $g_{ijA}$, gives
$D_{iA}-D_{ijA}=u_{ijA}(j)g_{iA}(j)$.
Consequently $w_t=w_t^j\exp(tqv)$. To take the difference in $j$, write
\[
 uw_t-u^jw_t^j=(u-u^j)w_t+u^jw_t^j(\exp(tqv)-1).
\]
The first term stays nonnegative after applying $\mathcal D_X$. In the second term we can discard all powers of $tqv$ beyond the eighth, since each has the same positivity property and the sum over subsets is finite. For positive functions in alternating differences we have $\mathcal D_X(fg)\ge f(\varnothing)\mathcal D_X g$, by the product rule in Section~\ref{sec:mixfinite}. With $q_0=q(\varnothing)$, $\lambda=q_0v(\varnothing)$ and $P(x)=\sum_{k=0}^7x^k/(k+1)!$, this gives
\[
 t q_0 P(t\lambda) C(t)\le B(t).
\]

\paragraph{The numerical constant.}
For $x\ge0$ we have
\[
 (30-10x+x^2)P(x)-(30+5x+x^2)
 =\frac{x^3}{40320}\bigl(x^4((x-1)^2+5)+16x^3+3360\bigr)\ge0.
\]
Let $0\le\theta\le1$ and $\Lambda\ge0$ satisfy $\theta\Lambda\le\lambda$. Set $x=\theta\Lambda\min(t,5)$. Since $x\le5\Lambda$ and $P(x)\le P(t\lambda)$, we get
\[
 \frac{1}{P(t\lambda)}
 \le 1-\frac{15x}{30+5x+x^2}
 \le 1-\theta s(\Lambda)\min(t,5),
 \qquad s(\Lambda)=\frac{3\Lambda}{6+5\Lambda(1+\Lambda)}.
\]

\paragraph{Integration.}
For clarity, write $h=\gamma/d$ as in Appendix~K.4. Integrate the inequality for $t q_0 C(t)$ against $e^{-t}$. The integrals of $B(t)$ and $tB(t)$ against this density are $\mu_i$ and $g_i/S$, respectively, where $g_i$ here denotes the time moment of Appendix~K.4. Indeed, integrating each exponential leaves the alternating sums of $u_{iA}(i)$ and $u_{iA}(i)D_{iA}/S$. Likewise the integral of $tC(t)$ is
\[
 \mathcal D_X\bigl(A\mapsto u_{ijA}(i)u_{ijA}(j)\bigr)
 =-h(L^2)_{ij}-\mu_i\mu_j=h p_j
\]
by the off-diagonal identity in Appendix~O. The factor $t$ cancels both denominators upon integration. Since $B(t)\le1$, replacing $\min(t,5)$ by $t$ costs at most $e^{-5}$ inside this integral. This is precisely the error estimated in Appendix~K.4. The bound $g_i\ge h a_i$ now yields (4). The formal proof uses the antiderivatives of these finite sums separately on $[0,5]$ and $[5,\infty)$.
%
%
% From rectangles.tex
\subsection{Verifying the subdivision in Appendix~K}\label{sec:finite-rectangles}

Fix an order $60\le n\le148$. Even at this one order we have a continuum of weighted graphs to consider. Why is a finite list of rectangles enough? We explain the connection with the calculation at the end of Appendix~K.5.

Use the shifted matrix $R$ of Appendix~K.5 and write $Z_i=R_{ii}$. Choose $i$ where the loss $b_i$ is largest. For $j\ne i$ let $q_{ij}=1-R_{ij}/Z_i$ be the probability of missing $i$ after reaching $j$ on a draw. Choose $j$ minimizing $q_{ij}$ and put $k=q_{ij}$. The pair $(Z_i,k)$ is the point we keep track of. At no point do we round an edge weight.

\paragraph{The endpoints.}
Write $d_0$ for the lower bound on resistance and $L_0,V$ for the lower and upper bounds on all shifted diagonals. Suppose $Z_j\le X$. The two hitting costs $Z_iq_{ij}$ and $Z_jq_{ji}$ sum to the resistance between $i$ and $j$, and their difference is $Z_i-Z_j$ by symmetry of $R$. Hence
\[
 q_{ij}\ge \frac{1+(d_0-X)/Z_i}{2}
 \ge p(X),\qquad
 p(X)=\min_{t\in\{L_0,V\}}\frac{1+(d_0-X)/t}{2}.
\]
The second inequality holds because the expression is affine in $1/Z_i$. Taking $X=V$ shows that our point belongs to $[L_0,V]\times[p(V),1]$.

\paragraph{A closed cover.}
At each split a coordinate is either at most the splitting value or at least that value. At equality both choices work. We round the midpoint down to a multiple of $2^{-64}$ to keep the size of the fractions small. We verify both children unless the parent already passes one of the comparisons in Appendix~K.5. We allow at most 22 splits along a path. A leaf at this depth must still pass a comparison. Induction from the leaves to the root now accounts for every point in the initial rectangle.

\paragraph{The last comparison.}
In the notation of Appendix~K.5, $D=L^2+\mu\mu^{\mathsf{T}}/h$. Let $M_0$ bound the weights $p_l=-D_{il}$ for $l\ne i$ as in (6). Use the positive number $z$ in (7) and the parameter $a$ introduced just below (7). Suppose the lower bound $w$ on $(D^{-1/2})_{ij}$ is positive. We only need the weak form of the column estimate in that appendix,
\[
 w\le (D^{-1/2})_{ij}\le\frac{M_0}{\sqrt a\sqrt z(\sqrt a+\sqrt z)}.
\]
The integral for the second inequality uses partial fractions when $a\ne z$ and a double pole when $a=z$. Squaring and using positivity gives
\[
 E_0=\frac{M_0^2}{w^2az}-a-z\ \ge\ 2\sqrt a\sqrt z>0 .
\]
Thus we can reject the rectangle when $E_0\le0$ or $E_0^2<4az$. Using a strict inequality in the latter test allows us to keep a weak inequality under the integral. The other comparisons are those of Appendix~K.5. This proves the claimed loss bound subject to the bounds on the shifted diagonals and on the common law used in the calculation.
\paragraph{From the local estimates to the theorem.}
The paper and the formal proof use slightly different numerical ranges. Here is how to follow the induction in the Lean sources. For a graph of order $n=m+1$, the predicate \texttt{Candidate} collects necessary conditions for a strict failure of~(II) at this order, assuming~(II) at order $m$. In particular $m$ counts the vertices that remain after one deletion.
\begin{itemize}
\item The theorem \texttt{Cover.through59} establishes~(II) through order 59. For $16\le n\le59$ use the two checks in Sections~\ref{sec:windows} and~\ref{sec:blockproof}. For example, \texttt{Close25} handles orders 16 through 25 together. At order 59, \texttt{Forms59} combines the two checks and \texttt{Close59} uses the bound at order 58.
\item For $60\le n\le4550$ the proof bounds the rewards on excursions. For $n\le148$ in this range, a large trace loss requires the separate argument of Section~\ref{sec:finite-rectangles}. The last finite group in Section~\ref{sec:join} goes through order 4599, so there is some overlap with the next step.
\item As soon as $m\ge4550$, the estimate $H_m\ge9$ from Section~\ref{sec:finiteloss} gives the uniform argument in \texttt{Cover.Arithmetic.tail4550}. Thus the formal proof can use this argument already at order 4551.
\end{itemize}
Together the last two steps give \texttt{Cover.Arithmetic.tail59}. It excludes every candidate of order at least 60. Theorem \texttt{Cover.all\_orders} now proves~(II) by induction.

\subsection{Which statements have been checked?}\label{sec:verification}
The statement of \href{https://prove2.me/theorems/5c4a252c-659e-5212-96fa-19fcb0d1c2b7}{TCS-7480} is $\E_\pi C\ge dH_d$ for all orders $n\ge2$. The original formalization also proves the version with $W$ in~\eqref{eq:stationary}. We describe the local proof and the public record separately, since they use different decompositions.

\paragraph{The local proof.}
The sources use Lean~4.33.1 and
\href{https://github.com/leanprover-community/mathlib4/tree/0df444a360eaa60ab8c11dca51a86af692955474}{Mathlib at revision \texttt{0df444a360ea}}.
The declaration \texttt{Cover.finish\_at} specializes the payment inequality to the stationary flow. The resulting declaration \texttt{solution} has type \texttt{Atlas500.GroupC.TCS7480}.
The theorem \texttt{Cover.stationary} retains the factor $1/W$. The theorem \texttt{Cover.clique\_attains} exhibits an admissible chain with mean $dH_d$. It uses \texttt{Cover.equal\_steps\_mean}, which computes the mean from each starting vertex when all off-diagonal entries are equal.

We checked these declarations against the locally built library. The axiom report for the main declarations in \texttt{Audit.lean} lists only propositional extensionality, classical choice and soundness of quotients. The formal proof assumes a strict failure when it constructs a counterexample. To exclude a tie we use the argument of Sections~\ref{sec:graph}--\ref{sec:join} with $\gamma\le H$, followed by Section~\ref{sec:equality}. This uniqueness argument is outside the formalization.

\paragraph{Public verification as of 25 December 2026.}
The \href{https://prove2.me/submissions/6c3f8f07-57c5-40dd-98a9-6d3e67f7c782}{proof for $2\le n\le26$} has been accepted by Prove2Me. It proves both the payment inequality and the stationary bound in TCS-7480 throughout this range. All transition probabilities and conductances in this result are real.

The \href{https://prove2.me/submissions/52400693-e6ed-4525-a753-632c96523524}{submission for arbitrary $n$} is a checked reduction. This means that the implication from the listed auxiliary statements has been verified. The general theorem remains open on the platform. Two numerical statements still require public verification.
\begin{itemize}
\item For \href{https://prove2.me/theorems/0d663a9e-71fb-5285-9841-51d09568b858}{orders 27 through 59}, two integer tables at each order must satisfy the matrix and interval checks of Sections~\ref{sec:windows} and~\ref{sec:blockproof}. The \href{https://prove2.me/submissions/e75f9c54-47bc-438c-9874-20b23ddf9f0a}{spectral argument} explains how these checks imply the required inequalities for real parameters.
\item For \href{https://prove2.me/theorems/16294dcc-ccd1-56d0-997c-df93c3eec96d}{orders 43 through 148}, the calculations bound the shifted diagonal, the normalized masses and the loss of trace. The \href{https://prove2.me/submissions/7262cb44-17cc-4c4a-b04e-6dd9cb719197}{vertex estimates} use these bounds in two places, to control the smallest eigenvalue through order 59 and to estimate excursions from order 60 onwards.
\end{itemize}
The overlap at orders 43 through 59 is intentional. Both tests are needed there. We checked the two numerical statements locally using the witnesses in the original formalization.
\end{document}